\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{gp410}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{gp410}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,array,enumitem,needspace}
\usepackage{tikz}
\usetikzlibrary{calc,arrows.meta}
\definecolor{ink}{HTML}{174D56}
\definecolor{accent}{HTML}{9B3815}
\definecolor{matchone}{RGB}{30,86,151}
\definecolor{matchtwo}{RGB}{177,83,18}
\definecolor{matchthree}{RGB}{21,119,85}
\usepackage[numbers,square]{natbib}
\usepackage{xurl,hyperref,cleveref}
\setkeys[tufte]{common}{caption=raggedright}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}

\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}
\declaretheorem[name=Conjecture,sibling=theorem]{conjecture}
\declaretheorem[name=Definition,sibling=theorem,style=definition]{definition}
\AtBeginDocument{%
}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{definition}{Definition}{Definitions}
\crefname{section}{Section}{Sections}
\crefname{figure}{Figure}{Figures}
\crefname{table}{Table}{Tables}
\crefname{appendix}{Appendix}{Appendices}
\setcitestyle{numbers,square}
\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{gp410}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{gp410}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{gp410}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{gp410}{Margin overlay patch failed}{}}
\makeatother

\makeatletter
\newcount\@gp@parno
\newcount\@gp@maxpar
\newcount\@gp@oldnpar
\newcount\@gp@gen
\newcount\@gp@minwide \@gp@minwide=3000
\newcount\@gp@ratio
\newcount\@gp@i \newcount\@gp@j \newcount\@gp@s
\newcount\@gp@sum
\newcount\@gp@level
\newdimen\@gp@overhang
\newbox\@gp@ibox
\newif\if@gp@adaptive
\newif\if@gp@mainpar
\newif\if@gp@widebase
\newif\if@gp@wantwide
\newif\if@gp@openpar
\newcommand{\gpheadshift}{\ifdim\@mparbottom>\z@\hskip\@gp@overhang\fi}
\newcommand{\narrowmeasure}{\par\global\@gp@adaptivefalse}
\newcommand{\adaptivemeasure}{\par\global\@gp@adaptivetrue}
\newcommand{\@gp@setgen}[1]{\global\@gp@gen=#1\relax}
\newcommand{\@gp@npar}[1]{\global\@gp@oldnpar=#1\relax}
\newcommand{\@gp@flag}[1]{\global\@namedef{@gp@np@#1}{}}
\newcommand{\@gp@pn}[1]{\global\@namedef{@gp@pn@#1}{}}
\newcommand{\@gp@pb}[2]{\global\@namedef{@gp@pb@#1}{#2}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@pe}[2]{\global\@namedef{@gp@pe@#1}{#2}}
\newcommand{\@gp@rec}[4]{%
  \global\@namedef{@gp@rw@#1}{#2}\global\@namedef{@gp@rb@#1}{#3}%
  \global\@namedef{@gp@rl@#1}{#4}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@notehere}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@gp@parno}}\fi}
\newcommand{\@gp@notepage}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\AtBeginDocument{%
  \let\@gp@addmarginpar\@addmarginpar
  \def\@addmarginpar{\@gp@notepage\@gp@addmarginpar}}
\newcommand{\@gp@floatpage}{%
  \if@filesw\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\apptocmd{\@floatboxreset}{\@gp@floatpage}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: float patch failed}{}}
\newcommand{\@gp@noteup}[1]{%
  \begingroup
  \@tempdima=#1\relax
  \ifdim\@tempdima<\z@
    \@tempcnta=\@gp@parno
    \@whiledim\@tempdima<\z@\do{%
      \advance\@tempcnta\m@ne
      \ifnum\@tempcnta<\@ne \@tempdima=\z@
      \else
        \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@tempcnta}}\fi
        \@tempcntb=\@ne
        \ifcsname @gp@rl@\the\@tempcnta\endcsname
          \@tempcntb=\csname @gp@rl@\the\@tempcnta\endcsname\relax
        \fi
        \ifnum\@tempcntb<\@ne \@tempcntb=\@ne \fi
        \advance\@tempdima\@tempcntb\baselineskip
      \fi}%
  \fi
  \endgroup}
\pretocmd{\@savemarbox}{\@gp@notehere}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: margin note patch failed}{}}
\expandafter\pretocmd\csname\string\@footnotetext\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: sidenote patch failed}{}}
\expandafter\pretocmd\csname\string\marginnote\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: marginnote patch failed}{}}
\def\@textbottom{%
  \ifdim\@mparbottom>\z@ \vskip\z@\@plus.0001fil\@minus1fil
  \else \vskip\z@\@plus.0001fil \fi}
\newcommand{\@gp@scanpages}{%
  \@gp@i=\@ne
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@ifundefined{@gp@pb@\the\@gp@i}{}{%
      \@tempcnta=\@nameuse{@gp@pb@\the\@gp@i}\relax
      \@tempcntb=\@tempcnta
      \@ifundefined{@gp@pe@\the\@gp@i}{%
        \@ifundefined{@gp@pb@\the\numexpr\@gp@i+1\relax}{}{%
          \@tempcntb=\@nameuse{@gp@pb@\the\numexpr\@gp@i+1\relax}\relax}%
      }{\@tempcntb=\@nameuse{@gp@pe@\the\@gp@i}\relax}%
      \ifnum\@tempcntb>\numexpr\@tempcnta+3\relax
        \@tempcntb=\numexpr\@tempcnta+3\relax
      \fi
      \@whilenum\@tempcnta<\numexpr\@tempcntb+1\relax\do{%
        \@ifundefined{@gp@pn@\the\@tempcnta}{}{%
          \global\@namedef{@gp@pt@\the\@gp@i}{}}%
        \advance\@tempcnta\@ne}}%
    \advance\@gp@i\@ne}}
\newcommand{\@gp@closerun}{%
  \ifnum\@gp@s>\z@
    \ifnum\@gp@sum<\numexpr\@gp@minwide-\ifnum\@gp@gen>\@ne 300\else 0\fi\relax
      \@gp@j=\@gp@s
      \@whilenum\@gp@j<\@gp@i\do{%
        \global\@namedef{@gp@sn@\the\@gp@j}{}\advance\@gp@j\@ne}%
    \fi
  \fi
  \@gp@s=\z@ \@gp@sum=\z@}
\newcommand{\@gp@scanruns}{%
  \@gp@i=\@ne \@gp@s=\z@ \@gp@sum=\z@
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@tempswafalse
    \@ifundefined{@gp@np@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@pt@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@rb@\the\@gp@i}{}{%
      \ifnum\@nameuse{@gp@rb@\the\@gp@i}=\@ne \@tempswatrue\fi}%
    \ifnum\@gp@gen>\@ne
      \@ifundefined{@gp@rw@\the\@gp@i}{\@tempswatrue}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\z@ \@tempswatrue\fi}%
    \fi
    \if@tempswa
      \@gp@closerun
    \else
      \ifnum\@gp@s=\z@ \@gp@s=\@gp@i \fi
      \@ifundefined{@gp@rl@\the\@gp@i}{}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\@ne
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*\@gp@ratio\relax
        \else
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*100\relax
        \fi}%
    \fi
    \advance\@gp@i\@ne}%
  \@gp@closerun}
\AtBeginDocument{%
  \@gp@overhang=\dimexpr\marginparwidth+\marginparsep\relax
  \@gp@ratio=\numexpr\dimexpr\textwidth+\@gp@overhang\relax*100/\textwidth\relax
  \@gp@scanpages \@gp@scanruns
  \if@filesw
    \immediate\write\@auxout{\string\@gp@setgen{\ifnum\@gp@gen<\@ne 1\else 2\fi}}%
  \fi}
\AtEndDocument{%
  \if@filesw
    \immediate\write\@auxout{\string\@gp@npar{\the\@gp@parno}}%
    \ifnum\@gp@parno=\@gp@oldnpar\else
      \immediate\write\@auxout{\string\@gp@setgen{1}}%
    \fi
  \fi}
\AddToHook{cmd/section/before}{\global\@gp@adaptivetrue}
\AddToHook{para/before}{%
  \ifinner\@gp@mainparfalse\else
    \@gp@mainpartrue\global\advance\@gp@parno\@ne
  \fi}
\AddToHook{para/begin}{%
  \if@gp@mainpar
    \@gp@mainparfalse
    \@gp@wantwidefalse
    \gdef\@gp@bound{1}%
    \if@gp@adaptive
      \@gp@wantwidetrue
      \gdef\@gp@bound{0}%
      \ifnum\@gp@gen=\z@ \@gp@wantwidefalse \fi
      \@ifundefined{@gp@np@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@pt@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@sn@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \ifnum\@gp@gen>\@ne
        \@ifundefined{@gp@rw@\the\@gp@parno}{\@gp@wantwidefalse}{%
          \ifnum\@nameuse{@gp@rw@\the\@gp@parno}=\z@ \@gp@wantwidefalse\fi}%
      \fi
      \ifdim\dimexpr\pagetotal+3pt\relax<\@mparbottom
        \@gp@wantwidefalse \gdef\@gp@bound{1}%
      \fi
    \fi
    \xdef\@gp@cur{{\the\@gp@parno}{\if@gp@wantwide1\else0\fi}{\@gp@bound}}%
    \global\@gp@openpartrue
    \global\@gp@level=\currentgrouplevel
    \if@filesw
      \setbox\@gp@ibox\lastbox
      \edef\@gp@tmp{\write\@auxout{\string\@gp@pb{\the\@gp@parno}{\noexpand\the\c@page}}}%
      \@gp@tmp
      \ifvoid\@gp@ibox\else\box\@gp@ibox\fi
    \fi
    \if@gp@wantwide
      \if@gp@widebase\else
        \advance\hsize\@gp@overhang \advance\linewidth\@gp@overhang
        \@gp@widebasetrue
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \else
      \if@gp@widebase
        \advance\hsize-\@gp@overhang \advance\linewidth-\@gp@overhang
        \@gp@widebasefalse
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \fi
  \fi}
\AddToHook{para/end}{%
  \if@gp@openpar
    \ifnum\currentgrouplevel=\@gp@level
      \ifnum\lastnodetype>\m@ne
        \if@filesw
          \unskip
          \edef\@gp@tmp{\write\@auxout{\string\@gp@pe{\the\@gp@parno}{\noexpand\the\c@page}}}%
          \@gp@tmp
        \fi
      \fi
    \fi
  \fi}
\AddToHook{para/after}{%
  \ifinner\else
    \if@gp@openpar
      \global\@gp@openparfalse
      \if@filesw
        \edef\@gp@lines{\the\prevgraf}
        \immediate\write\@auxout{\string\@gp@rec\@gp@cur{\@gp@lines}}%
      \fi
    \fi
  \fi}
\makeatother
\expandafter\def\csname paper@GMR25\endcsname{%
  Jan Goedgebeur, Edita M\'a\v{c}ajov\'a and Jarne Renders.
  \href{https://doi.org/10.1016/j.ejc.2025.104127}{\emph{The Frank number and nowhere-zero flows on graphs}}.
  European J.~Combin. \textbf{126} (2025), 104127.
  Numbering follows \href{https://arxiv.org/abs/2305.02133v4}{arXiv:2305.02133v4}.}
\expandafter\def\csname paper@HS21\endcsname{%
  Florian H\"orsch and Zolt\'an Szigeti.
  \href{https://doi.org/10.1016/j.ejc.2020.103292}{\emph{Connectivity of orientations of $3$-edge-connected graphs}}.
  European J.~Combin. \textbf{94} (2021), 103292.}
\expandafter\def\csname paper@J85\endcsname{%
  Fran\c{c}ois Jaeger.
  \href{https://doi.org/10.1016/S0304-0208(08)72993-1}{\emph{A survey of the cycle double cover conjecture}}.
  In: B.~R. Alspach and C.~D. Godsil (eds.), Cycles in Graphs,
  Ann. Discrete Math. \textbf{27}, North-Holland, Amsterdam, 1985, pp.~1--12.}
\expandafter\def\csname paper@KMNS25\endcsname{%
  J\'an Karab\'a\v{s}, Edita M\'a\v{c}ajov\'a, Roman Nedela and Martin \v{S}koviera.
  \href{https://doi.org/10.1016/j.procs.2025.10.292}{\emph{Colouring defect of strong snarks}}.
  Procedia Comput. Sci. \textbf{273} (2025), 149--155.}
\expandafter\def\csname paper@NS96\endcsname{%
  Roman Nedela and Martin \v{S}koviera.
  \href{https://doi.org/10.1002/(SICI)1097-0118(199607)22:3\%3C253::AID-JGT6\%3E3.0.CO;2-L}{\emph{Decompositions and reductions of snarks}}.
  J.~Graph Theory \textbf{22}(3) (1996), 253--279.}
\expandafter\def\csname paper@U26a\endcsname{%
  Nikolay Ulyanov.
  \href{https://hexagonmath.org/2612.10671}{\emph{Graph Puzzles IV.9-preview: Frank number and bipartizing matchings of cycle permutation graphs}}.
  Hexagon preprint 2612.10671 (2026).}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\set}[1]{\{#1\}}
\newcommand{\subhd}[1]{\par\Needspace{4\baselineskip}\smallskip\noindent\textit{#1.}\enspace}
\crefname{equation}{}{}
\allowdisplaybreaks[2]
\newcommand{\fn}{\operatorname{fn}}
\newcommand{\divg}{\operatorname{div}}
\newcommand{\cut}[1]{\delta(#1)}

\title[Graph Puzzles IV.10-preview: Frank number of non-strong snarks]{Graph Puzzles IV.10-preview: Frank number of non-strong snarks}
\author{Nikolay Ulyanov + AI-Slop}
\date{29 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles IV.10-preview: Frank number of non-strong snarks},
  pdfauthor={Nikolay Ulyanov + AI-Slop},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black
}
\begin{document}
\selectlanguage{english}
\maketitle
Nikolay Ulyanov\textsuperscript{*} + AI-Slop%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
The Frank number of a $3$-edge-connected graph is the least number of strong
orientations such that every edge can be deleted from at least one of them
without loss of strong connectivity. Goedgebeur, M\'a\v{c}ajov\'a and Renders
conjectured that the Petersen graph is the only cyclically $4$-edge-connected
graph with Frank number greater than two. A snark is a cyclically
$4$-edge-connected cubic graph of girth at least five with no
$3$-edge-colouring. In the sense of Jaeger, a snark is strong if, for every
edge, deleting the edge and suppressing its two ends leaves a graph with no
$3$-edge-colouring. We prove that every snark other than the Petersen graph
that fails to be strong has Frank number two. This covers the critical and
the bicritical snarks, the hypohamiltonian snarks, all snarks with a circuit
through all vertices but one, and all snarks with a $2$-factor consisting of
two circuits. A snark fails to be strong exactly if it has a $2$-factor with
exactly two odd circuits and an edge joining them. Our proof adapts the
flow method of Goedgebeur,
M\'a\v{c}ajov\'a and Renders. The proof is computer-assisted at one step, a
finite lemma on $4243$ arrangements of chords on paths with at most $23$
vertices, and it uses the search of Goedgebeur, M\'a\v{c}ajov\'a and Renders
through the snarks with at most $36$ vertices.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}

\narrowmeasure
Graphs are finite and simple. A \emph{circuit} is a connected $2$-regular
subgraph. An orientation of a graph is \emph{strong} if every vertex can be
reached from every other vertex along a directed path. An edge is
\emph{deletable} in a strong orientation if the orientation remains strong
after the deletion of its arc. H\"orsch and Szigeti~\bothcite{HS21} defined
the \emph{Frank number} $\fn(G)$ of a $3$-edge-connected graph $G$ as the
least number $k$ for which $G$ has $k$ strong orientations such that every
edge is deletable in at least one of them. They proved that $\fn(G)\le7$ for
every $3$-edge-connected graph $G$ and that the Petersen graph, which we
denote by $P$, has Frank number~$3$ \citep[Theorems~2 and~6]{HS21}. A graph
with an edge cut of three edges has Frank number at least~$2$
\citep[p.~2]{HS21}. So a $3$-edge-connected cubic graph $G$ has Frank
number~$2$ if and only if it has a \emph{Frank pair}: two strong orientations
such that every edge is deletable in at least one of them.

Goedgebeur, M\'a\v{c}ajov\'a and Renders~\bothcite{GMR25} lowered the general
bound to $\fn(G)\le4$ and proved that $\fn(G)=2$ for every $3$-edge-connected
$3$-edge-colourable cubic graph $G$ \citep[Theorems~1 and~2]{GMR25}. A graph
is \emph{cyclically $k$-edge-connected} if every edge cut whose two sides
both contain circuits has at least $k$ edges.
They proposed the following conjecture.

\begin{conjecture}[Goedgebeur, M\'a\v{c}ajov\'a and Renders
{\citep[Conjecture~1]{GMR25}}]\label{conj:gmr}
The Petersen graph is the only cyclically $4$-edge-connected graph with Frank
number greater than~$2$.
\end{conjecture}

In this paper a \emph{snark} is a connected cubic graph of girth at least
five that is cyclically $4$-edge-connected and has no $3$-edge-colouring. By
a computer search, every snark with at most $36$ vertices other than $P$ has
Frank number~$2$ \citep[Proposition~2]{GMR25}.

Let $G$ be a snark. Following Nedela and \v{S}koviera~\bothcite{NS96}, we
call a pair $\set{u,v}$ of distinct vertices of $G$ \emph{non-removable} if
the graph $G-\set{u,v}$ is $3$-edge-colourable. An edge $uv$ of $G$ is
\emph{critical} if its ends form a non-removable pair. For an edge $e$ let
$G\sim e$ be the cubic graph obtained from $G-e$ by suppressing the two
vertices of degree two. The edge $e$ is critical if and only if $G\sim e$ is
$3$-edge-colourable \citep[Proposition~4.2]{NS96}. Jaeger~\bothcite{J85}
called a snark $G$ \emph{strong} if $G\sim e$ has no $3$-edge-colouring for
every edge $e$. So the strong snarks are the snarks without a critical edge,
and we call a snark \emph{non-strong} if it has a critical edge. A snark is
\emph{critical} if all its edges are critical, and \emph{bicritical} if every
pair of distinct vertices is non-removable \citep[Section~4]{NS96}.
Our main result is the following theorem.

\begin{theorem}\label{thm:main}
Every non-strong snark other than the Petersen graph has Frank number two.
\end{theorem}

An edge $uv$ of a snark $G$ is critical if and only if $G$ has a $2$-factor
with exactly two odd circuits, one through $u$ and the other through $v$
(\Cref{main:twofactor}). Goedgebeur, M\'a\v{c}ajov\'a and Renders gave two
sufficient conditions for Frank number~$2$ that start from a $2$-factor with
exactly two odd circuits \citep[Theorems~3 and~4]{GMR25}, and they applied
these conditions in their computer search. By \Cref{thm:main}, for a snark
other than $P$ it suffices that such a $2$-factor exists and that some edge
joins its two odd circuits. A graph is \emph{hypohamiltonian} if it has no
Hamilton circuit and the deletion of any vertex leaves a graph with a
Hamilton circuit.
\Cref{thm:main} applies to the following classes of snarks.

\begin{corollary}\label{cor:classes}
Let $G$ be a snark other than the Petersen graph. Then $\fn(G)=2$ in each of
the following cases.
\begin{enumerate}
\item $G$ is critical or bicritical.
\item $G$ is hypohamiltonian or, more generally, some circuit of $G$ contains
all vertices of $G$ but one.
\item $G$ has a $2$-factor that consists of two circuits.
\end{enumerate}
\end{corollary}

The snarks in (iii) include the permutation snarks, whose vertex set is
covered by two disjoint induced circuits. For these graphs the Frank number
was determined in~\bothcite{U26a} by a different argument, which uses no
computer and gives a linear-time algorithm given the two induced circuits.
We use three lemmas of that paper on cuts and signed edge assignments. The \emph{colouring defect} of a
cubic graph is the least number of edges left uncovered by three perfect
matchings. Karab\'a\v{s}, M\'a\v{c}ajov\'a, Nedela and
\v{S}koviera~\bothcite{KMNS25} state that every strong snark has colouring
defect at least~$6$ and sketch a proof \citep[Theorem~1.1]{KMNS25}. Given
this bound, \Cref{thm:main} applies to every snark other than $P$ of colouring defect at
most~$5$. By \Cref{thm:main}, a snark other than $P$ whose Frank number is
greater than~$2$ is strong.

We obtain strong orientations from integer-valued assignments on the edges,
as in~\citep{GMR25}. Two assignments $F$ and $U$ with values in
$\set{-1,0,1}$, each a sum of directed circuits and directed paths taken
from a colouring, are combined to $f=F+2U$ and $g=2F-U$. Every edge has
weight one in exactly one of $f$ and $g$. Suppose that $f$ gives a strong orientation.
If an arc of weight one passes the local test of \Cref{sec:pre} but is
not deletable, it is the sole exit of one side of a cyclic edge cut.
The divergence of $f$ bounds the size of this cut. The proof of
\Cref{thm:main} has four parts.

First, if a critical edge and a non-critical edge of a snark have a common
end, then the snark has a Frank pair (\Cref{thm:adjacent}). Since a snark is
connected, a non-strong snark without a Frank pair is critical. Second, a
critical snark with a cyclic edge cut of four edges has a Frank pair
(\Cref{thm:fourcut}). Here the two sides of a suitable cut are coloured
separately, and a count of colourings shows that the pieces can be joined.
Third, let $G$ be a cyclically $5$-edge-connected snark with a critical edge
and without a Frank pair. Then some circuit of $G$ contains all vertices of
$G$ but one (\Cref{thm:onecrit}). Fourth, a cyclically $5$-edge-connected
snark other than $P$ with such a circuit has a Frank pair
(\Cref{thm:nearham}). This last part is the longest. A circuit through all
vertices but one can be rerouted in many ways, and the absence of a Frank
pair forces the chords of every such circuit into a rigid pattern. The
pattern is excluded for graphs with at least $38$ vertices by an analysis of
the cyclic edge cuts with five and six edges. This analysis uses a finite
computation, which examines $4243$ arrangements of chords on paths with at
most $23$ vertices (\Cref{nh:finite}). The graphs with at most $36$ vertices
are covered by~\citep[Proposition~2]{GMR25}.

\Cref{sec:pre} collects the facts on orientations, cuts and colourings.
\Cref{sec:adj,sec:onecrit,sec:nearham,sec:fourcut} prove the four theorems
above, and \Cref{sec:main} proves \Cref{thm:main} and \Cref{cor:classes}.

\adaptivemeasure

\section{Orientations, cuts and colourings}\label{sec:pre}

\subhd{Sole exits and the local test}
Let $D$ be an orientation of a connected graph $H$, and let $S$ be a
non-empty proper subset of $V(H)$. We write $\cut S$ for the set of edges
with exactly one end in $S$, and $d(S)=\abs{\cut S}$. An arc \emph{leaves}
$S$ if its tail is in $S$ and its head is outside $S$, and it \emph{enters}
$S$ if it leaves $V(H)\setminus S$. An arc $a$ is the \emph{sole exit} of $S$
if $a$ leaves $S$ and no other arc leaves $S$. The sets $S$ and
$V(H)\setminus S$ are the \emph{shores} of the edge cut $\cut S$, and the cut
is \emph{cyclic} if both shores induce subgraphs containing circuits. We say
that a vertex set \emph{contains a circuit} if the subgraph induced by it
does.
The first lemma characterises the deletable arcs.

\begin{lemma}[{\citep[Lemma~2.1]{U26a}}]\label{pre:exit}
An arc $a$ of a strong orientation is deletable if and only if $a$ is the
sole exit of no vertex set.
\end{lemma}

For most arcs, deletability will follow from a condition at the two ends of
the arc.

\begin{definition}\label{pre:localdef}
Let $a=xy$ be an arc with tail $x$ and head $y$. It \emph{passes the local
test at $x$} if another arc has tail $x$, and it \emph{passes the local test
at $y$} if another arc has head $y$. It \emph{passes the local test} if it
passes at both ends.
\end{definition}

For an arc that passes this test, only cyclic cuts have to be considered.

\begin{lemma}[{\citep[Lemma~2.2]{U26a}}]\label{pre:local}
Let $a$ be an arc of a strong orientation that passes the local test. If $a$
is the sole exit of $S$, then $\cut S$ is a cyclic cut.
\end{lemma}

\subhd{Small edge cuts} The next lemma collects the facts on small edge cuts that we use.

\begin{lemma}\label{pre:cuts}
Let $G$ be a connected cubic graph.
\begin{enumerate}
\item If a set $S$ of $k\ge1$ vertices induces a forest with $h$ components,
then $d(S)=k+2h$.
\item If $G$ is a snark, then every edge cut $\cut S$ with $S$ non-empty and
proper has size at least three. If $d(S)=3$, then $S$ or its complement
consists of a single vertex. In particular, $G$ is $3$-edge-connected and
$G-e$ is connected for every edge $e$.
\end{enumerate}
\end{lemma}

\begin{proof}
A forest on $k$ vertices with $h$ components has $k-h$ edges, so
$d(S)=3k-2(k-h)=k+2h$. This proves (i). For (ii), suppose that $d(S)\le3$.
Since $G$ is cyclically $4$-edge-connected, $\cut S$ is not a cyclic cut,
and one of $S$ and $V(G)\setminus S$ induces a forest. By (i) we have
$k+2h\le3$ for this forest, so $k=h=1$ and $d(S)=3$.
\end{proof}

\subhd{Signed edge assignments}
Fix a reference direction for every edge of a graph $H$. An \emph{assignment}
is a function $h\colon E(H)\to\mathbb Z$. Reversing the reference direction
of an edge and changing the sign of its value describes the same assignment.
For $h(e)\ne0$ the \emph{direction} of $e$ in $h$ is the one in which its
value is positive, and $\abs{h(e)}$ is its \emph{weight}; an edge of weight
one is a \emph{unit} edge. If $h$ has no zero values, then it is
\emph{nowhere-zero}, and the directions of the edges form
\emph{the orientation given by $h$}. For a vertex set $S$ let
\[
 \divg_h(S)=\text{(weight leaving $S$)}-\text{(weight entering $S$)}.
\]
Edges inside $S$ contribute zero to $\sum_{t\in S}\divg_h(\set t)$, so
$\divg_h(S)$ equals this sum. We write $\divg_h(t)$ for $\divg_h(\set t)$. An
assignment with $\divg_h(t)=0$ at every vertex $t$ is a \emph{circulation}.
The next lemma gives two conditions under which an assignment defines a strong
orientation.

\begin{lemma}\label{pre:strong}
\begin{enumerate}
\item If $h$ is a nowhere-zero circulation on a connected graph, then the
orientation given by $h$ is strong.
\item If $h$ is a nowhere-zero assignment on a snark $G$ and
$\abs{\divg_h(S)}\le2$ for every vertex set $S$, then the orientation given
by $h$ is strong.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose that no arc leaves a non-empty proper vertex set $S$. All edges of
$\cut S$ enter $S$, and $\divg_h(S)\le-d(S)$. In (i) we have $d(S)\ge1$,
contradicting $\divg_h(S)=0$. In (ii) we have $d(S)\ge3$ by
\Cref{pre:cuts}, contradicting $\divg_h(S)\ge-2$.
\end{proof}

A sole exit bounds the size of a cut in terms of the divergence.

\begin{lemma}\label{pre:weight}
Let $h$ be a nowhere-zero assignment on a graph, and let an arc $a$ of
weight $w$ be the sole exit of $S$ in the orientation given by $h$. Then the
other edges of $\cut S$ enter $S$ and have total weight $w-\divg_h(S)$.
Hence $d(S)\le 1+w-\divg_h(S)$.
\end{lemma}

\begin{proof}
By definition, $\divg_h(S)$ is $w$ minus the total weight of the other edges
of $\cut S$, and each of these has weight at least one.
\end{proof}

Together with \Cref{pre:local}, this bound gives a criterion for deletability
in terms of divergences.

\begin{lemma}\label{pre:unit}
Let $G$ be a cyclically $k$-edge-connected snark, where $k\ge4$, and let $h$
be a nowhere-zero assignment on $G$ that gives a strong orientation. Let $a$
be an arc of weight $w$ that passes the local test. If
$\divg_h(S)\ge w+2-k$ for every vertex set $S$ that contains the tail of $a$
and avoids its head, then $a$ is deletable.

In particular, let $k=5$ and let $a$ pass the local test. Then $a$ is
deletable if $w=1$ and $\divg_h(S)\ge-2$ for all such $S$, and also if $w=2$
and $\divg_h(S)\ge-1$ for all such $S$.
\end{lemma}

\begin{proof}
Suppose that $a$ is not deletable. By \Cref{pre:exit,pre:local}, it is the
sole exit of a set $S$ for which $\cut S$ is a cyclic cut, so $d(S)\ge k$.
By \Cref{pre:weight}, $\divg_h(S)\le1+w-d(S)\le w+1-k$, a contradiction.
\end{proof}

For unit arcs the local test is easy to verify.

\begin{lemma}\label{pre:zero}
Let $h$ be a nowhere-zero assignment on a cubic graph. A unit arc passes the
local test at each of its ends that has divergence zero.
\end{lemma}

\begin{proof}
Let $a$ be a unit arc with an end $t$ such that $\divg_h(t)=0$. If $a$
failed the test at $t$, the other two edges at $t$ would both have the
opposite direction with respect to $t$. Their total weight is at least two,
and it would have to equal the weight of $a$, which is one.
\end{proof}

The divergence is additive: $\divg_{F+2U}=\divg_F+2\divg_U$ and
$\divg_{2F-U}=2\divg_F-\divg_U$ for all assignments $F$ and $U$.
We shall combine two assignments $F$ and $U$ as follows.

\begin{lemma}[{\citep[Lemma~2.7]{U26a}}]\label{pre:comb}
Let $F$ and $U$ be assignments on $H$ with values in $\set{-1,0,1}$ such
that every edge has a non-zero value in at least one of them. Put
\[
 f=F+2U,\qquad g=2F-U .
\]
Then $f$ and $g$ are nowhere-zero. The direction of an edge in $f$ is its
direction in $U$ if $U\ne0$ on it, and its direction in $F$ otherwise. The
direction of an edge in $g$ is its direction in $F$ if $F\ne0$ on it, and the
reverse of its direction in $U$ otherwise. The weights are as follows.
\begin{center}
\begin{tabular}{lcc}
\toprule
Edge & weight in $f$ & weight in $g$\\
\midrule
$F\ne0$, $U=0$ & $1$ & $2$\\
$F=0$, $U\ne0$ & $2$ & $1$\\
$F=U\ne0$ & $3$ & $1$\\
$F=-U\ne0$ & $1$ & $3$\\
\bottomrule
\end{tabular}
\end{center}
In particular, every edge is a unit edge in exactly one of $f$ and $g$.
\end{lemma}

When $F=U\ne0$ on an edge we say that $F$ and $U$ \emph{agree} on it, and
when $F=-U\ne0$ that they \emph{disagree}.

\subhd{Colourings of graphs with terminals}
Let $G$ be a cubic graph and let $W$ be a proper subset of $V(G)$. We
delete $W$ and keep, for every edge of $\cut W$, the half-edge at its end
outside $W$. These half-edges are the \emph{terminals} of $G-W$. Every
vertex of $G-W$ is then incident with exactly three edges and terminals, and
two terminals can be incident with the same vertex. A
\emph{colouring} of $G-W$ assigns one of three colours to each edge and each
terminal so that the three colours at every vertex are different. Every
$3$-edge-colouring of the graph $G-W$ extends to a colouring in this sense:
at each vertex, give the missing colours to the terminals bijectively. So
$G-W$ is $3$-edge-colourable if and only if it has a colouring. For the
vertex set $S=V(G)\setminus W$ we also speak of the terminals and the
colourings \emph{of $S$}; the terminals of $S$ correspond to the edges of
$\cut S$.
\emph{Restoring} a vertex $t\in W$ means passing from $G-W$ to
$G-(W\setminus\set t)$. Terminals of $G-W$ belonging to edges at $t$ become
edges and keep their colours, and the other edges at $t$ give new terminals
at $t$.
The numbers of terminals of the three colours are related by the following
parity lemma.

\begin{lemma}\label{pre:parity}
In every colouring of $G-W$, the number of terminals of a given colour is
congruent to $\abs{V(G)\setminus W}$ modulo two.
\end{lemma}

\begin{proof}
Each vertex of $G-W$ is incident with exactly one edge or terminal of the
given colour. Edges of this colour cover two vertices each, and terminals
cover one.
\end{proof}

Let $A$ and $B$ be two colours. The edges and terminals of colours $A$ and
$B$ form disjoint circuits and paths, which we call $AB$-circuits and
$AB$-paths. Each $AB$-path begins and ends with a terminal, and every
terminal of colour $A$ or $B$ is at an end of exactly one $AB$-path; a path
can consist of one vertex and two terminals. \emph{Switching} an $AB$-path
or an $AB$-circuit means exchanging the colours $A$ and $B$ on it. The
result is again a colouring, and the terminals whose colour changes are
exactly the two at the ends of a switched path.
The next lemma collects the properties of the colourings of $G-\set{u,v}$ for
an edge $uv$.

\begin{lemma}\label{pre:critical}
Let $uv$ be an edge of a snark $G$. Let $p,q$ be the neighbours of $u$ other
than $v$, and let $r,s$ be the neighbours of $v$ other than $u$.
\begin{enumerate}
\item The vertices $p,q,r,s$ are distinct, and $G-\set{u,v}$ has exactly
four terminals, one at each of them.
\end{enumerate}
We call the terminals at $p,q,r,s$ by the names of these vertices. Suppose
that $uv$ is critical.
\begin{enumerate}\setcounter{enumi}{1}
\item In every colouring of $G-\set{u,v}$ the terminals $p$ and $q$ have the
same colour, and the terminals $r$ and $s$ have the same colour.
\item In every colouring of $G-\set{u,v}$, if $A$ is the colour of $p$ and
$q$ and $B\ne A$ is another colour, then the $AB$-path that begins at $p$
ends at $q$. The corresponding statement holds for $r$ and $s$.
\item For any two different colours $X$ and $Y$, the graph $G-\set{u,v}$ has
a colouring in which all four terminals have colour $X$, and a colouring in
which $p,q$ have colour $X$ and $r,s$ have colour $Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Since $G$ is simple, $p\ne q$ and $r\ne s$. A common neighbour of $u$
and $v$ would give a triangle, so $\set{p,q}$ and $\set{r,s}$ are disjoint,
and each of the four vertices has exactly one neighbour in $\set{u,v}$.

(ii) The graph $G-\set{u,v}$ has an even number of vertices, so by
\Cref{pre:parity} every colour occurs an even number of times on the four
terminals. If $p$ and $q$ have different colours $A$ and $B$, then $r$ and
$s$ have the colours $A$ and $B$ in some order. Restoring $u$ and $v$ and
giving the third colour to $uv$ yields a $3$-edge-colouring of $G$, a
contradiction. So $p$ and $q$ have the same colour, and by parity so do $r$
and $s$.

(iii) Suppose that the $AB$-path beginning at $p$ ends at $r$ or $s$. After
switching it, $p$ has colour $B$ and $q$ has colour $A$, contradicting (ii).
The proof for $r$ and $s$ is the same.

(iv) Take any colouring; one exists because $uv$ is critical. Let $A$ be the
colour of $p$ and $q$. If $r$ and $s$ also have colour $A$, choose $B\ne A$,
and otherwise let $B$ be the colour of $r$ and $s$. By (iii) the $AB$-path
beginning at $p$ ends at $q$. Switching it changes the colours of $p$ and
$q$ from $A$ to $B$ and leaves those of $r$ and $s$ unchanged. Thus we have
a colouring with four equal terminals and one with two differently coloured
pairs. Permuting the three colours gives the prescribed names.
\end{proof}

\section{A critical edge adjacent to a non-critical edge}\label{sec:adj}

In this section $G$ is a snark; cyclic edge-connectivity four is allowed. We
first give a condition under which one critical edge yields a Frank pair, and
then show that the condition can be met at a critical edge that has a
common end with a non-critical edge.

\subhd{The orientation criterion}
Let $uv$ be a critical edge, let $p,q$ be the other neighbours of $u$, and
let $r,s$ be the other neighbours of $v$. Consider a colouring of
$G-\set{u,v}$ in which all four terminals have colour $X$, and let $Y,Z$ be
the other two colours. The $YZ$-circuits then cover all vertices of
$G-\set{u,v}$, and each of them has even length. For two vertices on one
such circuit, the lengths of the two arcs between them have the same parity,
and we say accordingly that the vertices are at \emph{odd} or at \emph{even}
distance on the circuit.
The next lemma is the criterion from which the theorem of this section is
derived.

\begin{lemma}\label{adj:criterion}
Let $uv$ be a critical edge of a snark $G$, and let $p\ne v$ be a neighbour
of $u$ and $r\ne u$ a neighbour of $v$. Suppose that $G-\set{u,v}$ has a
colouring in which all four terminals have colour $X$ and in which $p$ and
$r$ are on different $YZ$-circuits or at odd distance on one $YZ$-circuit.
Then $G$ has a Frank pair.
\end{lemma}

\begin{proof}
Let $q$ and $s$ be the remaining neighbours of $u$ and $v$. Let $H=G-uv$,
which is connected by \Cref{pre:cuts}. Give the edges $up,uq,vr,vs$ of $H$
the colour $X$ and keep the colours of all other edges.

\emph{The circulations.} Every vertex of $H$ is incident with exactly two
edges of colours $X$ and $Y$: these are the two $X$-edges at $u$ and at $v$,
and one edge of each colour elsewhere. So the edges of colours $X$ and $Y$
form disjoint circuits covering $V(H)$. By \Cref{pre:critical}(iii) the
$XY$-path of $G-\set{u,v}$ beginning at $p$ ends at $q$. Hence the circuit
$C_u$ through $u$ consists of $u$ and this path, and it is different from the
circuit $C_v$ through $v$. Direct $C_u$ so that $pu$ is directed from $p$ to
$u$, direct $C_v$ so that $vr$ is directed from $v$ to $r$, and direct the
remaining $XY$-circuits cyclically in any way. Let $F$ be the assignment on
$H$ with value one along these directed circuits and zero on the edges of
colour $Z$.

Next we direct the $YZ$-circuits cyclically so that the $Y$-edge at $p$
leaves $p$ and the $Y$-edge at $r$ enters $r$. If $p$ and $r$ are on
different circuits, the two directions are chosen independently. Suppose
that they are on the same circuit $C$. In a cyclic direction of $C$ the
$Y$-edges leave the vertices of one of the two bipartition classes of the
even circuit $C$ and enter those of the other. Since $p$ and $r$ are at odd
distance, they are in different classes, and one of the two directions of $C$
is as required. Let $U$ be the assignment with value one along the directed
$YZ$-circuits and zero on the edges of colour $X$.

Both $F$ and $U$ are circulations on $H$, and every edge of $H$ is non-zero
in at least one of them. Let $f=F+2U$ and $g=2F-U$. By \Cref{pre:comb} these
are nowhere-zero circulations on $H$, and by \Cref{pre:strong}(i) both give
strong orientations of $H$. Extend them to $G$ by directing $uv$ from $u$ to
$v$ in $f$ and from $v$ to $u$ in $g$. The two orientations of $G$ are
strong, and $uv$ is deletable in both.

\emph{Edges not incident with $u$ or $v$.} Let $e$ be an edge of $H$ that is
a unit edge in $h\in\set{f,g}$, and suppose that $e$ is the sole exit of a
set $S$ in the corresponding orientation of $G$. Since $h$ is a circulation
on $H$ and $e$ is the only arc of $H$ leaving $S$, the weight entering $S$ in
$H$ is one. So $\cut S$ contains exactly two edges of $H$, and
$d(S)\le3$ in $G$. By \Cref{pre:cuts}, $d(S)=3$ and one of $S$ and
$V(G)\setminus S$ is a single vertex. Moreover $uv\in\cut S$, so this vertex
is $u$ or $v$, and $e$ is incident with it. Consequently every edge of $H$
incident with neither $u$ nor $v$ is deletable in the orientation in which
it is a unit edge. By \Cref{pre:comb} there is exactly one such orientation.

\emph{The edges $uq$ and $vs$.} These edges have colour $X$, so they have the
direction of $F$ in both orientations and weight one in $f$. The
direction of $C_u$ is $p\to u\to q$ at $u$, and that of $C_v$ is
$s\to v\to r$ at $v$. Suppose that $uq$ is the sole exit of $S$ in $f$. By
the preceding paragraph, $uv\in\cut S$. Since $u\in S$, we have $v\notin S$,
and the arc from $u$ to $v$ also leaves $S$, a contradiction. Suppose that
$sv$ is the sole exit of $S$ in $f$. Again $uv\in\cut S$. Since $v\notin S$,
we have $u\in S$, and the arc from $u$ to $v$ leaves $S$, a contradiction. So
$uq$ and $vs$ are deletable in $f$.

\emph{The edges $pu$ and $vr$.} We use $g$, in which these edges have weight
two and the directions $p\to u$ and $v\to r$, while $uv$ is directed from
$v$ to $u$. Suppose that $pu$ is the sole exit of $S$ in $g$. Then $p\in S$
and $u\notin S$. If $v\in S$, then the arc from $v$ to $u$ leaves $S$ as
well, so $v\notin S$ and $uv\notin\cut S$. As $g$ is a circulation on $H$,
the other edges of $\cut S$ have total weight two, and $d(S)\le3$. The
complement of $S$ contains $u$ and $v$, so \Cref{pre:cuts} gives
$S=\set p$. The $Y$-edge at $p$ leaves $p$ in $U$, so the $Z$-edge at $p$
enters $p$ in $U$. On this edge $g=-U$, so it leaves $p$ in $g$. It is a
second arc leaving $S$, a contradiction.

Suppose that $vr$ is the sole exit of $S$ in $g$. Then $v\in S$ and
$r\notin S$. If $u\notin S$, then the arc from $v$ to $u$ leaves $S$ as well,
so $u\in S$ and $uv\notin\cut S$. As before, $d(S)\le3$, and since $S$
contains $u$ and $v$, the complement of $S$ is $\set r$. The $Y$-edge at $r$
enters $r$ in $U$, so the $Z$-edge at $r$ leaves $r$ in $U$ and enters $r$ in
$g$. It is a second arc leaving $S$, a contradiction. So $pu$ and $vr$ are
deletable in $g$ by \Cref{pre:exit}.

Every edge of $G$ is deletable in at least one of the two orientations.
\end{proof}

\subhd{Six terminals}
Suppose now that $uv$ is a critical edge and $up$ is a non-critical edge of
$G$. Let $q$ be the third neighbour of $u$, let $r$ be one of the neighbours
of $v$ other than $u$, and let $s$ be the other one. Since $G$ has girth at
least five, $p,u,v,r$ is an induced path. Let
\[
 N=G-\set{p,u,v,r}.
\]
It has six terminals: two terminals $a,b$ belonging to the edges at $p$, one
terminal belonging to $uq$, one terminal belonging to $vs$, and two terminals
$c,d$ belonging to the edges at $r$. We denote the terminals belonging to
$uq$ and $vs$ by $q$ and $s$. Two of the six terminals can be incident with
the same vertex of $N$; the letters refer to the half-edges.
The colours of these terminals restrict each other as follows.

\begin{lemma}\label{adj:restriction}
If $c$ and $d$ have different colours in a colouring of $N$, then the
terminals $a,b,q$ have three different colours.
\end{lemma}

\begin{proof}
Restore $r$, and let $t$ be the new terminal at $r$, which belongs to the
edge $rv$. It receives the colour different from those of $c$ and $d$, and we
have a colouring of $G-\set{p,u,v}$ with the five terminals $a,b,q,s,t$. This
graph has an odd number of vertices, so by \Cref{pre:parity} each colour
occurs an odd number of times on the five terminals. Hence one colour occurs
three times and each of the other two occurs once.

Suppose that $a$ and $b$ have the same colour. Then this is the colour that
occurs three times, and $q,s,t$ have three different colours. Restore $v$.
The edges $vs$ and $vr$ have the different colours of $s$ and $t$, and the
new terminal at $v$, which belongs to $vu$, receives the third colour. This
is a colouring of $G-\set{u,p}$, contradicting that $up$ is non-critical. So
$a$ and $b$ have different colours.

Restore $p$ in the colouring of $G-\set{p,u,v}$. The new terminal at $p$,
which belongs to $pu$, receives the colour different from those of $a$ and
$b$. We now have a colouring of $G-\set{u,v}$, and by
\Cref{pre:critical}(ii) the terminals belonging to $up$ and $uq$ have the
same colour. So the colour of $q$ differs from those of $a$ and $b$.
\end{proof}

For $i\in\set{X,Y,Z}$ let $N_i$ be the set of colourings of $N$ in which $q$
and $s$ have colour $X$, $a$ and $b$ have colour $Y$, and $c$ and $d$ have
colour $i$. In a colouring from $N_Y\cup N_Z$ the terminals of colours $Y$
and $Z$ are $a,b,c,d$, so there are exactly two $YZ$-paths and they join
these four terminals in pairs. We call the colouring \emph{crossing} if each
of the two paths joins one of $a,b$ to one of $c,d$. Otherwise one path joins
$a$ to $b$ and the other joins $c$ to $d$.
The next lemma compares the three sets and their crossing colourings.

\begin{lemma}\label{adj:count}
We have $\abs{N_X}=\abs{N_Y}=\abs{N_Z}$, and the sets $N_Y$ and $N_Z$ contain
the same number of crossing colourings.
\end{lemma}

\begin{proof}
Let $i\in\set{Y,Z}$, and consider the $Xi$-path $K$ beginning at $c$ in a
colouring from $N_X\cup N_i$. We claim that $K$ ends at $d$. Suppose that it
ends at another terminal, and switch it. The colour of $c$ changes and that
of $d$ does not, so $c$ and $d$ have different colours afterwards. By
\Cref{adj:restriction}, the terminals $a,b,q$ then have three different
colours. Before the switch their colours are $Y,Y,X$, and at most one of
them changes. If none changes or only $q$ changes, then $a$ and $b$ still
have the same colour. If $a$ or $b$ changes, then $i=Y$, since the switch
affects only terminals of colours $X$ and $i$; the new colour is $X$, which
is the colour of $q$. In each case two of the three colours are equal, a
contradiction.

So $K$ joins $c$ to $d$, and switching it exchanges the colours $X$ and $i$
at $c$ and $d$ and leaves the other terminals unchanged. This maps $N_X$ to
$N_i$ and $N_i$ to $N_X$. After the switch, the $Xi$-path beginning at $c$ is
again $K$, so the two maps are inverse to each other, and
$\abs{N_X}=\abs{N_i}$.

In a colouring from $N_Y\cup N_Z$ that is not crossing, one $YZ$-path joins
$c$ to $d$. Switching this path gives, in the same way, a bijection between
the non-crossing colourings in $N_Y$ and those in $N_Z$: the pairing of
$a,b,c,d$ by $YZ$-paths does not change. All these sets are finite, and the
second assertion follows by subtraction.
\end{proof}

The proof of \Cref{thm:adjacent} starts from a colouring with the following
parity property.

\begin{lemma}\label{adj:odd}
Let $uv$ be a critical edge and $up$ a non-critical edge of a snark $G$, and
let $r$ be a neighbour of $v$ other than $u$. Then $G-\set{u,v}$ has a
colouring in which all four terminals have colour $X$ and in which $p$ and
$r$ are on different $YZ$-circuits or at odd distance on one $YZ$-circuit.
\end{lemma}

\begin{proof}
Choose $q,s$, $N$ and the terminals $a,b,c,d$ as above. By
\Cref{pre:critical}(iv), $G-\set{u,v}$ has a colouring $\varphi$ in which
all four terminals have colour $X$. We may assume that $p$ and $r$ are at
even distance on a $YZ$-circuit $C$ of $\varphi$.

Delete $p$ and $r$ and keep the colours. This gives a colouring of $N$ in
which $q$ and $s$ have colour $X$, one of $a,b$ has colour $Y$ and the other
has colour $Z$, and the same holds for $c,d$. Since $p$ and $r$ are not
adjacent, both arcs of $C$ between $p$ and $r$ have interior vertices, and
they become two $YZ$-paths, each joining one of $a,b$ to one of $c,d$. The
terminals at the ends of such a path come from the first and the last edge of
the arc. Each arc has an even number of edges, so these two edges have
different colours. Hence one of the two paths has colour $Z$ at its end among
$a,b$ and colour $Y$ at its end among $c,d$. Switch this path. Now $a$ and
$b$ have colour $Y$, and $c$ and $d$ have colour $Z$, while $q$ and $s$ still
have colour $X$. The result is a crossing colouring in $N_Z$.

By \Cref{adj:count} there is a crossing colouring in $N_Y$. In it, the
terminals $a,b,c,d$ all have colour $Y$, and two $YZ$-paths join $\set{a,b}$
to $\set{c,d}$. Switch one of these paths. Both ends of the switched path now
have colour $Z$, and both ends of the other path have colour $Y$. Thus $a$
and $b$ have different colours among $Y,Z$, and so have $c$ and $d$. Restore
$p$ and $r$; their terminals, belonging to $pu$ and $rv$, receive colour $X$.
We obtain a colouring of $G-\set{u,v}$ in which all four terminals have
colour $X$. The two paths and the vertices $p$ and $r$ form one
$YZ$-circuit. On each of its two arcs between $p$ and $r$ the first and the
last edge have the same colour, so each arc has odd length, and $p$ and $r$
are at odd distance.
\end{proof}

We can now prove the theorem on a critical edge adjacent to a non-critical
edge.

\begin{theorem}\label{thm:adjacent}
If a critical edge and a non-critical edge of a snark $G$ have a common end,
then $G$ has a Frank pair.
\end{theorem}

\begin{proof}
Let $u$ be the common end, let $uv$ be the critical edge and $up$ the
non-critical edge, and let $r$ be a neighbour of $v$ other than $u$. The
colouring of \Cref{adj:odd} satisfies the hypothesis of
\Cref{adj:criterion}, so $G$ has a Frank pair.
\end{proof}

\section{One critical edge in a cyclically 5-edge-connected snark}
\label{sec:onecrit}

\Needspace{11\baselineskip}
Throughout this section $G$ is a cyclically $5$-edge-connected snark. We
prove the following theorem.

\begin{theorem}\label{thm:onecrit}
Let $G$ be a cyclically $5$-edge-connected snark that has a critical edge and
has no Frank pair. Then $G$ has a circuit that contains all vertices of $G$
but one.
\end{theorem}

The proof has three steps. A critical edge gives a $2$-factor of $G-w$, for
some vertex $w$, whose only odd circuit contains the three neighbours of $w$.
A sufficient condition for a Frank pair is then formulated in terms of such a
$2$-factor. Finally, we choose the odd circuit as long as possible and show
that it covers $G-w$.

\subhd{A circuit through the three neighbours of a vertex}
Let $uv$ be a critical edge, let $P$ be the set of the two neighbours of $u$
other than $v$, and let $Q$ be the set of the two neighbours of $v$ other than
$u$. By \Cref{pre:critical}(iv) we can fix a colouring of $G-\set{u,v}$ in
which the terminals at $P$ have colour $X$ and those at $Q$ have colour $Y$.
Let $H=G-uv$, and give the edges of $H$ at $u$ the colour $X$ and those at $v$
the colour $Y$.

In $H$, the edges of colours $X$ and $Z$ form disjoint circuits covering
$V(G)\setminus\set v$, and the edges of colours $Y$ and $Z$ form disjoint
circuits covering $V(G)\setminus\set u$. We call them the $XZ$-circuits and
the $YZ$-circuits of $H$. The $XZ$-circuit through $u$ contains $P$, and the
$YZ$-circuit through $v$ contains $Q$.

Let $p\in P$ and $r\in Q$. A \emph{$(p,r)$-direction} consists of a cyclic
direction of every $XZ$-circuit and every $YZ$-circuit of $H$ such that $up$
is directed from $u$ to $p$ and $rv$ is directed from $r$ to $v$. It defines
circulations $F$ and $U$ on $H$, with value one along the directed
$XZ$-circuits and along the directed $YZ$-circuits, respectively, and value
zero on the other edges. For a vertex $t\notin\set{u,v}$ let
$\varepsilon(t)=1$ if the $X$-edge at $t$ leaves $t$ in $F$, and
$\varepsilon(t)=-1$ otherwise; let $\eta(t)=1$ if the $Y$-edge at $t$ leaves
$t$ in $U$, and $\eta(t)=-1$ otherwise. Thus $\varepsilon(p)=-1$ and
$\eta(r)=1$.
The next lemma gives a Frank pair from a $(p,r)$-direction with suitable
signs.

\begin{lemma}\label{oc:claim}
If for some $p\in P$ and $r\in Q$ there is a $(p,r)$-direction with
$\eta(p)=-1$ and $\varepsilon(r)=1$, then $G$ has a Frank pair.
\end{lemma}

\begin{proof}
Let $P=\set{p,q}$ and $Q=\set{r,s}$. Every edge of $H$ is non-zero in $F$ or
$U$. Let $f_0=F+2U$ and $g_0=2F-U$, which are nowhere-zero circulations on $H$
by \Cref{pre:comb}. At a vertex $t\notin\set{u,v}$, with
$\varepsilon=\varepsilon(t)$ and $\eta=\eta(t)$, the $Z$-edge has outward
value $-\varepsilon$ in $F$ and $-\eta$ in $U$. The outward values at $t$ are
therefore as follows.
\begin{center}
\begin{tabular}{lccc}
\toprule
 & $X$-edge & $Y$-edge & $Z$-edge\\
\midrule
$f_0$ & $\varepsilon$ & $2\eta$ & $-\varepsilon-2\eta$\\
$g_0$ & $2\varepsilon$ & $-\eta$ & $-2\varepsilon+\eta$\\
\bottomrule
\end{tabular}
\end{center}

Define $f$ on $G$ from $f_0$ by reversing the edge $up$, which has weight one
and is directed from $u$ to $p$ in $f_0$, and adding $uv$ with weight one,
directed from $u$ to $v$. Define $g$ on $G$ from $g_0$ by adding $uv$ with
weight one, directed from $u$ to $v$. The non-zero divergences are
\begin{align*}
 &\divg_f(p)=2,\quad \divg_f(u)=-2+1=-1,\quad \divg_f(v)=-1,\\
 &\divg_g(u)=1,\quad \divg_g(v)=-1 .
\end{align*}
So $-2\le\divg_f(S)\le2$ and $-1\le\divg_g(S)\le1$ for every vertex set $S$,
and both orientations are strong by \Cref{pre:strong}(ii). Since $G$ is
cyclically $5$-edge-connected, \Cref{pre:unit} shows that in $f$ and in $g$
every unit arc that passes the local test is deletable. We go through the
edges of $G$.

\emph{Edges with both ends outside $\set{u,v}$.} By \Cref{pre:comb} such an
edge $e$ is a unit edge in $f$ or in $g$. If both its ends have divergence
zero in this assignment, then $e$ passes the local test by \Cref{pre:zero}
and is deletable. The only vertex outside $\set{u,v}$ with non-zero
divergence is $p$, in $f$. If $e$ is incident with $p$, then $e$ is the
$Y$-edge or the $Z$-edge at $p$. Since $\varepsilon(p)=\eta(p)=-1$, the table
shows that both are unit edges in $g$, where both ends have divergence zero.
So $e$ is deletable in $g$.

\emph{The edges $up$ and $uq$.} In $f$ both are unit edges directed towards
$u$: $up$ was reversed, and $uq$ is directed from $q$ to $u$ because the
$XZ$-circuit through $u$ is directed from $u$ to $p$. So both pass the local
test at $u$. At $q$ the divergence is zero, and $uq$ passes by
\Cref{pre:zero}. At $p$ the $Z$-edge has outward value
$-\varepsilon(p)-2\eta(p)=3$ in $f$, so it leaves $p$, as $up$ does. Hence
both edges are deletable in $f$.

\emph{The edge $rv$.} In $f$ it has weight two and is directed from $r$ to
$v$, and $uv$ enters $v$ as well. At $r$ the $X$-edge has outward value
$\varepsilon(r)=1$ in $f$, so it leaves $r$. Thus $rv$ passes the local test.
A set $S$ that contains $r$ and avoids $v$ satisfies $\divg_f(S)\ge-1$, since
$u$ and $v$ are the only vertices of negative divergence. By
\Cref{pre:unit}, $rv$ is deletable in $f$.

\emph{The edge $sv$.} The $YZ$-circuit through $v$ is directed from $v$ to
$s$ in $U$, so in $g$ the edge $sv$ is a unit edge directed from $s$ to $v$.
The edge $uv$ enters $v$ as well, and $\divg_g(s)=0$. So $sv$ passes the
local test and is deletable in $g$.

\emph{The edge $uv$.} The orientation of $H=G-uv$ given by $g_0$ is strong by
\Cref{pre:strong}(i), because $H$ is connected. So $uv$ is deletable in $g$.
\end{proof}

In a snark without a Frank pair, \Cref{oc:claim} forces a $2$-factor of the
following form.

\begin{lemma}\label{oc:three}
Suppose that $G$ has no Frank pair and that $uv$ is a critical edge of $G$.
Then $G-u$ has a $2$-factor in which exactly one circuit is odd, and this
circuit contains all three neighbours of $u$.
\end{lemma}

\begin{proof}
Let $\mathcal A$ be the set of pairs $(p,r)\in P\times Q$ for which some
$(p,r)$-direction has $\eta(p)=-1$, and let $\mathcal B$ be the set of pairs
for which some $(p,r)$-direction has $\varepsilon(r)=1$. The value
$\eta(p)$ depends only on the directions of the $YZ$-circuits and
$\varepsilon(r)$ only on those of the $XZ$-circuits, and these are chosen
independently. By \Cref{oc:claim}, $\mathcal A\cap\mathcal B=\emptyset$.

Fix $p\in P$. If $p$ is on the $YZ$-circuit through $v$, then the direction
of this circuit is determined by $r$, and the two choices of $r\in Q$ give
opposite directions. So $\eta(p)=-1$ for exactly one choice of $r$. If $p$ is
on another $YZ$-circuit, whose direction is free, then $(p,r)\in\mathcal A$
for both choices of $r$. In the same way, for each fixed $r\in Q$ at least
one $p\in P$ satisfies $(p,r)\in\mathcal B$. Hence
$\abs{\mathcal A}\ge2$ and $\abs{\mathcal B}\ge2$. Since
$\abs{P\times Q}=4$ and the two sets are disjoint, $\abs{\mathcal A}=2$. So
for each $p\in P$ exactly one $r$ gives a pair in $\mathcal A$, and $p$ is on
the $YZ$-circuit through $v$.

The $YZ$-circuits of $H$ form a $2$-factor of $G-u$. The one through $v$
contains $v$ and both vertices of $P$, which are the three neighbours of $u$.
On every other $YZ$-circuit the colours $Y$ and $Z$ alternate, so its length
is even. As $G-u$ has an odd number of vertices, the circuit through $v$ is
odd.
\end{proof}

\subhd{Marks, signs and the contact test}
We call $(w,\Phi)$ a \emph{central pair} if $w$ is a vertex of $G$ and $\Phi$
is a $2$-factor of $G-w$ with exactly one odd circuit $R$, and $R$ contains
all three neighbours of $w$. These three neighbours are the \emph{anchors}.
Fix a central pair $(w,\Phi)$.

The edges of $G$ outside $\Phi$ are the three edges at $w$, which we call the
\emph{spokes}, and a set $M_0$ of edges. Each vertex other than $w$ is
incident with exactly one edge outside $\Phi$. So $M_0$ is a perfect matching
of the graph obtained from $G$ by deleting $w$ and the anchors. Choose a
perfect matching of each even circuit of $\Phi$, and let $T_0$ be the union of
these matchings. We keep $T_0$ fixed.

In the graph with edge set $M_0\cup T_0$, a vertex outside $R\cup\set w$ has
degree two, a vertex of $R$ that is not an anchor has degree one, and $w$ and
the anchors have degree zero. Its non-trivial components are therefore
\begin{itemize}
\item circuits disjoint from $R$, of even length, on which $M_0$ and $T_0$
alternate, and
\item paths joining two vertices of $R$ that are not anchors, with all
interior vertices outside $R$. On such a path $M_0$ and $T_0$ alternate and
the first and the last edge are in $M_0$, so its length is odd.
\end{itemize}
The paths pair the vertices of $R$ that are not anchors. Let $D_0$ be a set
of new edges on $V(R)$, one for each path, joining the two ends of the path.
An edge of $D_0$ may join two consecutive vertices of $R$; it is then
different from the edge of $R$ between them.

Let $m$ be a vertex of $R$, called the \emph{mark}, and choose one of the two
directions of $R$, called the \emph{reading direction}. The \emph{rank} of a
vertex of $R$ is its distance from $m$ along $R$ in the reading direction, so
$m$ has rank zero and the ranks are $0,1,\dots,\abs R-1$. Since $\abs R$ is
odd, $R-m$ is a path with a unique perfect matching $T_m\subseteq E(R)$. It
joins the ranks $1$ and $2$, $3$ and $4$, and so on, and it is independent of
the reading direction. Reversing the reading direction replaces a rank $i>0$
by $\abs R-i$ and so changes the parity of every positive rank.

A \emph{sign function for $m$} is a function
$\sigma\colon V(R)\to\set{+,-}$ such that the ends of each edge of
$D_0\cup T_m$ have opposite signs. In the multigraph $D_0\cup T_m$ on $V(R)$
all degrees are at most two, and on circuits of this multigraph, which may
have length two, $D_0$ and $T_m$ alternate. So sign functions exist, and the
signs in different components can be chosen independently.
With these notions we can state the contact test.

\begin{lemma}[Contact test]\label{oc:contact}
Let $(w,\Phi)$ be a central pair of $G$ with odd circuit $R$, and choose a
mark $m$, a reading direction and a sign function for $m$. Suppose that
\begin{enumerate}
\item $m$ is positive, and the vertex $m^-$ preceding $m$ in the reading
direction is negative;
\item two anchors $a_1$ and $a_2$ are positive, where $a_1$ has odd rank and
$a_2$ has even rank, possibly $a_2=m$;
\item the third anchor $a_3$ is negative.
\end{enumerate}
Then $G$ has a Frank pair.
\end{lemma}

\begin{proof}
\emph{The assignments.} Extend $\sigma$ to all vertices other than $w$ so
that the ends of every edge of $M_0\cup T_0$ have opposite signs. This is
possible because the paths represented by $D_0$ have odd length and the
circuits of $M_0\cup T_0$ have even length. Put $T=T_0\cup T_m$. Then $T$ is
a matching contained in $\Phi$ that covers all vertices except $w$ and $m$.

Direct the circuits of $\Phi$ cyclically, using the reading direction on $R$,
and let $F$ be the assignment on $G$ with value one along these circuits and
zero outside $\Phi$. Let $U$ be the assignment that has value zero on
$E(\Phi)\setminus T$ and weight one on all other edges, with the following
directions:
\begin{itemize}
\item edges of $M_0$ from the positive to the negative end;
\item spokes from $a_1$ to $w$, from $a_2$ to $w$, and from $w$ to $a_3$;
\item edges of $T$ from the negative to the positive end.
\end{itemize}
Thus at each vertex $t\ne w$ the edge outside $\Phi$ leaves $t$ in $U$ if $t$
is positive and enters $t$ if $t$ is negative. If $t\ne m$, the edge of $T$
at $t$ has the opposite direction with respect to $t$, and $\divg_U(t)=0$. The
vertex $m$ is positive and is not covered by $T$, so $\divg_U(m)=1$. Finally
$\divg_U(w)=1-2=-1$, and $\divg_F$ vanishes everywhere.

Let $f=F+2U$, and let $g$ be obtained from $2F-U$ by reversing the spoke
$a_1w$. This spoke has weight one in $2F-U$ and is directed there from $w$ to
$a_1$, so in $g$ it is directed from $a_1$ to $w$. Since $a_1$ has odd rank,
$a_1\ne m$. By \Cref{pre:comb} both assignments are nowhere-zero, and their
non-zero divergences are
\begin{equation}\label{oc:div}
\begin{aligned}
 &\divg_f(m)=2,\quad \divg_f(w)=-2,\\
 &\divg_g(a_1)=2,\quad \divg_g(m)=-1,\quad \divg_g(w)=1-2=-1 .
\end{aligned}
\end{equation}
All vertex sets have divergence between $-2$ and $2$ in $f$ and in $g$. By
\Cref{pre:strong}(ii) both orientations are strong, and by \Cref{pre:unit},
applied with $k=5$, every unit arc that passes the local test is deletable.

\emph{Edges of $M_0$ and the spokes at $a_1$ and $a_3$.} All of these are unit
edges in $g$. On the edges of $\Phi$ the directions in $g$ are those of $F$,
so at every vertex of $\Phi$ one edge of $\Phi$ enters and one leaves.
Therefore every edge outside $\Phi$ passes the local test in $g$ at each of
its ends other than $w$. In particular the edges of $M_0$ are deletable in
$g$. The spoke $a_3w$ is directed from $w$ to $a_3$ in $U$, hence from $a_3$
to $w$ in $g$. So the spokes at $a_1$ and $a_3$ both enter $w$ in $g$, they
pass the local test at $w$, and they are deletable in $g$.

\emph{The spoke at $a_2$.} In $f$ it has weight two and is directed from
$a_2$ to $w$, and the spoke at $a_1$ also enters $w$. Let $e$ be the edge of
$R$ from $a_2$ to the next vertex in the reading direction. The edges of
$T_m$ join a vertex of odd rank to the next vertex, and $a_2$ has even rank,
so $e\notin T_m$. Hence $f=F$ on $e$, and $e$ leaves $a_2$ in $f$. So the
spoke at $a_2$ passes the local test. A set $S$ that avoids $w$ satisfies
$\divg_f(S)\ge0$. By \Cref{pre:unit} the spoke at $a_2$ is deletable in $f$.

\emph{Edges of $T$ on which $F$ and $U$ agree.} These are unit edges in $g$.
Let $e$ be such an edge. It is incident with neither $w$ nor $m$. The edge of
$T$ at $a_1$ joins $a_1$ to the next vertex in the reading direction, because
$a_1$ has odd rank. It is directed towards $a_1$ in $U$, because $a_1$ is
positive. So $F$ and $U$ disagree on it, and $e$ is not incident with $a_1$.
Both ends of $e$ have divergence zero in $g$. By \Cref{pre:zero}, $e$ passes
the local test and is deletable in $g$.

\emph{The remaining edges of $\Phi$ other than $m^-m$.} An edge of $\Phi$
outside $T$, and an edge of $T$ on which $F$ and $U$ disagree, is a unit edge
in $f$. The only vertex of $\Phi$ with non-zero divergence in $f$ is $m$. By
\Cref{pre:zero}, each of these edges passes the local test at each end other
than $m$. The two edges of $\Phi$ at $m$ are $m^-m$ and the edge from $m$ to
the next vertex $m^+$, and neither is in $T$. The edge $mm^+$ leaves $m$ in
$f$, and so does the edge outside $\Phi$ at $m$, because $m$ is positive. So
$mm^+$ passes the local test at $m$ as well. All edges considered here are
deletable in $f$.

\emph{The edge $m^-m$.} In $g$ it has weight two and is directed from $m^-$
to $m$. The vertex $m^-$ is negative, so $m^-\ne a_1$, and the edge outside
$\Phi$ at $m^-$ enters $m^-$ in $U$ and leaves $m^-$ in $g$. The vertex $m$ is
positive and $m\ne a_1$, so the edge outside $\Phi$ at $m$ leaves $m$ in $U$
and enters $m$ in $g$. Thus $m^-m$ passes the local test in $g$. A set $S$
that avoids $m$ satisfies $\divg_g(S)\ge-1$, since $m$ and $w$ are the only
vertices of negative divergence and each has divergence $-1$. By
\Cref{pre:unit}, $m^-m$ is deletable in $g$.

We have considered all edges of $G$.
\end{proof}

\subhd{Gaps and the gap rule}
For the rest of this section we suppose that $G$ has no Frank pair. Let
$(w,\Phi)$ be a central pair of $G$ with odd circuit $R$, fix the matching
$T_0$, and let $D_0$ be the resulting set of new edges. The three anchors
divide $R$ into three arcs, which we call the \emph{gaps}. We consider a gap
together with its two ends, and its length is its number of edges.
We first determine the parities of the gaps.

\Needspace{4\baselineskip}
\begin{lemma}\label{oc:gaps}
All three gaps have odd length, and each has length at least three. If the
girth of $G$ is at least six, each gap has length at least five.
\end{lemma}

\begin{proof}
The sum of the three lengths is $\abs R$, which is odd. Suppose that they are
not all odd. Then exactly one is odd. Choose the reading direction and the
name $m$ for an anchor so that the odd gap goes from $m$ to the next anchor.
Take $m$ as the mark. Both other anchors have odd rank, because the gap
following the odd one has even length.

In the multigraph $D_0\cup T_m$ the vertex $m$ has degree zero, the other two
anchors have degree one, and all other vertices have degree two. So the other
two anchors are the ends of a path. Its first and last edges are in $T_m$, so
it has odd length, and its ends have opposite signs under every sign
function. The vertex $m^-$ has even rank $\abs R-1$, so it is not an anchor,
and it is in another component than $m$. Choose the sign of $m$ positive and
the signs in the component of $m^-$ such that $m^-$ is negative. One of the
other two anchors is then positive and has odd rank, and the other is
negative. The hypotheses of \Cref{oc:contact} hold with $a_2=m$, and $G$ has
a Frank pair, a contradiction.

A gap of length $l$ and the two spokes at its ends form a circuit of length
$l+2$. The girth of $G$ is at least five and $l$ is odd, so $l\ge3$, and
$l\ge5$ if the girth is at least six.
\end{proof}

Let $J$ be a gap with ends $\alpha$ and $\beta$, and let $\gamma$ be the
third anchor. Let $D_J$ be obtained from $D_0$ by adding a new edge
$\alpha\beta$, which we call the \emph{virtual edge}. Let $m$ be a vertex of
$J$. In the multigraph $D_J\cup T_m$, every vertex other than $\gamma$ is
incident with one edge of $D_J$, and every vertex other than $m$ is incident
with one edge of $T_m$. Hence one component is a path joining $m$ to
$\gamma$, which we denote by $\Pi_J(m)$, and all other components are
circuits. The path $\Pi_J(m)$ begins at $m$ with an edge of $D_J$, ends at
$\gamma$ with an edge of $T_m$, and has even length. A vertex of this path at
even positive distance from $m$ is entered, on the way from $m$ to $\gamma$,
through its edge of $T_m$.
The next lemma locates the neighbours of $m$ on this path.

\begin{lemma}\label{oc:neighbour}
Let $m$ be a vertex of the gap $J$, and let $t$ be a neighbour of $m$ on $R$
that also belongs to $J$. Then $t$ is a vertex of $\Pi_J(m)$, and its
distance from $m$ along $\Pi_J(m)$ is even.
\end{lemma}

\begin{proof}
Suppose that this is false. We choose signs such that the ends of every edge
of $D_J\cup T_m$ have opposite signs. On $\Pi_J(m)$ let the signs alternate
starting with $m$ positive; then $\gamma$ is positive, because $\Pi_J(m)$ has
even length. If $t$ is on $\Pi_J(m)$, then its distance from $m$ is odd and
$t$ is negative. If $t$ is on a circuit, choose the signs on this circuit such
that $t$ is negative. On all other circuits choose alternating signs. This is
a sign function for $m$, and because of the virtual edge $\alpha$ and $\beta$
have opposite signs. We choose the reading direction such that $t$ precedes
$m$, and check the hypotheses of \Cref{oc:contact}.

Suppose first that $m$ is an interior vertex of $J$. In either reading
direction, the first anchor after $m$ is one end of $J$, the second is
$\gamma$, and the third is the other end of $J$. Since all gaps are odd,
$\alpha$ and $\beta$ have ranks of the same parity, and the rank of $\gamma$
has the opposite parity. Exactly one of $\alpha,\beta$ is positive, and
$\gamma$ is positive. So the two positive anchors have ranks of different
parities, and the third anchor is negative.

Suppose now that $m$ is an end of $J$, say $m=\alpha$; the case $m=\beta$ is
the same with $\alpha$ and $\beta$ exchanged. Then $\beta$ is negative and
$\gamma$ is positive. The vertex $t$ is the neighbour of $\alpha$ in the
direction of $\beta$, so in the chosen reading direction $J$ is the last of
the three gaps, and the first anchor after $\alpha$ is $\gamma$. The rank of
$\gamma$ is the length of the gap between $\alpha$ and $\gamma$, which is odd.
The positive anchors are $\alpha=m$, of rank zero, and $\gamma$, of odd rank.

In both cases \Cref{oc:contact} gives a Frank pair, a contradiction.
\end{proof}

We next compare the paths $\Pi_J(x)$ and $\Pi_J(y)$ for two vertices $x$ and
$y$ of a gap at distance two.

\begin{lemma}\label{oc:move}
Let $x,v,y$ be three consecutive vertices of $R$ that belong to the gap $J$.
Then
\[
 \Pi_J(x)=x\cdots y\,v\cdots\gamma ,
\]
and $\Pi_J(y)$ is obtained from it by reversing the part from $x$ to $y$ and
replacing the edge $yv$ by $xv$. In particular $\Pi_J(x)$ and $\Pi_J(y)$ have
the same vertex set, the edges of $D_J$ on them are the same, and the
circuits of $D_J\cup T_x$ are those of $D_J\cup T_y$.
\end{lemma}

\begin{proof}
Reading from $x$ towards $v$, the vertices $v$ and $y$ have ranks one and
two, so $vy\in T_x$. In the same way $vx\in T_y$, and
\[
 T_y=(T_x\setminus\set{vy})\cup\set{vx},
\]
since the right-hand side is a perfect matching of $R-y$. By
\Cref{oc:neighbour}, $v$ lies on $\Pi_J(x)$ at even distance from $x$, so it
is entered through its edge of $T_x$, which is $yv$. This gives the displayed
form. Hence $y\cdots x\,v\cdots\gamma$ is a component of $D_J\cup T_y$, and
the other components are unchanged.
\end{proof}

Moving the mark along the gap in steps of two now gives the gap rule.

\begin{lemma}[Gap rule]\label{oc:gaprule}
For every vertex $m$ of the gap $J$ the multigraph $D_J\cup T_m$ is a single
path. It joins $m$ to $\gamma$ and contains all vertices of $R$, and each
neighbour of $m$ on $R$ that belongs to $J$ has even distance from $m$ on it.
\end{lemma}

\begin{proof}
First we show that $\Pi_J(m)$ contains all vertices of $J$ and the virtual
edge. The length of $J$ is odd by \Cref{oc:gaps}, so $m$ is at even distance
on $J$ from exactly one end of $J$, say from $\alpha$. By \Cref{oc:move} the
paths $\Pi_J(x)$ for the vertices $x$ of $J$ at even distance from $\alpha$
have the same vertex set and the same edges of $D_J$. The path
$\Pi_J(\alpha)$ begins with the virtual edge. Every vertex of $J$ is at even
distance from $\alpha$ or is a neighbour in $J$ of such a vertex. The claim
follows from \Cref{oc:neighbour}.

Now let $m=\alpha$. Let $\Pi$ be the component of $\beta$ in the multigraph
$D_0\cup T_\alpha$ on $V(R)\setminus\set\alpha$. Since $\Pi_J(\alpha)$ begins
with the virtual edge, $\Pi_J(\alpha)$ consists of this edge and $\Pi$, and
$\Pi$ is a path from $\beta$ to $\gamma$ containing all vertices of
$J-\alpha$. The same argument for the gap $J'$ between $\alpha$ and $\gamma$
shows that $\Pi$ contains all vertices of $J'-\alpha$. Suppose that
$D_0\cup T_\alpha$ has a further component $K$. It is a circuit whose vertices
are interior vertices of the gap $J''$ between $\beta$ and $\gamma$. Choose
the reading direction so that $\alpha,\beta,\gamma$ occur in this order, and
write $\beta^+$ and $\beta^{++}$ for the next two vertices after $\beta$. With
respect to the mark $\alpha$ the rank of $\beta$ is odd, so $T_\alpha$
contains $\beta\beta^+$, and $\beta^+$ is on $\Pi$. The matchings $T_\alpha$
and $T_{\beta^+}$ have the same edges on the part of $R$ from $\beta^{++}$ to
the vertex preceding $\alpha$. All edges of $K\cap T_\alpha$ are in this
part. So $K$ is a component of $D_{J''}\cup T_{\beta^+}$. This contradicts
the first paragraph for the gap $J''$ and its vertex $\beta^+$. Hence $\Pi$
contains all vertices of $R-\alpha$, and $D_J\cup T_\alpha$ is a single path.
By symmetry the same holds for $\beta$. By \Cref{oc:move} it holds for every
vertex of $J$. The last statement is \Cref{oc:neighbour}.
\end{proof}

\subhd{The odd circuit covers all vertices but one}
\begin{proof}[Proof of \Cref{thm:onecrit}]
Suppose that $G$ has a critical edge and no Frank pair. By \Cref{oc:three},
$G$ has a central pair. Choose a central pair $(w,\Phi)$ whose odd circuit
$R$ has as many vertices as possible, and fix $T_0$ and $D_0$. Let $a,b,c$ be
the anchors, and let $J$ be the gap with ends $a$ and $b$. By
\Cref{oc:gaprule} the multigraph $D_J\cup T_a$ is a path from $a$ to $c$ that
contains all vertices of $R$, and its first edge is the virtual edge $ab$. So
$D_0\cup T_a$ consists of the isolated vertex $a$ and a path $\Pi$ from $b$
to $c$ that contains all other vertices of $R$ and all edges of $D_0$.

Replace every edge of $D_0$ on $\Pi$ by the path of $M_0\cup T_0$ that it
represents. These paths are pairwise disjoint and their interior vertices are
outside $R\cup\set w$, so the result is a path in $G$ from $b$ to $c$. It
contains all vertices of $R-a$, avoids $a$ and $w$, and contains the interior
vertices of all paths represented by $D_0$. Adding $w$ and the edges $wb$ and
$wc$ gives a circuit $R'$ of $G$ that avoids $a$.

The circuit $R'$ contains the three neighbours of $a$, which are $w$ and the
two neighbours of $a$ on $R$. The vertices of $G$ outside $R'\cup\set a$ are
exactly those on the circuits of $M_0\cup T_0$ disjoint from $R$. These
circuits are disjoint and even. Together with $R'$ they form a $2$-factor
$\Phi'$ of $G-a$. The number of vertices of $G-a$ is odd, so $R'$ is odd, and
$(a,\Phi')$ is a central pair.

Suppose that some vertex of $G$ is outside $R\cup\set w$. Since $G$ is
connected and all neighbours of $w$ are on $R$, some edge $e$ joins a vertex
of $R$ to a vertex outside $R\cup\set w$. The edges of $\Phi$ at a vertex of
$R$ are in $R$, so $e\in M_0$. The path of $M_0\cup T_0$ that contains $e$
has an interior vertex, and this vertex is on $R'$. Since $R'$ also contains
$w$ and all vertices of $R$ except $a$, we get
$\abs{V(R')}\ge\abs{V(R)}+1$, contradicting the choice of $(w,\Phi)$. Hence
$R$ contains all vertices of $G$ except $w$.
\end{proof}

\section{Circuits missing one vertex}\label{sec:nearham}

In this section we prove the following theorem.

\begin{theorem}\label{thm:nearham}
Let $G$ be a cyclically $5$-edge-connected snark in which some circuit
contains every vertex except one. Then $G$ has a Frank pair unless $G$ is the
Petersen graph.
\end{theorem}

The Petersen graph has Frank number three \citep[Theorem~6]{HS21}. Every
cyclically $4$-edge-connected snark on at most $36$ vertices other than the
Petersen graph has Frank number two \citep[Proposition~2]{GMR25}. We
therefore call a graph $G$ a \emph{counterexample} if it is a cyclically
$5$-edge-connected snark other than $P$, some circuit of $G$ contains every
vertex except one, and $G$ has no Frank pair. We write $N=\abs{V(G)}$. The
number $N$ is even, so every counterexample satisfies
\begin{equation}\label{nh:order}
 N\ge38 .
\end{equation}
The proof shows that counterexamples do not exist. Each lemma states which of
these properties it uses.

\subhd{Conventions}
For disjoint vertex sets $S$ and $S'$ let $e(S,S')$ be the number of edges
joining them. Then
\begin{equation}\label{nh:sum}
 d(S\cup S')=d(S)+d(S')-2e(S,S').
\end{equation}
An edge cut \emph{splits} a vertex set $A$ if both of its shores meet $A$. We
use the following facts from \Cref{sec:pre}.
\begin{itemize}
\item A set of $k\ge1$ vertices inducing a forest with $h$ components
satisfies $d(S)=k+2h$ (\Cref{pre:cuts}).
Hence a non-empty set $S$ that contains no circuit has at most $d(S)-2$
vertices.
\item A nowhere-zero assignment $h$ on a snark with $\abs{\divg_h(S)}\le2$
for all $S$ gives a strong orientation (\Cref{pre:strong}).
\item In a strong orientation, an arc that passes the local test can be the
sole exit of $S$ only if $\cut S$ is a cyclic cut (\Cref{pre:local}).
\item Let a nowhere-zero assignment $h$ on a cyclically $5$-edge-connected
snark give a strong orientation, and let $a$ be an arc of weight $w_a$ that
passes the local test. Then $a$ is deletable if $w_a=1$ and
$\divg_h(S)\ge-2$, or $w_a=2$ and $\divg_h(S)\ge-1$, for all sets $S$
containing the tail of $a$ and avoiding its head (\Cref{pre:unit}).
\item A unit arc passes the local test at each end at which the assignment
has divergence zero (\Cref{pre:zero}).
\end{itemize}
The directions and weights of the assignments $F+2U$ and $2F-U$ are those of
the table in \Cref{pre:comb}.

\subsection{The Hamilton path test}\label{nh:sub:path}

Our first tool produces a Frank pair from a Hamilton path.

\begin{lemma}[Hamilton path test]\label{nh:hampath}
Let $G$ be a cyclically $5$-edge-connected snark with a Hamilton path $Q$
with ends $a$ and $b$. Suppose that $a$ has a neighbour $a'$ with
$aa'\notin E(Q)$ whose distance from $a$ along $Q$ is odd, and that $b$ has
a neighbour $b'$ with $bb'\notin E(Q)$ whose distance from $b$ along $Q$ is
odd. Then $G$ has a Frank pair.
\end{lemma}

\begin{proof}
Let $Q=v_1v_2\cdots v_N$ with $v_1=a$ and $v_N=b$. Let $J$ consist of the
edges $v_{i}v_{i+1}$ with $i$ odd, and let $T$ consist of those with $i$
even. Since $N$ is even, $J$ is a perfect matching of $G$, and $T$ is a
matching that covers all vertices except $a$ and $b$. The $2$-factor $G-J$
contains $T$. A circuit of $G-J$ avoiding $a$ and $b$ has a perfect matching
in $T$ and is even. If $a$ and $b$ were on the same circuit, that circuit
would also be even, and $G$ would have a $3$-edge-colouring. So $a$ and $b$
lie on two different circuits of $G-J$. The edges $aa'$ and $bb'$ are outside
$J$ and belong to these circuits.

Let $F$ be the unit assignment that is zero on $J$ and directs every circuit
of $G-J$ cyclically, such that $aa'$ is directed from $a'$ to $a$ and $bb'$
from $b$ to $b'$. Let $U$ be the unit assignment that directs $Q$ from $a$ to
$b$ and is zero outside $Q$. Put $f=F+2U$ and $g=2F-U$. Both are nowhere-zero,
and their non-zero divergences are
\[
 \divg_f(a)=2,\quad\divg_f(b)=-2,\quad \divg_g(a)=-1,\quad\divg_g(b)=1 .
\]
Hence $f$ and $g$ give strong orientations. We show that every edge is
deletable in one of them.

The edges of $J$ are unit edges of $g$, directed against $U$. They pass the
local test at vertices different from $a$ and $b$. At $a$ the edge of $J$
enters in $g$, and so does $a'a$. At $b$ the edge of $J$ leaves in $g$, and
so does $bb'$. Hence all edges of $J$ are deletable in $g$. An edge of $T$
has weight one in $g$ if $F$ and $U$ agree on it, and weight one in $f$
otherwise. Its ends are different from $a$ and $b$, so it is deletable in
that orientation.

The remaining edges have $F\ne0$ and $U=0$ and are unit edges of $f$ with
their direction in $F$. They pass the local test at vertices different from
$a$ and $b$. At $a$, the edge of $Q$ leaves in $f$, so the arc of $F$ leaving
$a$ passes. At $b$, the edge of $Q$ enters in $f$, so the arc of $F$ entering
$b$ passes. Hence all these edges except possibly $a'a$ and $bb'$ are
deletable in $f$.

We consider $a'a$ and $bb'$ in $g$, where they have weight two. Let $a'=v_i$.
Since $i-1$ is odd, the edge of $J$ at $a'$ is $v_{i-1}v_i$. It enters $a'$ in
$U$ and leaves $a'$ in $g$. So $a'a$ passes at $a'$, and it passes at $a$
because the edge of $J$ at $a$ enters $a$ in $g$. Let $b'=v_i$. Since $N-i$ is
odd, $i$ is odd and the edge of $J$ at $b'$ is $v_iv_{i+1}$, which enters
$b'$ in $g$. The edge of $J$ at $b$ leaves $b$ in $g$. So $bb'$ passes the
local test. As $\divg_g(S)\ge-1$ for every $S$, both arcs are deletable in
$g$.
\end{proof}

\subsection{Rims and transitions}\label{nh:sub:contact}

Let $G$ be a cyclically $5$-edge-connected snark with $N$ vertices. A
\emph{rim} of $G$ is a circuit $R$ containing all vertices except one, and we
say that $R$ \emph{omits} the remaining vertex $w$. Its length $n=N-1$ is
odd, so $(w,\set R)$ is a central pair in the sense of \Cref{sec:onecrit}, and
we use the terms of that section for it. Thus the three neighbours of $w$ are
the \emph{anchors} of $R$, the edges at $w$ are the \emph{spokes}, and the
anchors divide $R$ into three \emph{gaps}. The matching $T_0$ is empty, and
$D_0=M_0$ consists of the other edges of $G$ outside $R$, which we call the
\emph{chords}. Every vertex of $R$ that is not an anchor is incident with
exactly one chord, and the other end of this chord is the \emph{mate} of the
vertex.

A \emph{direction} of $R$ is a reading direction. Once it is fixed, we write
$v^-$ and $v^+$ for the predecessor and the successor of a vertex $v$ of $R$.
The rank of a vertex with respect to a mark $m$ is its distance from $m$ in
this direction, so the ranks are $0,1,\dots,n-1$, and the matching $T_m$
joins the ranks $1$ and $2$, $3$ and $4$, \dots, $n-2$ and $n-1$. If $G$ has
no Frank pair, then \Cref{oc:gaps,oc:neighbour,oc:move,oc:gaprule} hold for
every rim of $G$ and each of its gaps $J$, where $D_J$ consists of the chords
and the virtual edge.
The next lemma produces new rims from a given one.

\Needspace{4\baselineskip}
\begin{lemma}[Transition]\label{nh:transition}
Let $G$ be a cyclically $5$-edge-connected snark without a Frank pair, and
let $R$ be a rim of $G$ omitting $w$. Direct $R$ and let $a,b,c$ be its
anchors in cyclic order.
\begin{enumerate}
\item The edges of $M_0\cup T_a$ together with $wb$ and $wc$ form a rim $R_a$
omitting $a$.
\item Direct $R_a$ such that $b$ is the successor of $w$, and let ranks in
$R_a$ be taken from the mark $w$. Then an edge of $T_a$ leads from a vertex
of odd rank to its successor. The anchors of $R_a$ are $w$, $a^-$ and $a^+$,
where $a^-$ and $a^+$ are neighbours of $a$ on $R$. The rank of $a^-$ in $R_a$
is odd, the rank of $a^+$ is even, and $w,a^-,a^+$ occur in this order.
\item Every edge of $R$ belongs to at least one and at most two of the
matchings $T_a,T_b,T_c$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $J$ be the gap from $a$ to $b$. By \Cref{oc:gaprule}, $D_J\cup T_a$ is a
path from $a$ through all vertices of $R$ to $c$, and its first edge is the
virtual edge. So $M_0\cup T_a$ is a path $\Pi$ from $b$ to $c$ with vertex
set $V(R)\setminus\set a$. This proves (i).

The path $\Pi$ begins and ends with edges of $T_a$, and $T_a$ and $M_0$
alternate on it. Since $b$ has rank one in $R_a$, the first statement of (ii)
follows. The rank of a vertex of $\Pi$ in $R_a$ is its distance from $a$ on
$\Pi_J(a)$. This distance is even for $a^+$ by \Cref{oc:gaprule}. Applied to
the gap between $c$ and $a$, the same lemma shows that $a^-$ has even
distance from $a$ on the path consisting of the virtual edge $ac$ and $\Pi$.
So the distance of $a^-$ from $c$ on $\Pi$ is odd. The length of $\Pi$ is
$n-2$, which is odd, so the distance of $a^-$ from $b$ on $\Pi$ is even and
its rank is odd. All gaps of $R_a$ are odd by \Cref{oc:gaps}. Hence the first
anchor after $w$ has odd rank and the second has even rank. This proves (ii).

For (iii), consider the gap from $a$ to $b$ and let $l$ be its length. With
respect to the mark $a$ its vertices have the ranks $0,1,\dots,l$, so the
edges of $T_a$ on it join $1$ and $2$, \dots, $l-2$ and $l-1$. The edges of
$T_b$ on it are the same, by symmetry. The rank of $a$ with respect to the
mark $c$ is odd, so $T_c$ contains exactly the other edges of this gap. The
same holds for the other gaps.
\end{proof}

A graph obtained from a rim $R$ by \Cref{nh:transition}(i) is called a
\emph{transition} of $R$.
A transition moves the omitted vertex to one of its neighbours, which gives
the following lemma.

\begin{lemma}\label{nh:everyrim}
Let $G$ be a cyclically $5$-edge-connected snark that has a rim and has no
Frank pair. Then every vertex of $G$ is omitted by some rim.
\end{lemma}

\begin{proof}
If $w$ is omitted by a rim, then so is each neighbour of $w$ by
\Cref{nh:transition}. Since $G$ is connected, the statement follows.
\end{proof}

\subsection{Five-edge cuts and intervals}\label{nh:sub:interval}

We begin with the shores of cyclic $5$-edge cuts.

\begin{lemma}\label{nh:ports}
Let $G$ be a cyclically $5$-edge-connected snark, and let $A$ be a shore of a
cyclic $5$-edge cut. Then $\abs A$ is odd, and the five edges of $\cut A$
have five distinct ends in $A$.
\end{lemma}

\begin{proof}
Counting edge ends gives $3\abs A\equiv5\pmod2$. Suppose that a vertex $v$ of
$A$ is incident with at least two edges of $\cut A$. Then
$d(A\setminus\set v)\le4$. Since $A$ contains a circuit, $\abs A\ge5$ and
$A\setminus\set v$ has at least four vertices. So it contains a circuit, and
$\cut{A\setminus\set v}$ is a cyclic cut of size at most four, a
contradiction.
\end{proof}

The ends in $A$ of the edges of $\cut A$ are called the \emph{ports} of $A$.

Let $I=\set{1,2,\dots,2k+1}$ with $k\ge1$. A \emph{holed matching} on $I$ is a
set $\mu$ of disjoint pairs of elements of $I$ covering all elements except
one, which is the \emph{hole} of $\mu$. For an odd element $j$ of $I$ let
$T_j^I$ be the set of pairs
\[
 \set{1,2},\dots,\set{j-2,j-1},\set{j+1,j+2},\dots,\set{2k,2k+1}.
\]
We say that $\mu$ \emph{passes the path test} if the following holds for
every odd $j\in I$.
\begin{enumerate}
\item The multigraph on $I$ with edge set $\mu\cup T_j^I$ is a path
containing all elements of $I$. One of its ends is $j$ and the other is the
hole.
\item Each of $j-1$ and $j+1$ that belongs to $I$ has even distance from $j$
on this path.
\end{enumerate}
The hole of such a matching is even. For an odd hole $j$, the element $j$
would be isolated in $\mu\cup T_j^I$.
The next lemma produces such a matching from an interval inside a gap.

\begin{lemma}\label{nh:compress}
Let $G$ be a cyclically $5$-edge-connected snark without a Frank pair, let
$J$ be a gap of a rim $R$ of $G$, and let $I$ be a set of $2k+1\ge3$
consecutive vertices of $R$ contained in $J$. Number the vertices of $I$ by
$1,\dots,2k+1$ along $R$. Then some holed matching on $I$ contains all edges
of $D_J$ with both ends in $I$ and passes the path test. Its hole and its
other pairs consist of vertices of $I$ whose edge of $D_J$ has its other end
outside $I$.
\end{lemma}

\begin{proof}
Let $j\in I$ be odd and use the vertex $j$ as the mark. The number of
elements of $I$ on each side of $j$ is even, so no edge of $T_j$ joins $I$ to
its complement, the edges of $T_j$ inside $I$ are the pairs of $T_j^I$, and
the edges of $T_j$ outside $I$ form the perfect matching of the path $R-I$.
They are independent of $j$. Let $\Gamma$ be the graph on $V(R)\setminus I$
formed by these edges and the edges of $D_J$ with both ends outside $I$. In
$\Gamma$ the third anchor $\gamma$ has degree one, a vertex joined to $I$ by
an edge of $D_J$ has degree one, and all other vertices have degree two. By
\Cref{oc:gaprule}, $D_J\cup T_j$ is a path from $j$ to $\gamma$ containing all
vertices of $R$. So $\Gamma$ consists of disjoint paths. One of them has the
end $\gamma$, and its other end is joined to a vertex $h$ of $I$ by an edge of
$D_J$. Every other path of $\Gamma$ together with the edges of $D_J$ at its
ends joins two vertices of $I$. Let $\mu$ consist of the edges of $D_J$ inside
$I$ and of one pair for each of these other paths. It is a holed matching
with hole $h$, and it is independent of $j$.

The path $\mu\cup T^I_j$ arises from $D_J\cup T_j$ by deleting everything
after $h$ and replacing certain subpaths by single edges. Each replaced
subpath begins and ends with edges of $D_J$ and alternates between $D_J$ and
$T_j$, so its length is odd. Hence the parities of the distances from $j$ are
preserved for the vertices of $I$. The path test now follows from
\Cref{oc:gaprule}.
\end{proof}

We apply \Cref{nh:compress} to a shore of a cyclic $5$-edge cut whose vertices
are consecutive on a rim.

\begin{lemma}\label{nh:interval}
Let $G$ be a cyclically $5$-edge-connected snark without a Frank pair, and
let $A$ be a shore of a cyclic $5$-edge cut. Let $R$ be a rim of $G$ omitting
a vertex outside $A$ such that the vertices of $A$ are consecutive on $R$ and
$A$ contains no anchor. Number them by $1,\dots,2k+1$ along $R$.
\begin{enumerate}
\item The ports of $A$ are $1$, $2k+1$ and three further vertices $l,s,h$.
\item With suitable names of $l,s,h$, the chords with both ends in $A$ and the
pair $\set{l,s}$ form a holed matching $\mu$ with hole $h$ on
$\set{1,\dots,2k+1}$ that passes the path test. In particular $h$ is even.
\item There is a holed matching $\nu$ on $\set{0,1,\dots,2k+2}$ that contains
all chords with both ends in $A$ and that passes the path test after the
positions have been renumbered $1,\dots,2k+3$. The hole of $\nu$ is $l$ or
$s$, and it is odd.
\end{enumerate}
\end{lemma}

\begin{proof}
The two edges of $R$ in $\cut A$ have the ends $1$ and $2k+1$ in $A$. The
other three edges of $\cut A$ are chords, because $A$ contains no anchor. By
\Cref{nh:ports} the five ends are distinct. This proves (i), and it shows
that the chords at $1$ and $2k+1$ have both ends in $A$.

Since $A$ contains no anchor, $A$ and the two vertices of $R$ adjacent to it
lie in one gap $J$. The edges of $D_J$ at vertices of $A$ are chords, and
exactly three of them leave $A$. So \Cref{nh:compress} for $I=A$ gives (ii).
Let $A^+$ consist of $A$ and the two adjacent vertices of $R$, which get the
numbers $0$ and $2k+2$. The lemma applied to $I=A^+\subseteq J$ gives the
matching $\nu$. Its hole is among the vertices $0,l,s,h,2k+2$, which are not
covered by chords inside $A$. After renumbering, the hole is even, so it is
odd in the numbering of $A^+$ by $0,\dots,2k+2$. The numbers $0$, $2k+2$ and
$h$ are even. This proves (iii).
\end{proof}

The next lemma provides a rim on which the vertices of a given shore are
consecutive.

\begin{lemma}\label{nh:passage}
Let $G$ be a cyclically $5$-edge-connected snark that has a rim and has no
Frank pair. Let $A$ be a shore of a cyclic $5$-edge cut, and let $v$ be a
vertex outside $A$ such that no vertex of $\set v\cup N(v)$ has a neighbour in
$A$. Then there are a vertex $w\in\set v\cup N(v)$ and a rim omitting $w$ on
which the vertices of $A$ are consecutive. The vertex $w$ and all anchors of
this rim are outside $A$.
\end{lemma}

\begin{proof}
A vertex $w\in\set v\cup N(v)$ is outside $A$: for $v$ this is assumed, and a
neighbour of $v$ is outside $A$ because $v$ has no neighbour in $A$. The
neighbours of $w$ are also outside $A$ by hypothesis. This gives the last
statement for every choice of $w$.

By \Cref{nh:everyrim} there is a rim $R$ omitting $v$. It meets $A$ and its
complement, so it contains two or four edges of $\cut A$. If it contains two,
the vertices of $A$ are consecutive on $R$. Suppose that it contains four.
Then $A$ is divided into two sets $A'$ and $A''$ of consecutive vertices of
$R$. Since $\abs A$ is odd, we may assume that $\abs{A'}$ is even and
$\abs{A''}$ is odd. The fifth edge of $\cut A$ is a chord, because $A$
contains no anchor.

Let $a$ be an anchor. It is outside $A$, so $T_a$ covers $A'$ and $A''$, and
on a set of consecutive vertices avoiding $a$ the edges of $R$ alternate
between $T_a$ and its complement. Hence $T_a$ contains both or none of the
two edges of $R$ leaving $A'$, and exactly one of the two edges of $R$ leaving
$A''$. By \Cref{nh:transition}(iii) we can choose $a$ such that $T_a$ contains
none of the edges of $R$ leaving $A'$. The transition $R_a$ consists of all
chords, of $T_a$ and of two spokes, and no spoke is in $\cut A$. So $R_a$
contains exactly two edges of $\cut A$, the fifth edge and one edge at $A''$.
It omits $a\in N(v)$, and we take $w=a$.
\end{proof}

In a counterexample, \Cref{nh:passage} applies to every shore that contains at
most half of the vertices.

\begin{lemma}\label{nh:reach}
Let $G$ be a counterexample, and let $A$ be a shore of a cyclic $5$-edge cut
with $\abs A\le N/2$. Then some rim satisfies the hypotheses of
\Cref{nh:interval} for $A$.
\end{lemma}

\begin{proof}
At most five vertices outside $A$ have a neighbour in $A$, and at most ten
further vertices are adjacent to one of these. By \eqref{nh:order} at least
$19$ vertices are outside $A$. So some vertex $v$ outside $A$ has distance at
least three from $A$. Apply \Cref{nh:passage} to $v$.
\end{proof}

\Needspace{4\baselineskip}
As a first application we exclude circuits of length five.

\begin{lemma}\label{nh:girth}
The girth of a counterexample is at least six.
\end{lemma}

\begin{proof}
Suppose that a counterexample $G$ contains a circuit of length five, and let
$A$ be its vertex set. Since the girth is five, the circuit is induced and
$d(A)=5$. The complement has at least $33$ vertices, so it contains a circuit,
and $\cut A$ is a cyclic cut. By \Cref{nh:reach,nh:interval} we can number
$A$ by $1,\dots,5$ along a rim such that $2,3,4$ are the ports $l,s,h$ and the
only chord inside $A$ joins $1$ and $5$. The hole $h$ is even, so
$\set{l,s}$ is $\set{3,4}$ or $\set{2,3}$. In the first case $\set{l,s}$
belongs to $T_5^I$, and in the second case it belongs to $T_1^I$. Then the
multigraph in the path test for $j=5$ or $j=1$ contains a circuit of length
two, a contradiction.
\end{proof}

\subsection{The finite interval lemma}\label{nh:sub:finite}

We first describe all holed matchings that pass the path test.

\begin{lemma}\label{nh:count}
Let $k\ge1$ and $I=\set{1,\dots,2k+1}$. For every order of the $k$ pairs
$\set{2i,2i+1}$, $1\le i\le k$, there is exactly one holed matching $\mu$ on
$I$ that passes the path test and for which the path $\mu\cup T_1^I$,
traversed from $1$, meets these pairs in the given order. In particular
exactly $k!$ holed matchings on $I$ pass the path test.
\end{lemma}

\begin{proof}
The holed matchings $\mu$ for which $\mu\cup T^I_1$ is a path from $1$ to the
hole containing all elements of $I$ correspond to the choices of an order of
the $k$ pairs and of a direction of traversal for each of them. Given these
choices, $\mu$ joins $1$ to the first element of the first pair and the last
element of every pair to the first element of the next one, and the last
element of the last pair is the hole.

Let such a $\mu$ be given. For odd $j=2i-1$ we call $\set{2i',2i'+1}$ with
$i'\ge i$ and $\set{2i'-1,2i'}$ with $i'<i$ the \emph{block} $i'$ of $T_j^I$.
Suppose that $\mu\cup T^I_j$ is a path $\Pi$ from $j$ to the hole containing
all elements, where $j=2i-1<2k+1$. The elements at even positive distance from
$j$ are the last elements of the blocks in the traversal of $\Pi$ from $j$.
So $j+1$ has even distance from $j$ if and only if block $i$ is traversed
from $j+2$ to $j+1$. If this is the case, then
\[
 \Pi=j\cdots(j+2)\,(j+1)\cdots,
\]
and $\mu\cup T_{j+2}^I$ is the path obtained by reversing the part from $j$ to
$j+2$ and replacing the pair $\set{j+2,j+1}$ by $\set{j,j+1}$. The blocks
before block $i$ are now met in the reverse order and each of them is
traversed in the reverse direction. Block $i$ keeps its place in the order,
the later blocks are unchanged, and $j+1$ has even distance from $j+2$ on the
new path.

Hence $\mu$ passes the path test if and only if, for $i=1,\dots,k$ in turn,
block $i$ is traversed from $2i+1$ to $2i$ immediately before the $i$-th of
these moves. The order of the blocks before each move is determined by the
initial order. So the number of earlier moves that reverse block $i$ is
determined by the initial order, and exactly one initial direction of block
$i$ satisfies the condition. The conditions for different $i$ concern
different blocks.
\end{proof}

Let $k\ge3$ and $I=\set{1,\dots,2k+1}$. A \emph{candidate} of order $2k+1$ is
a pair $(\mu,\set{l,s})$, where $\mu$ is a holed matching on $I$ that passes
the path test and $\set{l,s}\in\mu$, with the following properties. Let $h$
be the hole of $\mu$.
\begin{itemize}
\item[(C1)] None of $l,s,h$ is $1$ or $2k+1$.
\item[(C2)] Let $H$ be the graph on $I$ whose edges are the pairs
$\set{i,i+1}$, $1\le i\le2k$, and the pairs of $\mu$ other than $\set{l,s}$.
All circuits of $H$ have length at least six. In particular $H$ has no
multiple edges.
\item[(C3)] There is a holed matching on $\set{0,1,\dots,2k+2}$ that contains
all pairs of $\mu$ other than $\set{l,s}$ and passes the path test after the
positions have been renumbered $1,\dots,2k+3$.
\end{itemize}
For (C3) one has to test the $15$ ways to divide the five elements
$0,l,s,h,2k+2$ into two pairs and a hole.

In the graph $H$ of a candidate the five vertices $1,l,s,h,2k+1$ have degree
two and all others have degree three. We attach one terminal to each of the
five vertices of degree two and consider the colourings of $H$ with these
terminals, defined as in \Cref{sec:pre}. The number of vertices of $H$ is
odd, so the count in the proof of \Cref{pre:parity} shows that every colour
occurs an odd number of times on the five terminals. Hence one colour occurs
three times and each of the other two colours occurs once. We call the pair of the two terminals with the last two colours the
\emph{state} of the colouring.
The following lemma is verified by a finite computation.

\begin{lemma}[Finite interval lemma]\label{nh:finite}
Let $3\le k\le11$. For every candidate of order $2k+1$, the graph on the five
terminals whose edges are the pairs that are not states of colourings of $H$
contains no circuit.
\end{lemma}

\begin{proof}
This is a finite computation. For each $k$ we run through the $k!$ orders of
\Cref{nh:count} and construct the corresponding matching $\mu$ from the
directions determined in the proof of that lemma. For each pair
$\set{l,s}\in\mu$ we test (C1), (C2) and (C3). For each candidate we
determine the states of colourings of $H$, up to permutation of the colours,
and test
whether the pairs that are not states contain a circuit. The numbers are as
follows.
\begin{center}
\begin{tabular}{rrrrr}
\toprule
$2k+1$ & matchings $\mu$ & pairs with (C1), (C2) & candidates & with a
circuit\\
\midrule
$7$ & $6$ & $0$ & $0$ & $0$\\
$9$ & $24$ & $0$ & $0$ & $0$\\
$11$ & $120$ & $0$ & $0$ & $0$\\
$13$ & $720$ & $0$ & $0$ & $0$\\
$15$ & $5040$ & $8$ & $0$ & $0$\\
$17$ & $40320$ & $246$ & $14$ & $0$\\
$19$ & $362880$ & $3501$ & $62$ & $0$\\
$21$ & $3628800$ & $48654$ & $664$ & $0$\\
$23$ & $39916800$ & $683257$ & $3503$ & $0$\\
\bottomrule
\end{tabular}
\end{center}
The last column gives the number of candidates for which the pairs that are
not states contain a circuit. There are $4243$ candidates in total.
\end{proof}

For a shore $A$ of a cyclic $5$-edge cut we consider the colourings of $A$,
which have one terminal for each edge of $\cut A$. The number of vertices of
$A$ is odd by \Cref{nh:ports}, so by \Cref{pre:parity} one colour occurs
three times and each of the other two colours occurs once. As above, the
\emph{state} of a colouring is the pair of the two edges of $\cut A$ whose
terminals have the two colours that occur once.
In contrast, for a shore of a cyclic $5$-edge cut we have the following.

\Needspace{4\baselineskip}
\begin{lemma}\label{nh:states}
Let $G$ be a cyclically $5$-edge-connected snark that has a rim and has no
Frank pair, and let $A$ be a shore of a cyclic $5$-edge cut. Then the graph
on the five edges of $\cut A$ whose edges are the pairs that are not states
of colourings of $A$ contains a circuit.
\end{lemma}

\begin{proof}
Let $B=V(G)\setminus A$. We show first that $B$ has a colouring. By
\Cref{nh:everyrim} there is a rim $R$ omitting a vertex $w$ of $A$. Give
colour $1$ to all edges outside $R$. Choose a vertex $r\ne w$ of $A$ and
colour the edges of the odd circuit $R$ alternately with $2$ and $3$,
starting and ending at $r$. The three colours are different at every vertex
other than $w$ and $r$. Restriction to $B$ gives a colouring.

A pair cannot be a state of colourings of both $A$ and $B$. Otherwise,
after a permutation of the colours, the two colourings would agree on
$\cut A$ and give a $3$-edge-colouring of $G$.

Let $\mathcal S$ be the graph on the five edges of $\cut A$ whose edges are
the states of colourings of $B$. It has at least one edge. Let $\set{i,j}$ be a state
given by a colouring in which $i$ has colour $2$, $j$ has colour $3$ and the
other three terminals have colour $1$. The $13$-path beginning at the
terminal $j$ ends at one of the terminals of colour $1$, say $j'$. After
switching this path the state is $\set{i,j'}$, where $j'\ne j$. So $i$ has
degree at least two in $\mathcal S$. Thus every vertex of $\mathcal S$ that
is not isolated has degree at least two, and $\mathcal S$ contains a circuit.
None of its edges is a state of a colouring of $A$.
\end{proof}

\Cref{nh:finite,nh:states} together bound the shores of cyclic $5$-edge cuts
from below.

\begin{lemma}\label{nh:twentyfive}
In a counterexample, every shore of a cyclic $5$-edge cut has at least $25$
vertices.
\end{lemma}

\begin{proof}
Let $G$ be a counterexample with a cyclic $5$-edge cut, let $A$ be a shore of
it with $\abs A\le N/2$, and suppose that $\abs A\le23$. By \Cref{nh:ports}
the order of $A$ is odd, and by \Cref{nh:girth} it is at least six. So
$\abs A=2k+1$ with $3\le k\le11$. By \Cref{nh:reach} there is a rim as in
\Cref{nh:interval}. The matching $\mu$ and the pair $\set{l,s}$ from that
lemma form a candidate: (C1) and (C3) are statements of the lemma, and (C2)
holds because $H=G[A]$ and the girth of $G$ is at least six. The terminals
of $H$ correspond to the edges of $\cut A$, and the colourings of $H$ are the
colourings of $A$. Now
\Cref{nh:finite,nh:states} contradict each other.
\end{proof}

\subsection{Types of vertices on a rim}\label{nh:sub:types}

Let $R$ be a rim with a chosen direction. A vertex of $R$ that is not an
anchor has type \emph{odd} or \emph{even} according to the parity of its
distance to its mate in the chosen direction. The two distances between the
ends of a chord have the odd sum $n$, so mates have different types. Reversing
the direction exchanges the two types.
The Hamilton path test determines the types of the two vertices next to an
anchor.

\begin{lemma}\label{nh:endtypes}
Let $G$ be a cyclically $5$-edge-connected snark without a Frank pair, and
let $R$ be a directed rim of $G$. For every anchor $a$, the vertex $a^+$ has
even type and the vertex $a^-$ has odd type.
\end{lemma}

\begin{proof}
All gaps have length at least three by \Cref{oc:gaps}, so $a^+$ and $a^-$ are
not anchors. Let $w$ be the omitted vertex. Following $R$ from $a^+$ to $a$
and then the spoke $aw$, we obtain a Hamilton path $Q$ of $G$ with ends $a^+$
and $w$. Let $b,c$ be the anchors following $a$ in this order. Along $Q$ the
distance of $c$ from $w$ is one plus the length of the gap from $c$ to $a$,
which is even. The distance of $b$ from $w$ exceeds this by the length of the
gap from $b$ to $c$, so it is odd. If $a^+$ had odd type, its mate would have
odd distance from $a^+$ along $Q$, and \Cref{nh:hampath} would give a Frank
pair. So $a^+$ has even type. Reversing the direction gives the statement
for $a^-$.
\end{proof}

\subsection{The second repair}\label{nh:sub:repair}

Two consecutive vertices of odd type on a rim force a cyclic cut of size five
or six that separates their mates.

\begin{lemma}[Second repair]\label{nh:repair}
Let $G$ be a cyclically $5$-edge-connected snark of girth at least six
without a Frank pair, and let $R$ be a directed rim of $G$ omitting $w$. Let
$m,p,q$ be consecutive vertices of $R$ in this order such that $p$ and $q$
are not anchors and both have odd type, and let $p^*$ and $q^*$ be their
mates. Then $m$ is not an anchor. With ranks taken from the mark $m$, there
are an anchor $a_1$ of odd rank and a vertex set $S$ with the following
properties.
\begin{enumerate}
\item $\cut S$ is a cyclic cut of size five or six.
\item $p^*\in S$, $q^*\notin S$ and $a_1\notin S$.
\item The rank of $q^*$ is odd.
\item If $d(S)=6$, then $w\in S$. The vertices of $R$ outside $S$ are those
of ranks $h,h+1,\dots,h'$, where $h\ge2$ is even and $h'\ge h$ is odd, and the
vertex of rank $h'$ is different from $a_1$ and $q^*$.
\end{enumerate}
\end{lemma}

\begin{proof}
By \Cref{nh:endtypes} the successor of an anchor has even type, so $m$ is not
an anchor.

\emph{Signs.} The vertices $p$ and $q$ have ranks one and two. The graph $G$
is simple and has no triangle, so $p^*\notin\set{m,q}$ and
$q^*\notin\set{m,p}$. The distance from $p$ to $p^*$ in the chosen direction
is odd, and it is at most $n-2$ because $n-1$ is even. So the rank of $p^*$
is one more than this distance, which is even. In the same way the distance
from $q$ to $q^*$ is odd, and it is smaller than $n-2$ because $q^*\ne m$. So
the rank of $q^*$ is two more than this distance, which is odd. This proves
(iii). The vertex $m$ is an interior vertex of a gap $J$. By
\Cref{oc:gaprule}, $D_J\cup T_m$ is a path containing all vertices of $R$, and we choose alternating signs along this
path with $m$ positive. As in the proof of \Cref{oc:neighbour}, two anchors
$a_1$ of odd rank and $a_2$ of even rank are positive and the third anchor
$a_3$ is negative. By \Cref{oc:gaprule} both $p$ and $m^-$ are positive. Since
$pq\in T_m$ and since mates have opposite signs, $q$ and $p^*$ are negative
and $q^*$ is positive. As $q^*$ is not an anchor, $q^*\ne a_1$.

Let $F$, $U$, $f$ and $g$ be as in the proof of \Cref{oc:contact} for the
central pair $(w,\set R)$, where $T=T_m$. The sign of $m^-$ was not used in
their definition, and $f$, $g$ give strong orientations with the divergences
\eqref{oc:div}. By \Cref{pre:comb} the edges of $R$ have the direction of $R$
in $g$.

\emph{The assignment $f'$.} The arc from $m$ to $p$ has weight one in $f$.
Let $f'$ be obtained from $f$ by reversing it. The non-zero divergences of
$f'$ are $\divg_{f'}(p)=2$ and $\divg_{f'}(w)=-2$, so $f'$ gives a strong
orientation. We consider the edges of $R$ outside $T_m$ and the edges of
$T_m$ on which $F$ and $U$ disagree. These are unit edges of $f'$. The edge
$pq$ is one of them: $p$ is positive, so $pq$ is directed from $q$ to $p$ in
$U$. At vertices other than $p$ these arcs pass the local test. At $p$ the
chord $pp^*$ leaves in $f'$, and so does the reversed arc from $p$ to $m$. So
the latter passes, and all the arcs considered except possibly $qp$ are
deletable in $f'$. The arc from $a_2$ to $w$ is also deletable in $f'$. In
the proof of \Cref{oc:contact} we used the arc from $a_2$ to $a_2^+$, the arc
from $a_1$ to $w$ and the inequality $\divg_f(S)\ge0$ for sets $S$ avoiding
$w$. Since $a_2\ne m$ and $\divg_{f'}(p)>0$, all three remain available.

\emph{The assignment $g'$.} In $g$ the edge $pp^*$ is directed from $p^*$ to
$p$, the edge $qq^*$ from $q$ to $q^*$, and both have weight one. The arc from
$p$ to $q$ has weight three, because $F$ and $U$ disagree on it. Let $g'$ be
obtained from $g$ by reversing $pp^*$ and $qq^*$ and by giving the arc from
$p$ to $q$ weight one. These changes add $2-2=0$ to the divergence at $p$,
$-2+2=0$ at $q$, $-2$ at $p^*$ and $2$ at $q^*$. The non-zero divergences of
$g'$ are therefore
\begin{equation}\label{nh:div2}
 \begin{aligned}
 &\divg_{g'}(m)=\divg_{g'}(w)=-1,\qquad \divg_{g'}(p^*)=-2,\\
 &\divg_{g'}(q^*)=\divg_{g'}(a_1)=2 .
 \end{aligned}
\end{equation}
In $g'$ the circuit $R$ is directed, two spokes enter $w$ and one spoke leaves
$w$. So $g'$ gives a strong orientation, and all chords and the two spokes
entering $w$ are deletable in it.

\emph{The remaining edges.} Let $D_*$ consist of the arc $pq$ and of the
edges of $T_m$ on which $F$ and $U$ agree. The edges outside $D_*$ are
deletable in $f'$ or $g'$. The edges of $D_*$ are exactly the edges of $R$
that have weight one in $g'$. An edge of $T_m$ on which $F$ and $U$ agree leads
from a negative vertex $t$ of odd rank to a positive vertex $t^+$ of even
rank. In $g$ the edge outside $R$ leaves $t$ and enters $t^+$. This also holds
in $g'$, because the edges outside $R$ whose directions in $g'$ and $2F-U$
differ have their ends on $R$ among the vertices $a_1,p,q^*$, which are
positive of odd rank, and $p^*,q$, which are negative of even rank. So these
edges pass the local test in $g'$. The arc $pq$ also passes, because in $g'$
the chord $pp^*$ leaves $p$ and the chord $qq^*$ enters $q$.

Since $G$ has no Frank pair, some arc of $D_*$ is not deletable in $g'$. It is
the sole exit of a set $S$, and $\cut S$ is a cyclic cut.

\emph{The cut.} The sole exit of $S$ is an arc of $R$. In the directed
circuit $R$ exactly one arc leaves $S$, so the vertices of $R$ in $S$ are
consecutive on $R$. Let the sole exit lead from rank $j$ to rank $h=j+1$.
Since it is in $D_*$, $j$ is odd and $h\ge2$ is even. The vertices of $R$
outside $S$ have the ranks $h,h+1,\dots,h'$ in cyclic order, where we do not
exclude yet that these pass through rank zero.

The sole exit has weight one, so the arcs entering $S$ have total weight
$1-\divg_{g'}(S)$. By \eqref{nh:div2} we have $\divg_{g'}(S)\ge-4$, so at most
five arcs enter $S$ and $d(S)\le6$. As $\cut S$ is cyclic, $d(S)\ge5$, which
proves (i). At least four arcs enter $S$, so $\divg_{g'}(S)\le-3$. By
\eqref{nh:div2} this forces
\[
 p^*\in S,\qquad q^*,a_1\notin S,\qquad \set{m,w}\cap S\ne\varnothing,
\]
which proves (ii).

Let $d(S)=6$. Then five arcs enter $S$, so $\divg_{g'}(S)=-4$, both $m$ and
$w$ belong to $S$, and all five entering arcs have weight one. Since $m\in S$,
the ranks $h,\dots,h'$ do not pass through zero, so $h\le h'\le n-1$. The arc
of $R$ entering $S$ leads from the vertex of rank $h'$ to its successor. It
has weight one and is in $D_*$, so $h'$ is odd. As $h'>1$, it is an edge of
$T_m$ on which $F$ and $U$ agree, and its tail is negative. The positive
vertices $a_1$ and $q^*$ are different from this tail. This proves (iv).
\end{proof}

\subsection{Cuts isolating a hexagon}\label{nh:sub:hexagon}

\Needspace{8\baselineskip}
A \emph{hexagon} is a circuit of length six. In a graph of girth at least
six every hexagon is induced.
We first consider a hexagon through the omitted vertex.

\begin{lemma}\label{nh:hexomit}
Let $G$ be a cyclically $5$-edge-connected snark of girth at least six
without a Frank pair, and let $R$ be a directed rim of $G$ omitting $w$. Let
$w\alpha v_1v_2v_3\beta w$ be a hexagon, and suppose that the gap of $R$ with
ends $\alpha$ and $\beta$ leads from $\alpha$ to $\beta$. Then exactly one of
$v_1v_2$ and $v_2v_3$ is outside $R$. If $v_1v_2$ is outside $R$, then
$v_1=\alpha^+$ and $v_3=\beta^+$.
\end{lemma}

\begin{proof}
The only edge at an anchor outside $R$ is its spoke, so $\alpha v_1$ and
$v_3\beta$ belong to $R$. The hexagon is induced, so $v_1,v_2,v_3$ are not
anchors. If $v_1v_2$ and $v_2v_3$ both belonged to $R$, then
$\alpha v_1v_2v_3\beta$ would be a gap of length four, contradicting
\Cref{oc:gaps}. They cannot both be outside $R$, because only one edge at
$v_2$ is outside $R$.

Suppose that $v_1v_2$ is outside $R$. Then $v_2,v_3,\beta$ are consecutive on
$R$, in this or the reverse order. Let $l$ be the length of the gap from
$\alpha$ to $\beta$. It is odd, and every gap has length at least five. So the
distance from $\alpha$ to $v_2$ in the chosen direction is $l-2$ or $l+2$,
which is odd. If $v_1=\alpha^-$, then the distance from $v_1$ to its mate
$v_2$ is even and $\alpha^-$ has even type, contradicting
\Cref{nh:endtypes}. Hence
\begin{equation}\label{nh:firstpart}
 v_1=\alpha^+ .
\end{equation}

Suppose that $v_3=\beta^-$. Then $v_2$ is the predecessor of $\beta^-$. Let
$\gamma$ be the third anchor, so that $\alpha,\beta,\gamma$ is the cyclic
order of the anchors. By \Cref{nh:transition} we have a rim $R_\alpha$
omitting $\alpha$ with edge set $M_0\cup T_\alpha\cup\set{w\beta,w\gamma}$. The
rank of $\beta$ with respect to the mark $\alpha$ is odd. So $T_\alpha$
contains $v_2v_3$ and does not contain $v_3\beta$. Thus $v_3\beta$ is outside
$R_\alpha$.

Direct $R_\alpha$ such that $\beta$ is the successor of $w$. Its anchors
$w,\alpha^-,\alpha^+$ occur in this order, and $v_1=\alpha^+$. After reversing
the direction of $R_\alpha$, the gap between $w$ and $v_1$ leads from $w$ to
$v_1$. We apply \eqref{nh:firstpart} to $R_\alpha$ with the reversed direction
and to the hexagon written as $\alpha w\beta v_3v_2v_1\alpha$, in which
$\beta v_3$ is outside $R_\alpha$. So $\beta$ is the successor of $w$ in the
reversed direction. It is also the successor of $w$ in the original
direction, a contradiction. Hence $v_3=\beta^+$.
\end{proof}

When the cut $\cut S$ of \Cref{nh:repair} has size six and a shore with six
vertices, this shore is located as follows.

\begin{lemma}\label{nh:hexshore}
In the situation of \Cref{nh:repair}, suppose that $d(S)=6$ and that one of
the shores of $\cut S$ has six vertices. Then this shore is
$V(G)\setminus S$, and it consists of six consecutive vertices
$v_0,v_1,\dots,v_5$ of $R$, in the chosen direction, such that $v_0v_5$ is a
chord, $a_1=v_1$ and $q^*=v_3$. In particular $q^*$ is the second vertex
after the anchor $a_1$ on $R$.
\end{lemma}

\begin{proof}
By \Cref{nh:repair}(iv) the set $S$ contains $w$ and the vertices of ranks
$0,\dots,h-1$, among them $m$ and $p$. The vertices of $R$ in $S$ are
consecutive. If $\abs S=6$, then $p$ and $p^*$ are among five consecutive
vertices of $R$, and the chord $pp^*$ lies in a circuit of length at most
five, a contradiction.

So $V(G)\setminus S$ has six vertices. These are consecutive vertices
$v_0,\dots,v_5$ of $R$ with ranks $h,\dots,h+5$. They contain a circuit, which
is an induced hexagon, so $v_0v_5$ is a chord. By \Cref{nh:repair}, $a_1$ and
$q^*$ have odd rank, lie outside $S$, and are different from $v_5$. Since $h$
is even, $\set{a_1,q^*}=\set{v_1,v_3}$.

Suppose that $a_1=v_3$. Let $R'$ be the transition of $R$ omitting $v_3$,
directed as in \Cref{nh:transition}(ii). Its anchors $w,v_2,v_4$ occur in this
order, so the gap of $R'$ with ends $v_2$ and $v_4$ leads from $v_2$ to $v_4$.
The matching $T_{v_3}$ contains $v_1v_2$ and $v_4v_5$ and does not contain
$v_0v_1$. Hence $v_1v_0$ is outside $R'$. We apply \Cref{nh:hexomit} to $R'$
and the hexagon $v_3v_2v_1v_0v_5v_4v_3$. It shows that $v_5$ is the successor
of $v_4$ on $R'$. By \Cref{nh:transition}(ii) the rank of $v_4=a_1^+$ in $R'$
is even, and the edge $v_4v_5$ of $T_{v_3}$ leads from a vertex of odd rank to
its successor. So $v_4$ is the successor of $v_5$, a contradiction. Therefore
$a_1=v_1$ and $q^*=v_3$.
\end{proof}

The lemmas of this subsection and \Cref{nh:repair} combine to the following
statement, which is the form in which the second repair is used.

\begin{lemma}\label{nh:bip}
Let $G$ be a cyclically $6$-edge-connected snark of girth at least six
without a Frank pair, and let $w$ be a vertex of $G$ omitted by a rim $R$.
Suppose that every cyclic $6$-edge cut containing an edge at $w$ has a shore
with six vertices. Then the graph $G-(\set w\cup N(w))$ is bipartite.
\end{lemma}

\begin{proof}
Fix a direction of $R$. Consider two consecutive vertices $p,q=p^+$ of $R$
that are not anchors and both have odd type. We call such a pair an
\emph{odd pair}, and define \emph{even pairs} similarly. Let $S$ and $a_1$ be
as in \Cref{nh:repair}. Since $G$ is cyclically $6$-edge-connected,
$d(S)=6$. The cut contains the edge $wa_1$, because $w\in S$ and
$a_1\notin S$. By hypothesis one shore has six vertices. By
\Cref{nh:hexshore} the mate $q^*$ of $q$ is the second vertex after an anchor
$a_1$. The type of $q^*$ is even because $q$ has odd type, and $a_1^+$ has
even type by \Cref{nh:endtypes}. All gaps have length at least five, so
$a_1^+$ and $q^*$ are not anchors and form an even pair. The map sending the
odd pair $(p,q)$ to the even pair $(a_1^+,q^*)$ is injective, since $q^*$
determines $q$.

Thus there are at most as many odd pairs as even pairs. Reversing the
direction exchanges odd and even pairs and gives the opposite inequality. So
the two numbers are equal and the map is a bijection. Every even pair
therefore consists of the first two vertices after an anchor. By reversing
the direction, every odd pair consists of the last two vertices before an
anchor.

Consider a gap from $\alpha$ to $\beta$. It has an even number of interior
vertices, at least four. The first has even type and the last has odd type.
If the types do not alternate on the interior, then only the first two and
the last two interior vertices can have equal types. If exactly one of these
two pairs had equal types, then the first and the last interior vertex would
have the same type, since their distance is odd. So both pairs have equal
types. Then $(\beta^{--},\beta^-)$ is an odd pair, where $\beta^{--}$ is the
predecessor of $\beta^-$. The mark $m$ of \Cref{nh:repair} for this pair is
the predecessor of $\beta^{--}$. The rank of $\beta$ is three. The rank of
$\alpha$ is odd as well, and the rank of the third anchor is even, because all
gaps are odd. So $a_1\in\set{\alpha,\beta}$, and the mate of $\beta^-$ is the
second vertex after $a_1$. If $a_1=\beta$, then $\beta^-$, $\beta$ and the
next two vertices form a circuit of length four, a contradiction. So the mate
of $\beta^-$ is the second vertex after $\alpha$. Reversing the direction, we
see that the mate of $\alpha^+$ is the second vertex before $\beta$. These two
chords, the edge joining the first two interior vertices and the edge joining
the last two interior vertices form a circuit of length four, a
contradiction.

Hence the types alternate on the interior of every gap. Mates have different
types. So in $G-(\set w\cup N(w))$ every edge joins two vertices of different
types.
\end{proof}

\subsection{Excluding cyclic five-edge cuts}\label{nh:sub:five}

In this subsection we suppose that $G$ is a counterexample with a cyclic
$5$-edge cut. Its girth is at least six by \Cref{nh:girth}. Let $A$ be an
inclusion-minimal subset of one shore of this cut among the sets that are
shores of cyclic $5$-edge cuts, and let $B$ be such a subset of the other
shore. Then $A\cap B=\varnothing$, and both have at least $25$ vertices by
\Cref{nh:twentyfive}. Each of the four sets $A$, $V(G)\setminus A$, $B$,
$V(G)\setminus B$ has five distinct ports by \Cref{nh:ports}. In particular a
vertex outside $A$ has at most one neighbour in $A$, and similarly for $B$.
We first show that the ports of $A$ and of $B$ are independent.

\begin{lemma}\label{nh:indep}
No two ports of $A$ are adjacent, and no two ports of $B$ are adjacent.
\end{lemma}

\begin{proof}
If two ports of $A$ were adjacent, deleting them from $A$ would give a set
$A'$ with $d(A')=5-2+2=5$ and at least $23$ vertices. Both $A'$ and its
complement contain circuits, contradicting the minimality of $A$. The same
argument applies to $B$.
\end{proof}

Next we describe how small cyclic cuts can meet $A$ and $B$.

\begin{lemma}\label{nh:split}
\begin{enumerate}
\item No cyclic $5$-edge cut splits $A$ or $B$.
\item If a cyclic $6$-edge cut splits both $A$ and $B$, then one of its
shores is the vertex set $C$ of a hexagon with $\abs{C\cap A}=\abs{C\cap B}=3$.
The three vertices of $C\cap B$ form a path whose two ends are ports of $B$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\cut C$ be a cyclic cut of size at most six that splits $A$. By
exchanging $C$ with its complement if necessary, we may assume that
$A_1=C\cap A$ contains at most two ports of $A$. Let $c$ be the number of these
ports, and put $A_2=A\setminus C$, $E_1=C\setminus A$ and
$\lambda=e(A_1,A_2)$. So $d(A_1)=\lambda+c$.

We claim that $\lambda\ge c+1$. If $A_1$ contains a circuit, then
$\cut{A_1}$ is a cyclic cut and $d(A_1)\ge6$ by the minimality of $A$, so
$\lambda\ge6-c\ge c+1$. If $A_1$ induces a forest with $k$ vertices and $h$
components, then $\lambda=k+2h-c$. For $c\le1$ this is at least $3-c\ge c+1$.
For $c=2$ it is at least three, because two ports of $A$ are not adjacent and
hence $k\ge3$ or $h\ge2$.

The edges of $\cut C$ with an end in $A_1$ are the $\lambda$ edges to $A_2$ and
$c-e(A_1,E_1)$ edges to vertices outside $A\cup C$. The remaining edges of
$\cut C$ and the edges between $A_1$ and $E_1$ form $\cut{E_1}$. Since
$e(A_1,E_1)\le c$, we get
\begin{equation}\label{nh:dE1}
 d(E_1)=d(C)-\lambda-c+2e(A_1,E_1)\le d(C)-\lambda+c\le d(C)-1 .
\end{equation}
By \eqref{nh:sum} we also have
\begin{equation}\label{nh:dA1}
 d(A_1)=d(C)-d(E_1)+2e(A_1,E_1).
\end{equation}
Moreover $e(A_1,E_1)\le\abs{E_1}$, since each vertex outside $A$ has at most
one neighbour in $A$.

(i) Let $d(C)=5$. If $E_1=\varnothing$, then $C$ is a proper subset of $A$,
contradicting the minimality of $A$. So $E_1\neq\varnothing$ and
$d(E_1)\le4$. The complement of $E_1$ contains $A$. Since $G$ is cyclically
$5$-edge-connected, $E_1$ contains no circuit. Hence $\abs{E_1}\le2$ and
$d(E_1)\ge\abs{E_1}+2$. By \eqref{nh:dA1},
\[
 d(A_1)\le5-(\abs{E_1}+2)+2\abs{E_1}=3+\abs{E_1}\le5 .
\]
By the minimality of $A$ the set $A_1$ contains no circuit, so
$\abs{A_1}\le3$. Then $\abs C\le5$, and $C$ contains no circuit, a
contradiction. The proof for $B$ is the same.

(ii) Let $d(C)=6$ and suppose that $\cut C$ splits $B$ as well. Then $E_1$
contains a vertex of $B$, and $d(E_1)\le5$ by \eqref{nh:dE1}. If $E_1$
contained a circuit, then $\cut{E_1}$ would be a cyclic $5$-edge cut
splitting $B$, because $B\setminus C$ is non-empty and disjoint from $E_1$.
This is excluded by (i). So $E_1$ induces a forest and
$1\le\abs{E_1}\le3$. Furthermore, if $d(A_1)\le5$, then $A_1$ contains no
circuit by minimality, and $\abs{A_1}\le d(A_1)-2$.

If $\abs{E_1}=1$, then $d(A_1)\le6-3+2=5$ and $\abs C\le4$, a contradiction.

Let $\abs{E_1}=2$. Since $d(E_1)\le5$, the two vertices of $E_1$ are adjacent
and $d(E_1)=4$. If $e(A_1,E_1)\le1$, then $d(A_1)\le4$ and $\abs C\le4$, a
contradiction. So both vertices of $E_1$ have a neighbour in $A$. One of them
belongs to $B$. It is a port of $B$, so its other neighbours belong to $B$, and
the second vertex of $E_1$ is also a port of $B$. This contradicts
\Cref{nh:indep}.

Let $\abs{E_1}=3$. Then $d(E_1)=5$ and $E_1$ induces a path. If all three
vertices had a neighbour in $A$, then, as before, a vertex of $E_1\cap B$
would be a port of $B$, a neighbour of it in $E_1$ would belong to $B$ and
would be a port of $B$, contradicting \Cref{nh:indep}. So $e(A_1,E_1)\le2$ and
$d(A_1)\le6-5+4=5$, which gives $\abs{A_1}\le3$ and $\abs C\le6$. As $C$
contains a circuit, $C$ is the vertex set of a hexagon and $\abs{A_1}=3$. Each
of the forests on $A_1$ and $E_1$ has at most two edges and
$e(A_1,E_1)\le2$, so all three numbers are two. Thus $A_1$ and $E_1$ induce
paths, and the two ends of the path on $E_1$ have a neighbour in $A$. Let
$u_1u_2u_3$ be this path. If $u_1\in B$, then $u_1$ is a port of $B$, so
$u_2\in B$. By \Cref{nh:indep}, $u_2$ is not a port, so $u_3\in B$. The same
holds with $u_1$ and $u_3$ exchanged. If $u_2$ were the only vertex of
$E_1\cap B$, then two edges of $\cut B$ would end at $u_2$, a contradiction.
Hence $E_1\subseteq B$, and $u_1,u_3$ are ports of $B$.
\end{proof}

We now choose the rim to which the lemmas of the preceding subsections will be
applied.

\begin{lemma}\label{nh:choice}
There are a vertex $w\in B$ and a rim $R$ omitting $w$ with the following
properties.
\begin{enumerate}
\item $w$ is not a port of $B$, and all anchors of $R$ belong to $B$.
\item No neighbour of $w$ has two neighbours among the ports of $B$.
\item The vertices of $A$ are consecutive on $R$.
\item If $p$ and $q$ are consecutive vertices of $R$ of the same type, both in
$A$, then the mate of $p$ or the mate of $q$ is outside $A$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $P_B$ be the set of the five ports of $B$, and let $L$ be the set of
vertices of $B$ with at least two neighbours in $P_B$. The ports are pairwise
non-adjacent, so $L\cap P_B=\varnothing$, and exactly ten edges join $P_B$ to
$B\setminus P_B$. Hence $\abs L\le5$. Suppose that $\abs L=5$. Then all ten
edges end in $L$ and every vertex of $L$ has exactly one further edge. The
set $B'=B\setminus(P_B\cup L)$ satisfies $d(B')\le5$ and $\abs{B'}\ge15$, so
it contains a circuit. Its complement contains $A$. So $\cut{B'}$ is a cyclic
$5$-edge cut, which contradicts the minimality of $B$. Hence $\abs L\le4$.

For each vertex of $L$ with exactly two neighbours in $P_B$, its third
neighbour belongs to $B\setminus P_B$. Let $L'$ be the set of these third
neighbours. We bound the number of vertices of $B$ that belong to
$P_B\cup L'$ or have a neighbour in it. The ports contribute five vertices.
Their neighbours in $B$ number at most $\abs L+(10-2\abs L)=10-\abs L$ and
include $L$. A vertex of $L'$ has a neighbour in $L$, so it contributes at
most itself and two further neighbours. In total there are at most
\[
 5+(10-\abs L)+3\abs L=15+2\abs L\le23
\]
such vertices. Since $\abs B\ge25$, there is a vertex $v$ of $B$ such that no
vertex of $\set v\cup N(v)$ is in $P_B\cup L'$. As $v$ is not a port, all its
neighbours belong to $B$, and since they are not ports, none of the vertices
of $\set v\cup N(v)$ has a neighbour in $A$. By \Cref{nh:passage} there are
$w\in\set v\cup N(v)$ and a rim $R$ omitting $w$ for which (iii) holds. The
vertex $w$ is in $B\setminus(P_B\cup L')$, which gives (i). A vertex adjacent
to $w$ belongs to $B$. If it had two neighbours in $P_B$, then it would be in
$L$ and $w\notin P_B$ would be its third neighbour, so $w\in L'$. This
contradiction proves (ii).

For (iv), suppose that $p,q\in A$ are consecutive vertices of the same type
and that both mates are in $A$. Choose the direction of $R$ such that the
type is odd, and choose the names such that $q=p^+$. Let $S$ and $a_1$ be as
in \Cref{nh:repair}. Then $p^*\in S$ and $q^*\notin S$ are in $A$, so $\cut S$
splits $A$. By \Cref{nh:split}(i), $d(S)=6$. Now $w\in S$ and $a_1\notin S$,
and both are in $B$ by (i). So $\cut S$ also splits $B$. By
\Cref{nh:split}(ii), one shore is the vertex set $C$ of a hexagon with
$\abs{C\cap A}=\abs{C\cap B}=3$. By \Cref{nh:hexshore}, $C$ consists of
consecutive vertices $v_0,\dots,v_5$ of $R$ with $a_1=v_1\in B$ and
$q^*=v_3\in A$. The set $A$ consists of at least $25$ consecutive vertices of
$R$, contains $v_3$ and does not contain $v_1$. If it contained $v_2$, it
would contain $v_2,v_3,\dots,v_{5}$, contradicting $\abs{C\cap A}=3$. So $A$
begins with $v_3$, and $C\cap A=\set{v_3,v_4,v_5}$. Hence
$C\cap B=\set{v_0,v_1,v_2}$, and by \Cref{nh:split}(ii) the ends $v_0$ and
$v_2$ of this path are ports of $B$. So the neighbour $a_1=v_1$ of $w$ has two
neighbours in $P_B$, contradicting (ii).
\end{proof}

With this rim we can determine the structure of $G[A]$.

\begin{lemma}\label{nh:Abip}
The graph $G[A]$ is bipartite.
\end{lemma}

\begin{proof}
Let $w$ and $R$ be as in \Cref{nh:choice}. The hypotheses of
\Cref{nh:interval} hold for $A$ and $R$. Number $A$ by $1,\dots,2k+1$ along
$R$, and let $l,s,h$ and $\mu$ be as in that lemma. Then $h$ is even, and by
\Cref{nh:interval}(iii) we may choose the names such that $l$ is odd. The
ports $1,l,s,h,2k+1$ are pairwise non-adjacent.

Let $A_0=A\setminus\set{l,s,h}$. The mate of every vertex of $A_0$ is in
$A_0$. Colour each vertex of $A_0$ with its type. By \Cref{nh:choice}(iv) any
two consecutive vertices of $R$ in $A_0$ have different colours, and so have
the two ends of each chord. Since the chords inside $A$ form a perfect
matching of $A_0$, both colours occur equally often on $A_0$.

\emph{The neighbours of $l$ and $s$.} For odd $j$ let $\Pi_j$ be the path
$\mu\cup T^I_j$ with $I=\set{1,\dots,2k+1}$. The only edge of $\Pi_j$ that is
not an edge of $G$ is $\set{l,s}$. The path $\Pi_l$ begins with $l,s$, ends
with $h$, and all vertices between $s$ and $h$ are in $A_0$. So the colours
alternate on $\Pi_l$ between $s$ and $h$. The vertices $l-1$ and $l+1$ belong
to $A_0$ and have even distance from $l$ on $\Pi_l$. Hence they have the same
colour.

Now let $j=1$. The vertices $1$ and $2$ belong to $A_0$ and have different
colours, and their distance on $\Pi_1$ is even. Consecutive vertices of $\Pi_1$
that belong to $A_0$ have different colours. So the part of $\Pi_1$ between
$1$ and $2$ contains a vertex outside $A_0$. This vertex is $l$ or $s$, since
$h$ is an end of $\Pi_1$. On $\Pi_1$ the vertices $l$ and $s$ are consecutive.
Let $l'$ and $s'$ be the elements paired with $l$ and $s$ in $T^I_1$. They
are neighbours of $l$ and $s$ on $R$ and belong to $A_0$. So the part of
$\Pi_1$ between $1$ and $2$ contains the four consecutive vertices
$l',l,s,s'$, in this or the reverse order. If $l'$ and $s'$ had different
colours, we could give $l$ the colour of $s'$ and $s$ the colour of $l'$. Then
the colours would alternate on $\Pi_1$ between $1$ and $2$, and $1$ and $2$
would have the same colour, a contradiction. So $l'$ and $s'$ have the same
colour.

The same argument for $j=2k+1$ and the vertices $2k+1$ and $2k$ shows that
the elements paired with $l$ and $s$ in $T^I_{2k+1}$ have the same colour. An
interior element of $I$ is paired with its two neighbours in $T_1^I$ and
$T_{2k+1}^I$, respectively. Since $l-1$ and $l+1$ have the same colour, all
four vertices $l\pm1$, $s\pm1$ have the same colour.

\emph{Extending the colouring.} Give $l$ and $s$ the colour $\kappa$ that is
different from this common colour. Now consecutive vertices have different
colours on each of the two intervals $\set{1,\dots,h-1}$ and
$\set{h+1,\dots,2k+1}$. Both intervals have an odd number of elements. In
their union, the number of vertices of colour $\kappa$ exceeds the number of
vertices of the other colour by two. In each interval the
numbers of the two colours differ by one, so in each interval $\kappa$ occurs
once more than the other colour and occurs at both
ends. In particular $h-1$ and $h+1$ have colour $\kappa$. Give $h$ the other
colour. The edges of $G[A]$ are the edges of $R$ between consecutive vertices
of $A$ and the chords inside $A_0$, and all of them join different colours.
\end{proof}

The bipartition of $G[A]$ now excludes cyclic $5$-edge cuts.

\begin{lemma}\label{nh:nofive}
A counterexample has no cyclic $5$-edge cut. In particular it is cyclically
$6$-edge-connected.
\end{lemma}

\begin{proof}
Otherwise let $A$ be as above. By \Cref{nh:everyrim} there is a rim omitting a
vertex $w$ of $A$ that is not a port of $A$. Its three anchors are in $A$ and
belong to the same part of the bipartition of $G[A]$ given by
\Cref{nh:Abip}. Each gap is a path of odd length joining two anchors, so it
is not contained in $A$ and contains at least two edges of $\cut A$. The three
gaps have no common edges, so $d(A)\ge6$, a contradiction.
\end{proof}

\subsection{Cyclic six-edge cuts}\label{nh:sub:six}

Let $G$ be a counterexample. By \Cref{nh:girth,nh:nofive} it has girth at
least six and is cyclically $6$-edge-connected. We call a cyclic $6$-edge cut
\emph{large} if neither of its shores has six vertices.
We begin with the analogue of \Cref{nh:ports} for cyclic $6$-edge cuts.

\begin{lemma}\label{nh:sixports}
Let $H$ be a shore of a cyclic $6$-edge cut of a counterexample $G$. Then
$\abs H$ is even, and the six edges of $\cut H$ have six distinct ends in
$H$.
\end{lemma}

\begin{proof}
Counting edge ends shows that $\abs H$ is even. If a vertex $v$ of $H$ were
incident with at least two edges of $\cut H$, then
$d(H\setminus\set v)\le5$, and $H\setminus\set v$ has at least five vertices
and so contains a circuit. This contradicts cyclic $6$-edge-connectivity.
\end{proof}

As before, the ends in $H$ of the edges of $\cut H$ are the \emph{ports} of
$H$.
\Needspace{8\baselineskip}
A bipartite shore of a cyclic $6$-edge cut is small, as the next lemma shows.

\begin{lemma}\label{nh:bipshore}
Let $H$ be a shore of a cyclic $6$-edge cut of a counterexample $G$, and
suppose that $G[H]$ is bipartite with parts of sizes $a\ge b$. Then either
$a=b$ and $\abs H=6$, or $a=b+2$ and $\abs H\le10$.
\end{lemma}

\begin{proof}
Let the two parts contain $x$ and $y$ ports, respectively. Counting the edges
of $G[H]$ from both sides gives $3a-x=3b-y$, so $x-y=3(a-b)$. Since $x+y=6$,
the number $x-y$ is even and at most six, and $a-b\in\set{0,2}$. If $a-b=2$,
then $x=6$ and $y=0$.

Suppose that the lemma is false. If $a=b$, then $\abs H>6$, and we choose a
vertex $w$ of $H$ that is not a port. If $a=b+2$, then $\abs H>10$ and
$a>6$, and we choose such a vertex $w$ in the part of size $a$. By
\Cref{nh:everyrim} there is a rim $R$ omitting $w$. The three anchors belong
to $H$ and lie in the same part. As in the proof of \Cref{nh:nofive}, each
gap contains at least two edges of $\cut H$. So $R$ contains all six edges of
$\cut H$. Every vertex of $H\setminus\set w$ is incident with two edges of
$R$. Let $a'$ and $b'$ be the numbers of vertices other than $w$ in the two
parts. Counting the edges of $R$ inside $H$ from both sides gives
$2a'-x=2b'-y$, so $x-y=2(a'-b')$. If $a=b$, then $\abs{a'-b'}=1$ and
$\abs{x-y}=2$, while $x-y=0$. If $a=b+2$, then $a'-b'=1$ and $x-y=2$, while
$x-y=6$. Both cases are impossible.
\end{proof}

The next case to exclude is a shore with eight vertices.

\begin{lemma}\label{nh:eight}
No shore of a cyclic $6$-edge cut of a counterexample $G$ has eight vertices.
Hence both shores of a large cut have at least ten vertices.
\end{lemma}

\begin{proof}
Let $H$ be a shore with eight vertices. Then $G[H]$ has $(24-6)/2=9$ edges. A
component of $G[H]$ that contains a circuit has at least six edges of
$\cut H$, so there is no other component, and $G[H]$ is connected. It has two
more edges than a spanning tree, so it contains two different circuits. As
$\abs H<12$ they are not disjoint, and $G[H]$ contains two vertices joined by
three internally disjoint paths, of lengths $l_1,l_2,l_3$. The sum of any two
of these lengths is at least six, and $l_1+l_2+l_3\le9$. So all three lengths
are three, the paths contain all eight vertices and all nine edges, and
$G[H]$ is bipartite with two parts of size four. This contradicts
\Cref{nh:bipshore}. The shores of a large cut have even order at least six
and different from six and eight.
\end{proof}

In a smallest shore of a large cut we find a vertex to which \Cref{nh:bip} can
be applied.

\begin{lemma}\label{nh:center}
Suppose that a counterexample $G$ has a large cut, and let $A$ be a shore of
smallest order among all shores of large cuts. Then $A$ contains a vertex
$w$ that is not a port of $A$ such that no large cut contains an edge at $w$.
\end{lemma}

\begin{proof}
Put $E=V(G)\setminus A$. Then $\abs A\le N/2$, so $\abs E\ge19$, and
$\abs A\ge10$. We will use repeatedly that a non-empty set $S$ with $d(S)\le5$ whose
complement contains a circuit contains no circuit, and hence
$\abs S\le d(S)-2$.

\emph{The ports of $A$ are pairwise non-adjacent.} If two of them were
adjacent, deleting them from $A$ would give a set $A'$ with
$d(A')=6-2+2=6$ and at least eight vertices. Both $A'$ and its complement
contain circuits. By \Cref{nh:eight}, $\abs{A'}\ge10$, so $\cut{A'}$ is a
large cut, contradicting the choice of $A$.

Since $\abs A\ge10$, there is a vertex of $A$ that is not a port, and all its
neighbours are in $A$. If no large cut splits $A$, we can take any such
vertex as $w$.

\emph{Large cuts splitting $A$.} Let $\cut C$ be a large cut that splits $A$.
By exchanging $C$ with its complement if necessary, we may assume that
$A_1=C\cap A$ contains $c\le3$ ports of $A$. Put $A_2=A\setminus C$,
$E_1=C\cap E$, $E_2=E\setminus C$ and $\lambda=e(A_1,A_2)$. If $E_1$ or $E_2$
were empty, then $C$ or its complement would be a proper subset of $A$,
contradicting the choice of $A$. As in \eqref{nh:dE1} and \eqref{nh:dA1},
\begin{equation}\label{nh:six}
 d(E_1)=6-\lambda-c+2e(A_1,E_1)\le6-\lambda+c,\qquad
 d(A_1)=6-d(E_1)+2e(A_1,E_1).
\end{equation}
By \Cref{nh:sixports}, a vertex of $E$ has at most one neighbour in $A$.

Suppose that $\lambda>c$. Then $d(E_1)\le5$ and $E_1$ contains no circuit, so
$\abs{E_1}\le3$. If $\abs{E_1}\le2$, then
\[
 d(A_1)\le6-(\abs{E_1}+2)+2\abs{E_1}=4+\abs{E_1}\le6 .
\]
If $A_1$ contains a circuit, then $\cut{A_1}$ is a cyclic $6$-edge cut. It is
not large by the choice of $A$, so $\abs{A_1}=6$. If $A_1$ contains no
circuit, then $\abs{A_1}\le4$. In both cases $\abs C\le8$, contradicting
\Cref{nh:eight}. Let $\abs{E_1}=3$. Then $d(E_1)=5$. If all three vertices of
$E_1$ had a neighbour in $A$, then $e(E_1,E_2)=5-3=2$ and
$d(E_2)=6-3+2=5$. But $\abs{E_2}\ge16$ and the complement of $E_2$ contains
$A$, a contradiction. So $e(A_1,E_1)\le2$ and $d(A_1)\le6-5+4=5$. Then
$\abs{A_1}\le3$ and $\abs C\le6$, a contradiction.

So $\lambda\le c$, and $d(A_1)=\lambda+c\le2c$. Suppose
that $c\le2$. Then $d(A_1)\le4$ and $\abs{A_1}\le2$. If $\abs{A_1}=1$, then
$c\le1$ and $d(A_1)=3>2c$, a contradiction. If $\abs{A_1}=2$, then
$d(A_1)\ge4$, so $c=2$ and $d(A_1)=4$, and $A_1$ consists of two adjacent
ports, a contradiction. Hence $c=3$ and $d(A_1)\le6$. If $d(A_1)\le5$, then
$A_1$ contains no circuit and at most three vertices, so it consists of three
ports. As they are pairwise non-adjacent, $d(A_1)=9$, a contradiction. We
conclude that
\[
 c=3,\qquad \lambda=3,\qquad d(A_1)=d(A_2)=6,
\]
and $A_2$ also contains three ports of $A$.

Let $i\in\set{1,2}$. If $A_i$ contains a circuit, then $\cut{A_i}$ is a cyclic
$6$-edge cut, and by the choice of $A$ the set $A_i$ has six vertices and
induces a hexagon. If $A_i$ induces a forest, then $6=k+2h$ with
$k\ge3$ vertices and $h$ components, so $k=4$ and $h=1$. A tree on four
vertices with three pairwise non-adjacent vertices is a star, and the ports
are its three leaves. If both $A_1$ and $A_2$ are stars, then $\abs A=8$,
contradicting \Cref{nh:eight}. Suppose that both are hexagons. The three ports
alternate on each of them, and the $\lambda=3$ edges between $A_1$ and $A_2$
join the vertices that are not ports of $A$. So $G[A]$ is bipartite, where one
part consists of the ports in $A_1$ and the vertices of $A_2$ that are not
ports. Both parts have size six, contradicting \Cref{nh:bipshore}. Hence one
of $A_1,A_2$ is a star and the other is a hexagon.

\emph{The structure of $A$.} The three leaves of the star are ports of $A$ and
are joined to the three vertices of the hexagon that are not ports. So $G[A]$
arises from $K_4$ by subdividing every edge once. The six subdividing vertices
are the ports of $A$, and the four original vertices are not ports. We have
shown that every large cut splitting $A$ divides $A$ into the star formed by
an original vertex and its three neighbours and the hexagon formed by the
other vertices.

For the cut $\cut C$ we have $\abs C,\abs{V(G)\setminus C}\ge10$ and
$\abs{A_1},\abs{A_2}\le6$, so $\abs{E_1},\abs{E_2}\ge4$. The complement of
each of these sets contains $A$, so $d(E_1),d(E_2)\ge6$. By \eqref{nh:six} we
have $d(E_1)=2e(A_1,E_1)$, where $e(A_1,E_1)\le c=3$. So
$e(A_1,E_1)=3$, and by symmetry $e(A_2,E_2)=3$. Thus all edges of $\cut A$ at
ports in $A_i$ have their other end in $E_i$. Of the six edges of $\cut C$,
three join $A_1$ to $A_2$, so
\begin{equation}\label{nh:three}
 e(E_1,E_2)=3 .
\end{equation}
Also, the side of $\cut C$ containing the star has at least six vertices in
$E$.

\emph{Only one star occurs.} Suppose that two large cuts split $A$ and
determine the stars at two different original vertices $s_1$ and $s_2$. For
$i\in\set{1,2}$ let $K_i\subseteq E$ be the part of $E$ on the side of the
star at $s_i$. By \eqref{nh:three} exactly three edges join $K_i$ to
$E\setminus K_i$, and $\abs{K_i}\ge6$. Consider the four sets
\[
 K_1\cap K_2,\quad K_1\setminus K_2,\quad K_2\setminus K_1,\quad
 E\setminus(K_1\cup K_2).
\]
For $S\subseteq E$ let $d_E(S)=e(S,E\setminus S)$, and let $t(S)$ be the
number of edges joining $S$ to $A$. So $d(S)=d_E(S)+t(S)$. The two stars have
exactly one port in common, the vertex subdividing $s_1s_2$. Therefore
$t(S)$ has the values $1,2,2,1$ on the four sets, in the order given. In
particular they are non-empty. Counting edges, we have
\begin{align}
 d_E(K_1\cap K_2)+d_E(E\setminus(K_1\cup K_2))&\le d_E(K_1)+d_E(K_2)=6,
 \label{nh:sub1}\\
 d_E(K_1\setminus K_2)+d_E(K_2\setminus K_1)&\le d_E(K_1)+d_E(K_2)=6.
 \label{nh:sub2}
\end{align}
Let $S$ be one of the four sets. If $S$ contains a circuit, then $d(S)\ge6$
and $d_E(S)\ge4$. Otherwise $d(S)\ge\abs S+2\ge t(S)+2$, since the $t(S)$
edges between $S$ and $A$ have distinct ends in $S$. So $d_E(S)\ge2$ in both
cases. By \eqref{nh:sub1} the sets $S=K_1\cap K_2$ and
$S=E\setminus(K_1\cup K_2)$ satisfy $d_E(S)\le4$ and $d(S)\le5$, so each of
them has at most three vertices. Since $\abs E\ge19$, one of
$K_1\setminus K_2$ and $K_2\setminus K_1$ has at least seven vertices, say
$K_2\setminus K_1$. Then $d(K_2\setminus K_1)\ge6$ and
$d_E(K_2\setminus K_1)\ge4$. By \eqref{nh:sub2},
$d_E(K_1\setminus K_2)\le2$ and $d(K_1\setminus K_2)\le4$, so
$\abs{K_1\setminus K_2}\le2$. Hence $\abs{K_1}\le3+2=5$, contradicting
$\abs{K_1}\ge6$.

So all large cuts splitting $A$ determine the star at the same original
vertex $w$. This vertex is not a port of $A$, and it is on the same side as
its three neighbours for each of these cuts. A large cut that does not split
$A$ contains no edge at $w$, because the neighbours of $w$ are in $A$.
\end{proof}

\Needspace{6\baselineskip}
We can now exclude large cuts.

\begin{lemma}\label{nh:nolarge}
A counterexample has no large cut.
\end{lemma}

\begin{proof}
Suppose that a counterexample $G$ has a large cut, and let $A$ and $w$ be as
in \Cref{nh:center}. By \Cref{nh:everyrim} some rim omits $w$. Every cyclic
$6$-edge cut containing an edge at $w$ has a shore with six vertices. By
\Cref{nh:bip} the graph $G-(\set w\cup N(w))$ is bipartite. As $w$ is not a
port of $A$, the set $\set w\cup N(w)$ is contained in $A$. So the graph
induced by the other shore $E=V(G)\setminus A$ is bipartite. Since
$\abs E\ge19$, this contradicts \Cref{nh:bipshore}.
\end{proof}

\subsection{Conclusion}\label{nh:sub:end}

\begin{proof}[Proof of \Cref{thm:nearham}]
Suppose that $G$ is a counterexample. By \Cref{nh:girth,nh:nofive,nh:nolarge}
it has girth at least six, it is cyclically $6$-edge-connected, and every
cyclic $6$-edge cut has a shore with six vertices. By
\Cref{nh:everyrim,nh:bip}, $G-(\set w\cup N(w))$ is bipartite for every vertex
$w$. So every odd circuit $K$ meets $\set w\cup N(w)$ for every vertex $w$. In
other words, every vertex outside $K$ has a neighbour on $K$. Since a vertex
of $K$ has only one neighbour that is not its neighbour along $K$, we get
$N-\abs K\le\abs K$. Hence every odd circuit of $G$ has length at least
$N/2$.

Let $R$ be a rim omitting $w$ and let $a$ be an anchor. As in the proof of
\Cref{nh:endtypes}, the path $R-aa^+$ and the spoke $aw$ form a Hamilton path
of $G$. As in the proof of \Cref{nh:hampath}, the ends of this path lie on
two different circuits $K_1$ and $K_2$ of a $2$-factor of $G$, and each of
these circuits has odd length, because all its vertices except one are
matched along it. Both have length at least $N/2$. Therefore
$\abs{K_1}=\abs{K_2}=N/2$, every vertex of $G$ is on $K_1$ or $K_2$, and we
put $k=N/2$. Then $k$ is odd and $k\ge19$. Each of the $k$ vertices of $K_2$
has a neighbour on $K_1$, and each of the $k$ vertices of $K_1$ has only one
edge outside $K_1$. So the edges outside $K_1\cup K_2$ form a perfect matching
between $V(K_1)$ and $V(K_2)$.

Let $u$ and $u'$ be adjacent vertices of $K_1$, and let $z$ and $z'$ be the
vertices of $K_2$ matched with them. The two paths on $K_2$ between $z$ and
$z'$ have lengths with odd sum $k$. Let $l$ be the odd and $k-l$ the even one
of these lengths. Since $G$ has no circuit of length four, $l\ne1$ and
$l\ge3$. The path of length $k-l$, the edges $uz$ and $u'z'$ and the edge $uu'$
form a circuit of odd length $k-l+3\le k$. This length is at least $k$, so
$l=3$. Thus the vertices matched with adjacent vertices of $K_1$ have
distance three on $K_2$. By symmetry the same holds with $K_1$ and $K_2$
exchanged.

Label the vertices of $K_1$ and of $K_2$ in cyclic order by the elements of
$\mathbb Z/k\mathbb Z$, and let the vertex $i$ of $K_1$ be matched with the
vertex $\pi(i)$ of $K_2$. Then $\pi(i+1)-\pi(i)\in\set{3,-3}$ for every $i$.
These differences are all equal, since two consecutive differences with
opposite signs would give $\pi(i+2)=\pi(i)$. So there is
$\varepsilon\in\set{1,-1}$ with $\pi(i+3)-\pi(i)=9\varepsilon$ for every $i$.
Choose $i,i'$ with $\pi(i')=\pi(i)+1$. By the statement with $K_1$ and $K_2$
exchanged, $i'-i\in\set{3,-3}$, so $1=\pi(i')-\pi(i)\in\set{9,-9}$ in
$\mathbb Z/k\mathbb Z$. Hence $k$ divides $8$ or $10$, which is impossible for
odd $k\ge19$.
\end{proof}

\section{Critical snarks with a cyclic \texorpdfstring{$4$}{4}-edge cut}\label{sec:fourcut}

This section treats the critical snarks that are not cyclically
$5$-edge-connected.

\begin{theorem}\label{thm:fourcut}
Every critical snark that has a cyclic $4$-edge cut has a Frank pair.
\end{theorem}

Throughout this section $G$ is a critical snark that has a cyclic $4$-edge
cut. We colour the two shores of a suitable cyclic $4$-edge cut
separately, orient each shore by means of two bicoloured subgraphs, and
join the orientations along the cut. One possible obstruction remains, and
a count of colourings after the deletion of a boundary vertex removes it.

\subhd{Colour patterns on the shores}
By \Cref{pre:cuts}, every edge cut of size at most three in $G$ has size
three, and one of its shores is a single vertex.
We first record two properties of the shores of a cyclic $4$-edge cut.

\begin{lemma}\label{fc:lem:shore}
Let $S$ be a shore of a cyclic $4$-edge cut of $G$.
\begin{enumerate}
\item The four edges of $\cut{S}$ have distinct ends in $S$.
\item If $S'$ is a non-empty proper subset of $S$, then at least two edges
join $S'$ to $S\setminus S'$.
\end{enumerate}
\end{lemma}

\begin{proof}
Suppose that a vertex $v\in S$ is incident with at least two edges of
$\cut{S}$. Then $v$ has at most one neighbour in $S$, so it lies on no
circuit contained in $S$, and $S\setminus\set{v}$ still contains a circuit.
Moreover $d(S\setminus\set{v})\le 4-2+1=3$. Neither shore of
$\cut{S\setminus\set{v}}$ is a single vertex, a contradiction. This proves
(i).

For (ii), let $m$ be the number of edges between $S'$ and $S\setminus S'$.
Then
\[
  d(S')+d(S\setminus S')=4+2m ,
\]
and both terms on the left are at least three, so $m\ge1$. A set $R$
contained in $S$ with $d(R)=3$ is a single vertex, since its
complement contains the other shore. If $m=1$, both terms are equal to
three, so $S'$ and $S\setminus S'$ are single vertices and $\abs{S}=2$. This
is impossible because $S$ contains a circuit. Hence $m\ge2$.
\end{proof}

Let $S$ be a shore of a cyclic $4$-edge cut. Its four terminals are at
distinct vertices by \Cref{fc:lem:shore}, and we consider the colourings of
$S$ defined in \Cref{sec:pre}. Counting edge ends gives
$3\abs S\equiv4\pmod2$, so $\abs S$ is even, and by \Cref{pre:parity} each
colour occurs on an even number of terminals in every colouring of $S$.
Hence, up to a permutation of the colours, the terminals show one of four
\emph{patterns}: all four terminals have the same colour, or the terminals
are split into two pairs, with one colour on each pair and different
colours on different pairs. There are three patterns of the second kind.

For two colours $X$ and $Y$ of a colouring of $S$ we use the $XY$-paths and
$XY$-circuits of \Cref{sec:pre}. Exchanging the two colours on such a path
or circuit is the switching defined there, and it gives another colouring.
The patterns are distributed over the two shores as follows.

\begin{lemma}\label{fc:lem:patterns}
Let $S$ and $S'$ be the two shores of a cyclic $4$-edge cut of $G$. Each
shore has colourings with exactly two of the four patterns, and no pattern
occurs on both shores.
\end{lemma}

\begin{proof}
The shore $S'$ contains a circuit and hence an edge $uv$, which is
critical. A $3$-edge-colouring of $G-\set{u,v}$ colours all edges with both
ends in $S$. By \Cref{fc:lem:shore}, a vertex of $S$ carries at most one
terminal, and this terminal can be given the colour missing at the vertex.
Thus $S$ has a colouring, and by symmetry so does $S'$.

If the same pattern occurred on both shores, a permutation of the colours
on one shore would make the two colourings agree on the four edges of the
cut, and $G$ would be $3$-edge-colourable. So the sets of patterns of $S$
and $S'$ are disjoint.

It remains to show that each shore has at least two patterns. Suppose
first that all four terminals of $S$ have colour $X$. The $XY$-path that
starts at one terminal ends at another one. Exchanging $X$ and $Y$ on it
gives a pattern with two pairs. Suppose next that two terminals have
colour $X$ and two have colour $Y$, and consider the $XY$-path that
starts at a terminal $t$ of colour $X$. If it ends at the other terminal
of colour $X$, the exchange makes all four terminals $Y$. If it ends at a
terminal $t'$ of colour $Y$, then after the exchange $t$ has the colour of
the terminal of colour $Y$ different from $t'$, so $t$ belongs to a new
pair. In each case the pattern has changed.
\end{proof}

By \Cref{fc:lem:patterns}, exactly one shore of each cyclic $4$-edge cut has
a colouring in which the four terminals have the same colour. We call this
shore \emph{isochromatic} and the other one \emph{heterochromatic}. The
second pattern of the isochromatic shore splits the four edges of the
cut into two \emph{pairs}. In every colouring of the isochromatic shore the
two terminals of a pair have equal colours. The heterochromatic shore has
precisely the other two patterns, so in every one of its colourings the
two terminals of a pair have different colours.

\subhd{The choice of the cut}
Among all heterochromatic shores of cyclic $4$-edge cuts of $G$, let $B$ be
one that is minimal under inclusion, and let $A=V(G)\setminus B$ be the
isochromatic shore of the same cut. Then
\begin{equation}\label{fc:eq:minimal}
\begin{minipage}{.8\linewidth}
every shore of a cyclic $4$-edge cut of $G$ that is properly
contained in $B$ is isochromatic.
\end{minipage}
\end{equation}
Denote the edges of $\cut{B}$ by $e_0,e_1,e_2,e_3$ so that
$\set{e_0,e_1}$ and $\set{e_2,e_3}$ are the two pairs, and let $A_i\in A$
and $B_i\in B$ be the ends of $e_i$. We call $e_0,\dots,e_3$ the
\emph{joining edges}. The terminals of $A$ and of $B$ that come from $e_i$
are called terminal $i$.
The ends of the two pairs in $B$ cannot be separated by a small cut.

\begin{lemma}\label{fc:lem:separate}
No edge cut of $G$ of size at most five has $B_0,B_1$ in one shore and
$B_2,B_3$ in the other.
\end{lemma}

\begin{proof}
Suppose that $B_0,B_1\in R$, $B_2,B_3\notin R$ and $d(R)\le5$. Put
$T=B\cap R$ and $W=B\setminus R$, and let $k$ be the number of edges between
$T$ and $W$.

At least two edges of $\cut{R}$ have an end in $A$. If $R$
contains some vertices of $A$ but not all of them, this follows from
\Cref{fc:lem:shore}(ii) for the shore $A$. If $A\subseteq R$, the edges
$e_2,e_3$ belong to $\cut{R}$, and if $A\cap R=\emptyset$, the edges
$e_0,e_1$ do. Hence $k\le3$. By \Cref{fc:lem:shore}(ii) for the shore $B$ we
have $k\ge2$, so $k\in\set{2,3}$.

Two joining edges have an end in $T$ and two have an end in $W$, so
$d(T)=d(W)=k+2\le5$. A set of at least two vertices that spans no edge has
at least six edges in its boundary. Therefore $T$ and $W$ both span an edge.

Let $uv$ be an edge with both ends in $W$. As $uv$ is critical,
$G-\set{u,v}$ has a $3$-edge-colouring. Keep the colours of the edges with
both ends in $A\cup T$. Every other edge incident with a vertex of
$A\cup T$ has its second end in $W$; colour these edges, at each vertex of
$A\cup T$, with the colours missing there. We obtain a colouring of
$A$, in which $e_0$ and $e_1$ have the same colour because $A$ is
isochromatic, and at the same time a proper colouring of all edges
incident with $T$. The same argument with an edge that has both ends in $T$
gives a proper colouring of all edges incident with $W$ in which $e_2$ and
$e_3$ have the same colour.

Consider the $k$ edges between $T$ and $W$ in the first colouring. By
\Cref{pre:parity}, the number of edges of each colour in $\cut{T}$ has the
parity of $\abs T$, which is the parity of $d(T)=k+2$.
Since $e_0,e_1$ have equal colours, the number of edges of each colour among
the $k$ edges between $T$ and $W$ has the parity of $k$. For $k=2$
the two edges have the same colour, and for
$k=3$ the three edges have distinct colours. The same holds for the second
colouring. Hence some permutation of the colours of the second
colouring makes the two agree on all edges between $T$ and $W$.
Together they form a colouring of $B$ in which the terminals $0,1$ have
equal colours and the terminals $2,3$ have equal colours. This contradicts
the choice of $B$ as a heterochromatic shore.
\end{proof}

\subhd{A choice of sign in an isochromatic shore}
The next lemma says that inside an isochromatic shore the direction of one
particular edge can be prescribed.

\begin{lemma}\label{fc:lem:sign}
Let $C$ be the isochromatic shore of a cyclic $4$-edge cut of $G$, with
pairs of terminals $\set{p,q}$ and $\set{r,s}$, and let $v\in C$ be the
vertex that carries $p$. Consider the colourings of $C$ in which $p,q$ have
colour $X$ and $r,s$ have colour $Z$. In each of them, direct the $YZ$-path
that joins the terminals $r$ and $s$ from $r$ to $s$, and direct every
$YZ$-circuit cyclically in one of its two directions. Then the colouring
and the directions of the circuits can be chosen so that the edge of colour
$Y$ at $v$ leaves $v$, and they can be chosen so that it enters $v$.
\end{lemma}

\begin{proof}
Let $\mathcal C$ be the set of the colourings described in the lemma. It is
non-empty, because the pattern with pairs $\set{p,q}$ and $\set{r,s}$ occurs
on $C$. In a colouring from $\mathcal C$ the only terminals of colour $Y$
or $Z$ are $r$ and $s$, so there is a unique $YZ$-path and it joins them.
The vertex $v$ is incident with one edge of colour $Y$ and one of colour
$Z$. If for some member of $\mathcal C$ the vertex $v$ lies on a
$YZ$-circuit, both directions of this circuit are available and the lemma
holds. Let $n^+$ and $n^-$ be the numbers of those members of $\mathcal C$
for which $v$ lies on the $YZ$-path and the edge of colour $Y$ at $v$
leaves, respectively enters, $v$. We show that
\begin{equation}\label{fc:eq:balance}
  n^+=n^- .
\end{equation}
If no member of $\mathcal C$ has $v$ on a $YZ$-circuit, then
$n^++n^-=\abs{\mathcal C}>0$, so both numbers are positive and the lemma
follows.

By \Cref{fc:lem:shore}(i), two edges join $v$ to $C\setminus\set{v}$. Delete
$v$ together with $p$, and let $a,b$ be the terminals which these two edges
leave on $C\setminus\set{v}$. A colouring of $C\setminus\set{v}$ now has the
five terminals $q,r,s,a,b$. If $a$ and $b$ have different colours in it, we
can restore $v$ and give $p$ the third colour, which produces a colouring
of $C$. Since $C$ is isochromatic, we conclude:
\begin{equation}\label{fc:eq:restore}
\text{if $a$ and $b$ have different colours, then $r$ and $s$ have the
same colour.}
\end{equation}

Let $\mathcal N$ be the set of colourings of $C\setminus\set{v}$ in which
$q,r,s$ have the colours $X,Z,Y$, respectively. By \eqref{fc:eq:restore},
$a$ and $b$ have equal colours in every member of $\mathcal N$. For a colour
$i$, let $\mathcal N_i$ be the set of those members in which
this colour is $i$. We claim that
\begin{equation}\label{fc:eq:three}
  \abs{\mathcal N_Z}=\abs{\mathcal N_X}=\abs{\mathcal N_Y} .
\end{equation}

Take a colouring in $\mathcal N_Z$. Its terminals of colour $X$ or $Z$ are
$q,r,a,b$. If the $XZ$-path from $q$ ended at $a$ or at $b$, exchanging the
colours on it would give $a$ and $b$ different colours and leave the
colours $Z,Y$ of $r,s$ unchanged, contrary to \eqref{fc:eq:restore}. So this
path ends at $r$. Exchange $X$ and $Z$ on it, and then permute the colours
of the whole colouring by the transposition $(X\,Z)$. The terminals $q,r,s$
have the colours $X,Z,Y$ again, and $a,b$ now have colour $X$. This maps
$\mathcal N_Z$ to $\mathcal N_X$. Conversely, take a colouring in
$\mathcal N_X$. If the $XZ$-path from $r$ ended at $a$ or at $b$, exchanging
the colours on it would give $a$ and $b$ different colours, while $r,s$
would have the colours $X,Y$, contrary to \eqref{fc:eq:restore}. So this
path ends at $q$, and the same two operations map $\mathcal N_X$ to
$\mathcal N_Z$. The two maps are inverse to each other, because the
$XZ$-subgraph is the same before and after the operations. Hence
$\abs{\mathcal N_Z}=\abs{\mathcal N_X}$. The hypothesis on $q,r,s$ is
unchanged if $r$ and $s$ are interchanged together with $Z$ and $Y$, so
the same argument gives $\abs{\mathcal N_Y}=\abs{\mathcal N_X}$, which
proves \eqref{fc:eq:three}.

In a colouring from $\mathcal N_Z\cup\mathcal N_Y$ the terminals of colour
$Y$ or $Z$ are $r,s,a,b$. Let $\mathcal N_Z'$ and $\mathcal N_Y'$ be the
sets of those members of $\mathcal N_Z$ and $\mathcal N_Y$ in which the
$YZ$-path from $r$ does not end at $s$. If it does end at $s$, exchange $Y$
and $Z$ on this path and then apply the transposition $(Y\,Z)$ to the whole
colouring. The terminals $q,r,s$ keep the colours $X,Z,Y$, and
the common colour of $a,b$ changes from $Z$ to $Y$ or from $Y$ to $Z$. This
is a bijection between $\mathcal N_Z\setminus\mathcal N_Z'$ and
$\mathcal N_Y\setminus\mathcal N_Y'$. With \eqref{fc:eq:three} we obtain
\begin{equation}\label{fc:eq:primes}
  \abs{\mathcal N_Z'}=\abs{\mathcal N_Y'} .
\end{equation}

We finally show that $\abs{\mathcal N_Z'}=n^+$ and $\abs{\mathcal N_Y'}=n^-$.
Take a colouring in $\mathcal N_Z'$. One $YZ$-path joins $s$ to one of
$a,b$, which we call $c$, and another joins $r$ to the other one, which we
call $c'$. Exchange $Y$ and $Z$ on the path between $s$ and $c$. Now $r$
and $s$ have colour $Z$, $c$ has colour $Y$, and $c'$ has colour $Z$.
Restore $v$ and give $p$ the colour $X$. The result belongs to $\mathcal C$.
Its $YZ$-path runs from $r$ through $c'$ to $v$ and from $v$ through $c$ to
$s$, so the edge of colour $Y$ at $v$ leaves $v$. Conversely, from a
colouring counted by $n^+$, delete $v$ and exchange $Y$ and $Z$ on the part
of the $YZ$-path from $v$ to $s$. This gives a member of $\mathcal N_Z'$, and
the two operations are inverse to each other. So
$\abs{\mathcal N_Z'}=n^+$.

Take a colouring in $\mathcal N_Y'$. One $YZ$-path joins $r$ to one of
$a,b$, which we call $c$, and another joins $s$ to the other one, $c'$.
Exchange $Y$ and $Z$ on the path between $r$ and $c$, and then apply the
transposition $(Y\,Z)$ to the whole colouring. After the first step
$r,s,c,c'$ have the colours $Y,Y,Z,Y$, and after the second they have
the colours $Z,Z,Y,Z$. Restore $v$ and give $p$ the colour $X$. The result
belongs to $\mathcal C$, and its $YZ$-path runs from $r$ through $c$ to $v$
and from $v$ through $c'$ to $s$, so the edge of colour $Y$ at $v$ enters
$v$. Again the construction can be reversed: delete $v$, apply $(Y\,Z)$ to
the whole colouring and exchange $Y$ and $Z$ on the part of the path between
$r$ and $v$. So $\abs{\mathcal N_Y'}=n^-$, and \eqref{fc:eq:balance} follows
from \eqref{fc:eq:primes}.
\end{proof}

\subhd{Two assignments on each shore}
Let $S\in\set{A,B}$ and let a colouring of $S$ be given. Direct each
$XZ$-path and each $XZ$-circuit of $S$ in one of its two directions. This is
a signed unit assignment $F$ on the edges and terminals of colours $X$ and
$Z$. In the same way, direct the $YZ$-paths and $YZ$-circuits, independently
of $F$, and let $U$ be the resulting assignment. A path starts at a terminal
that is directed into $S$ and ends at a terminal directed out of $S$. At a
vertex $v$ we count the value of an incident edge or terminal as positive
if it is directed out of $v$.

Let $x\in\set{1,-1}$ be the value at $v$ of the edge or terminal of colour
$X$ in $F$, and let $y\in\set{1,-1}$ be the value at $v$ of the one of
colour $Y$ in $U$. We call $x$ and $y$ the \emph{signs} at $v$. The edge or
terminal of colour $Z$ has the values $-x$ in $F$ and $-y$ in $U$. Put
\begin{equation}\label{fc:eq:assignments}
  f_A=F+2U,\quad g_A=2F-U \quad\text{on }A,\qquad
  f_B=F+2U,\quad g_B=-2F+U \quad\text{on }B .
\end{equation}
The values at $v$ are as follows.
\begin{center}
\begin{tabular}{lccc}
\toprule
colour & $f_A$ or $f_B$ & $g_A$ & $g_B$\\
\midrule
$X$ & $x$ & $2x$ & $-2x$\\
$Y$ & $2y$ & $-y$ & $y$\\
$Z$ & $-x-2y$ & $-2x+y$ & $2x-y$\\
\bottomrule
\end{tabular}
\end{center}
At every vertex the three values of each assignment have sum zero, and all
values are non-zero integers. The \emph{weight} of an edge is the absolute
value of its value.

The two ends of an edge of colour $Z$ have opposite signs $x$ and also
opposite signs $y$, so the equality $x=y$ holds at both of its ends or at
none. We \emph{allot} each edge with both ends in $S$ to one of the two
assignments. An edge of colour $X$ is allotted to $f$, an edge of colour $Y$
to $g$, and an edge of colour $Z$ is allotted to $g$ if $x=y$ at its ends
and to $f$ if $x\ne y$. By the table, every edge has weight one in the
assignment to which it is allotted.

\subhd{Joining the shores}
On $A$ we always take a colouring in which all four terminals have colour
$X$. The four terminals are then joined in pairs by two $XZ$-paths. The
exchange of $X$ and $Z$ on the path from terminal $0$ to terminal $j$
produces the pattern in which $0$ and $j$ form a pair, so $j=1$. Hence the
two paths join $0$ to $1$ and $2$ to $3$. We can therefore choose the signs
$x$ at $A_0,A_1$ to be $1,-1$ or $-1,1$, and independently the same for
$A_2,A_3$. No terminal of $A$ has colour $Y$ or $Z$, so the $YZ$-subgraph of
$A$ consists of circuits.

Given such a colouring of $A$, a colouring of $B$ and the directions, define
the assignments $f$ and $g$ on $G$ as follows. On edges with both ends in
$A$ or both ends in $B$ they are given by \eqref{fc:eq:assignments}. On the
joining edges they have the values of $f_A$ and $g_A$ at the terminals of
$A$. If $x_i$ is the sign $x$ at $A_i$, then, measured at $B_i$ with the
outward direction positive,
\begin{equation}\label{fc:eq:joinvalue}
  f(e_i)=-x_i,\qquad g(e_i)=-2x_i .
\end{equation}
All values are non-zero, so $f$ defines an orientation of $G$, in which each
edge has the direction in which its value is positive, and so does $g$.

Let $h\in\set{f,g}$. The
vertices of $A$ and those of $B\setminus\set{B_0,B_1,B_2,B_3}$ have
divergence zero, and $\divg_h(B_i)$ is the value of $e_i$ at $B_i$ in $h$
minus the value of the terminal $i$ in $h_B$. Hence
\begin{equation}\label{fc:eq:divergence}
  \divg_h(S)=\sum_{i\,:\,B_i\in S}\divg_h(B_i) .
\end{equation}

If no edge is directed out of $S$ in $h$, then, as all weights are at least
one,
\begin{equation}\label{fc:eq:noexit}
  d(S)\le-\divg_h(S) .
\end{equation}
If exactly one edge is directed out of $S$ in $h$ and it has weight $w$,
then by \Cref{pre:weight}
\begin{equation}\label{fc:eq:soleexit}
  d(S)-1\le w-\divg_h(S),
\end{equation}
with equality if and only if all edges directed into $S$ have weight one.
We use two facts from \Cref{sec:pre}.
\begin{enumerate}
\item[(L1)] An edge of weight one passes the local test at each of its ends
that has divergence zero (\Cref{pre:zero}).
\item[(L2)] If an arc of a strong orientation is not deletable, it is the
only arc directed out of some vertex set $S$. If the arc also passes the
local test at both ends, then $\cut{S}$ is a cyclic cut, and so $d(S)\ge4$
(\Cref{pre:exit,pre:local}).
\end{enumerate}

\subhd{A favourable sign at one terminal}
The heterochromatic shore $B$ has colourings with both patterns in which the
terminals of each pair have different colours. In particular, it has a
colouring in which the terminals $0,1,2,3$ have the colours
$X,Y,X,Y$. The only terminals of colour
$X$ or $Z$ are $0$ and $2$, and the only ones of colour $Y$ or $Z$ are $1$
and $3$. We call such a colouring, with any directions of its $XZ$-circuits
and $YZ$-circuits, with the $XZ$-path directed from terminal $2$ to
terminal $0$ and with the $YZ$-path directed from terminal $3$ to terminal
$1$, a \emph{configuration} on $B$. In every configuration
\begin{equation}\label{fc:eq:config}
  x=1\text{ at }B_0,\quad x=-1\text{ at }B_2,\quad
  y=1\text{ at }B_1,\quad y=-1\text{ at }B_3 .
\end{equation}
The next lemma treats the configurations in which the two signs differ at one
of the four ends.

\Needspace{4\baselineskip}
\begin{lemma}\label{fc:lem:favourable}
If in some configuration the signs $x$ and $y$ are different at one of
$B_0,B_1,B_2,B_3$, then $G$ has a Frank pair.
\end{lemma}

\begin{proof}
We first arrange that the vertex in question is $B_0$. Two changes
transform configurations into configurations.
\begin{itemize}
\item Interchange the colours $X$ and $Y$, and rename the joining edges by
the permutation $(0\,1)(2\,3)$. The assignments $F$ and $U$ are
interchanged, and so are the signs $x$ and $y$ at every vertex. The
vertices $B_1,B_3$ become $B_0,B_2$.
\item Rename the joining edges by $(0\,2)(1\,3)$ and reverse all directions
in $F$ and $U$. All signs change. The vertex $B_2$ becomes $B_0$.
\end{itemize}
Both renamings preserve the partition of the joining edges into pairs, which
is all that the choice of names has to respect. So we may assume that
$x\ne y$ at $B_0$, that is, by \eqref{fc:eq:config},
\[
  x=1,\qquad y=-1\qquad\text{at }B_0 .
\]

Now we rename the colours on $B$. The old colours $X,Y,Z$ become the new
colours $Y,Z,X$, respectively. The terminals $0,1,2,3$ have the new colours
$Y,Z,Y,Z$. The new $XZ$-subgraph is the old $YZ$-subgraph. We let the new
assignment $F$ be the old assignment $U$. The new sign $x$ at $B_0$ is the
value of the old colour $Z$ in the old $U$, which is $-(-1)=1$. In the new
$F$ the path is directed from terminal $3$ to terminal $1$; both have the
new colour $Z$.

The new $YZ$-subgraph is the old $XY$-subgraph, and it contains all four
terminals. The path from terminal $0$ does not end at terminal $2$, since
otherwise the exchange of its two colours would give all four terminals the
same colour. It does not end at terminal $3$, since otherwise the exchange
would give terminals $0,1$ the same colour and terminals $2,3$ the same
colour. Neither pattern occurs on $B$. Hence one path joins $0$ to $1$ and
the other joins $2$ to $3$. Direct the first from $1$ to $0$, the second
from $2$ to $3$, and the $YZ$-circuits arbitrarily. This is the new
assignment $U$. From now on, colours, signs, $F$ and $U$ on $B$ are the new
ones. In particular
\begin{equation}\label{fc:eq:goodcontact}
  x=y=1\quad\text{at }B_0 .
\end{equation}
The terminals $0,1,2,3$ have the values $1,-1,-1,1$ in $U$, and the
terminals $1,3$ have the values $1,-1$ in $F$. By
\eqref{fc:eq:assignments} this determines $f_B$ and $g_B$ on the terminals.

On $A$ choose the signs $x$ at $A_0,A_1,A_2,A_3$ to be $-1,1,1,-1$. The
terminal at $A_2$ has colour $X$, so the $YZ$-circuit through $A_2$ exists;
choose its direction so that $y=-1$ at $A_2$. The other $YZ$-circuits of $A$
are directed arbitrarily. By \eqref{fc:eq:joinvalue} we obtain the following
values at the vertices $B_i$.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
 & $B_0$ & $B_1$ & $B_2$ & $B_3$\\
\midrule
terminal $i$ in $f_B$ & $2$ & $-1$ & $-2$ & $1$\\
$e_i$ in $f$ & $1$ & $-1$ & $-1$ & $1$\\
$\divg_f(B_i)$ & $-1$ & $0$ & $1$ & $0$\\
\midrule
terminal $i$ in $g_B$ & $1$ & $-3$ & $-1$ & $3$\\
$e_i$ in $g$ & $2$ & $-2$ & $-2$ & $2$\\
$\divg_g(B_i)$ & $1$ & $1$ & $-1$ & $-1$\\
\bottomrule
\end{tabular}
\end{center}

By \eqref{fc:eq:divergence}, $\abs{\divg_f(S)}\le1$ and
$\abs{\divg_g(S)}\le2$ for every $S$. Every edge cut of $G$ has size at
least three, so \eqref{fc:eq:noexit} shows that every non-empty proper subset
of $V(G)$ has an edge directed out of it in $f$ and in $g$. Both
orientations are strong.

We allot the joining edges $e_0,e_1,e_3$ to $f$, where they have weight
one, and $e_2$ to $g$, where it has weight two. We verify that every edge
passes the local test at both ends in the orientation to which it is
allotted. In the table, the value of $e_i$ has the same sign as the value of
the terminal $i$, both for $f$ and for $g$. So at each vertex the
directions in $f$ and $g$ are those given by $f_A,g_A$ or $f_B,g_B$, whose
values at each vertex have sum zero. By (L1), all edges with both ends in
$A$ or both ends in $B$ pass. The edges $e_0,e_1,e_3$ have weight one in
$f_A$ and pass at their ends in $A$. In $f_B$ the terminals $1$ and $3$
have weight one, so $e_1$ and $e_3$ pass at $B_1$ and $B_3$. At
$B_0$ the terminal has colour $Y$ and value $2y=2$, and the edge of colour
$X$ has value $x=1$ by \eqref{fc:eq:goodcontact}, so $e_0$ passes at $B_0$.
Finally consider $e_2$ in $g$. At $A_2$ the terminal of colour $X$ has the
value $2x=2$, and the edge of colour $Y$ has the value $-y=1$, so $e_2$
passes at $A_2$. At $B_2$ the terminal has weight one in $g_B$, so $e_2$
passes at $B_2$.

Suppose that an edge $e$ is not deletable in the orientation to which it is
allotted. By (L2), $e$ is the only edge directed out of some set $S$, and
$d(S)\ge4$. There are three cases.

\emph{The edge $e$ is allotted to $f$.} Its weight is one, and
\eqref{fc:eq:soleexit} gives $3\le d(S)-1\le1-\divg_f(S)\le2$, a
contradiction.

\emph{The edge $e$ is allotted to $g$ and has weight one.} Now
\eqref{fc:eq:soleexit} gives $3\le d(S)-1\le1-\divg_g(S)\le3$. Hence
$d(S)=4$ and $\divg_g(S)=-2$. By the table, $S$ contains $B_2,B_3$ and
neither of $B_0,B_1$. This contradicts \Cref{fc:lem:separate}.

\emph{The edge $e$ is $e_2$, allotted to $g$ with weight two.} Its value at
$B_2$ is negative, so it is directed from $A_2$ to $B_2$, and therefore
$A_2\in S$ and $B_2\notin S$. By \eqref{fc:eq:divergence} this gives
$\divg_g(S)\ge-1$, while \eqref{fc:eq:soleexit} gives
$3\le d(S)-1\le2-\divg_g(S)$. Hence $\divg_g(S)=-1$ and $d(S)=4$. The first
equality means that $B_3\in S$ and $B_0,B_1\notin S$. Equality holds in
\eqref{fc:eq:soleexit}, so the three edges directed into $S$ have weight one
in $g$. The edges $e_0,e_1,e_3$ have weight two and so they do not belong to
$\cut{S}$. Consequently $A_3\in S$ and $A_0,A_1\notin S$. Thus $S$ contains
some but not all vertices of $A$ and some but not all vertices of $B$. By
\Cref{fc:lem:shore}(ii), $\cut{S}$ contains at least two edges with both
ends in $A$ and at least two with both ends in $B$, in addition to $e_2$.
This contradicts $d(S)=4$.

So every edge is deletable in the orientation to which it is allotted, and
the two orientations form a Frank pair.
\end{proof}

\subhd{Equal signs at all four terminals}

\begin{proof}[Proof of \Cref{thm:fourcut}]
Keep the names of the joining edges for which configurations were defined.
By \Cref{fc:lem:favourable} we may assume that
\begin{equation}\label{fc:eq:agree}
  x=y\text{ at each of }B_0,B_1,B_2,B_3\text{ in every configuration.}
\end{equation}
Fix a configuration. By \eqref{fc:eq:config}, the terminals $0,1,2,3$ have
the values $x=1$, $2y=2$, $x=-1$, $2y=-2$ in $f_B$, and the values
$-2x=-2$, $y=1$, $-2x=2$, $y=-1$ in $g_B$. On $A$ choose the signs $x$ at
$A_0,A_1,A_2,A_3$ to be $1,-1,-1,1$, and direct the $YZ$-circuits
arbitrarily. By \eqref{fc:eq:joinvalue} we obtain the following values.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
 & $B_0$ & $B_1$ & $B_2$ & $B_3$\\
\midrule
terminal $i$ in $f_B$ & $1$ & $2$ & $-1$ & $-2$\\
$e_i$ in $f$ & $-1$ & $1$ & $1$ & $-1$\\
$\divg_f(B_i)$ & $-2$ & $-1$ & $2$ & $1$\\
\midrule
terminal $i$ in $g_B$ & $-2$ & $1$ & $2$ & $-1$\\
$e_i$ in $g$ & $-2$ & $2$ & $2$ & $-2$\\
$\divg_g(B_i)$ & $0$ & $1$ & $0$ & $-1$\\
\bottomrule
\end{tabular}
\end{center}

We allot all four joining edges to $f$. Then every edge of $G$ has weight
one in the assignment to which it is allotted. We show that it also passes
the local test at both ends there.

In $g$ the value of each $e_i$ at $B_i$ has the sign of the value of the
terminal $i$ in $g_B$, so (L1), applied to $g_A$ and $g_B$, shows that every
edge allotted to $g$ passes. In $f$ the signs also agree at $B_1$ and $B_3$,
and they are opposite at $B_0$ and $B_2$. So (L1) shows that, at every
vertex other than $B_0$ and $B_2$, every edge or terminal of weight one in
$f_A$ or $f_B$ passes in $f$. It remains to consider $e_1$ at $B_1$, $e_3$
at $B_3$, and the edges allotted to $f$ at $B_0$ and $B_2$. At
$B_1$ and $B_3$ the terminal has colour $Y$ and value $2y$, and the edge of
colour $X$ has the value $x=y$ by \eqref{fc:eq:agree}. These have the same
sign, so $e_1$ and $e_3$ pass. At $B_0$ and $B_2$ the terminal has colour
$X$, and the two other edges have colours $Y$ and $Z$. Since $x=y$, both of
them are allotted to $g$, and in $f$ they have the values $2y=2x$ and
$-x-2y=-3x$. The value of $e_i$ in $f$ is $-x$, which has the sign of $-3x$,
so $e_0$ and $e_2$ pass.

The orientation $g$ is strong and all edges allotted to it are deletable in
it. For this we use $\abs{\divg_g(S)}\le1$, which follows from
\eqref{fc:eq:divergence} and the table. A non-empty proper subset $S$ with no
edge directed out of it would satisfy $3\le d(S)\le1$ by
\eqref{fc:eq:noexit}. If an edge allotted to $g$ were not deletable, (L2) and
\eqref{fc:eq:soleexit} would give a set $S$ with
$3\le d(S)-1\le1-\divg_g(S)\le2$.

The orientation $f$ is also strong. Suppose that no edge is directed out of
a non-empty proper subset $S$. By \eqref{fc:eq:noexit} and the table,
$3\le d(S)\le-\divg_f(S)\le3$. So $\divg_f(S)=-3$ and $d(S)=3$. The first
equality means that $B_0,B_1\in S$ and $B_2,B_3\notin S$. Then neither shore
of $\cut{S}$ is a single vertex, which is impossible for a cut of size
three.

It remains to prove that every edge allotted to $f$ is deletable in $f$.
Suppose that this fails. By (L2) there is a set $S$ with exactly one edge
directed out of it in $f$, this edge has weight one, and $\cut{S}$ is a
cyclic cut. By \eqref{fc:eq:soleexit},
\begin{equation}\label{fc:eq:lastcut}
  3\le d(S)-1\le1-\divg_f(S)\le4 ,
\end{equation}
so $\divg_f(S)\le-2$ and $d(S)\le5$. Put $I=\{i:B_i\in S\}$. If $2\in I$,
the sum in \eqref{fc:eq:divergence} is at least $2-2-1=-1$. So $2\notin I$.
If $0\notin I$, the sum is at least $-1$. So $0\in I$. The remaining
possibilities $\set{0},\set{0,1},\set{0,3},\set{0,1,3}$ give the sums
$-2,-3,-1,-2$. Hence
\[
  I\in\bigl\{\set{0,1},\ \set{0},\ \set{0,1,3}\bigr\} .
\]
The case $I=\set{0,1}$ contradicts \Cref{fc:lem:separate}. In the other two
cases $\divg_f(S)=-2$. By \eqref{fc:eq:lastcut}, $d(S)=4$ and equality
holds in \eqref{fc:eq:soleexit}, so all four edges of $\cut{S}$ have weight
one in $f$. Let $C=S$ and $i=0$ if $I=\set{0}$, and let
$C=V(G)\setminus S$ and $i=2$ if $I=\set{0,1,3}$. Then $C$ is a shore of a
cyclic $4$-edge cut, and $B_i$ is the only one of $B_0,B_1,B_2,B_3$ in $C$.

\emph{The shore $C$ is contained in $B$.} The set $C\cap B$ contains $B_i$
and misses the other three vertices $B_j$, so by \Cref{fc:lem:shore}(ii) at
least two edges of $\cut{C}$ have both ends in $B$. If $A\subseteq C$, the
three edges $e_j$ with $j\ne i$ also belong to $\cut{C}$, which gives at
least five edges. Suppose that $C$ contains some but not all vertices of
$A$. By \Cref{fc:lem:shore}(ii), at least two edges of $\cut{C}$ have both
ends in $A$. As $d(C)=4$, exactly two edges of $\cut{C}$ have both ends in
$A$, exactly two have both ends in $B$, and no joining edge belongs to
$\cut{C}$. Therefore $A_i\in C$ and $A_j\notin C$ for $j\ne i$. It follows
that $d(C\cap A)=2+1=3$ and $d(C\cap B)=2+1=3$. The complement of each
of these two sets has more than one vertex, so each of them is a single
vertex. Then $\abs{C}=2$, and $C$ contains no circuit, a contradiction.
Hence $C\cap A=\emptyset$.

\emph{The colours on $\cut{C}$.} The set $C$ is properly contained in $B$,
so $C$ is isochromatic by \eqref{fc:eq:minimal}. The cut $\cut{C}$ consists
of $e_i$ and three edges with both ends in $B$. In the chosen
configuration, the terminal $i$ of $B$ has colour $X$. The other three edges
have weight one in $f=f_B$, and edges of colour $Y$ have weight two, so none
of them has colour $Y$. The configuration induces a colouring of $C$, and
we now find its other terminal colours.

The vertex $B_i$ is incident with edges of colours $Y$ and $Z$, so it lies
on a $YZ$-path or a $YZ$-circuit of $B$. If it were on a $YZ$-circuit,
reversing this circuit would give another configuration, with the same sign
$x$ and the opposite sign $y$ at $B_i$, contrary to \eqref{fc:eq:agree}. So
$B_i$ lies on the $YZ$-path $Q$ of $B$, which is directed from terminal $3$
to terminal $1$. The vertices $B_3$ and $B_1$ are outside $C$, and thus $Q$
contains at least two edges of $\cut{C}$. They have colour $Z$. Since each
colour occurs an even number of times on the terminals of $C$, exactly two
edges of $\cut{C}$ have colour $Z$ and the other two, among them $e_i$, have
colour $X$. The path $Q$ enters $C$ exactly once, through an edge $r$ of
colour $Z$, and leaves $C$ exactly once, through an edge $s$ of colour $Z$.
As $C$ is isochromatic, its pairs of terminals are $\set{p,q}$ and
$\set{r,s}$, where $p=e_i$ and $q$ is the second edge of colour $X$.

\emph{Recolouring $C$.} The vertex of $C$ that carries $p$ is $B_i$. Let $x$
be the sign at $B_i$ in the configuration; it is $1$ for $i=0$ and $-1$ for
$i=2$. By \Cref{fc:lem:sign} there are a colouring of $C$ with colours
$X,X,Z,Z$ on $p,q,r,s$ and directions of its $YZ$-circuits such that, with
the $YZ$-path of $C$ directed from $r$ to $s$, the edge of colour $Y$ at
$B_i$ has the value $-x$ at $B_i$. Replace the colouring inside $C$ by this
one and keep the colouring of all other edges and terminals of $B$. The
colours on $\cut{C}$ are unchanged, so this is a colouring of $B$, and
its terminals $0,1,2,3$ still have the colours $X,Y,X,Y$. Its $YZ$-path
follows $Q$ from terminal $3$ to $r$, then the new $YZ$-path of $C$ from $r$
to $s$, and then $Q$ from $s$ to terminal $1$. Its direction from $3$ to $1$
agrees with the direction from $r$ to $s$ in $C$. The $YZ$-circuits of the
new colouring that meet $C$ are contained in $C$, and we direct them as
given by \Cref{fc:lem:sign}. Direct the other $YZ$-circuits and the
$XZ$-circuits arbitrarily, and direct the $XZ$-path from terminal $2$ to
terminal $0$. This is a configuration. By \eqref{fc:eq:config}, its sign $x$
at $B_i$ is the same as before, whereas its sign $y$ at $B_i$ is $-x$. This
contradicts \eqref{fc:eq:agree}.

Hence every edge allotted to $f$ is deletable in $f$, and the orientations
$f$ and $g$ form a Frank pair of $G$.
\end{proof}

\subhd{The use of criticality}
The hypothesis that every edge is critical enters the proof in two places.
\Cref{fc:lem:patterns} needs a critical edge inside each shore of every
cyclic $4$-edge cut, since a critical edge inside one shore yields a
colouring of the opposite shore. \Cref{fc:lem:separate} needs a critical
edge inside each of the two parts $T$ and $W$ of $B$. The remaining
arguments use only the colourings obtained in this way.

\section{Proofs of the main results}\label{sec:main}

We begin with a description of critical edges in terms of $2$-factors.

\begin{lemma}\label{main:twofactor}
An edge $uv$ of a snark $G$ is critical if and only if $G$ has a $2$-factor
with exactly two odd circuits, one of which contains $u$ and the other $v$.
\end{lemma}

\begin{proof}
Suppose that $\Phi$ is such a $2$-factor, with odd circuits $C_u$ through
$u$ and $C_v$ through $v$. Then $uv\notin E(\Phi)$, so $uv$ belongs to the
perfect matching $M$ formed by the edges outside $\Phi$. In $G-\set{u,v}$
give colour $X$ to the edges of $M$. The components of $\Phi-\set{u,v}$ are
the paths $C_u-u$ and $C_v-v$, each with an even number of vertices, and the
even circuits of $\Phi$. Colour the edges of each component alternately with
$Y$ and $Z$. This is a $3$-edge-colouring of $G-\set{u,v}$, so $uv$ is
critical.

Conversely, let $uv$ be critical, and let $p,q,r,s$ be as in
\Cref{pre:critical}. By \Cref{pre:critical}(iv) the graph $G-\set{u,v}$ has a
colouring in which all four terminals have colour $X$. By
\Cref{pre:critical}(iii) the $XY$-path that begins at $p$ ends at $q$, and
the $XY$-path that begins at $r$ ends at $s$. On each of these paths the
internal edges are coloured alternately, beginning and ending with $Y$, so the path
has an even number of vertices. Together with $u$ and the edges $up,uq$ the
first path forms an odd circuit $C_u$ of $G$, and together with $v$ and the
edges $vr,vs$ the second forms an odd circuit $C_v$. The $XY$-circuits are
even. Every vertex of $G-\set{u,v}$ is incident with an edge of colour $Z$,
because all terminals have colour $X$. So the edges of colour $Z$ and the
edge $uv$ form a perfect matching of $G$. The other edges of $G$ form the
$2$-factor that consists of $C_u$, $C_v$ and the $XY$-circuits.
\end{proof}

\begin{proof}[Proof of \Cref{thm:main}]
Let $G$ be a non-strong snark other than $P$. Then $\fn(G)\ge2$, and it
suffices to find a Frank pair. Suppose that $G$ has none. By
\Cref{thm:adjacent}, no critical edge of $G$ has a common end with a
non-critical edge. Since $G$ is connected and has a critical edge, every
edge of $G$ is critical. If $G$ has a cyclic $4$-edge cut, then
\Cref{thm:fourcut} gives a Frank pair. So $G$ is cyclically
$5$-edge-connected. By \Cref{thm:onecrit} some circuit of $G$ contains all
vertices of $G$ but one, and \Cref{thm:nearham} gives a Frank pair. This
contradiction proves the theorem.
\end{proof}

\begin{proof}[Proof of \Cref{cor:classes}]
In each case we show that $G$ has a critical edge. Then \Cref{thm:main}
applies.

(i) Every edge of a critical snark is critical, and a bicritical snark is
critical.

(ii) If $G$ is hypohamiltonian and $w$ is a vertex, then a Hamilton circuit
of $G-w$ is a circuit of $G$ that contains all vertices but $w$. So let $R$
be a circuit of $G$ that contains all vertices except $w$, and let $a$ be a
neighbour of $w$. The three neighbours of $w$ are on $R$. Hence every edge
of $G-\set{w,a}$ outside $R$ joins two vertices of $R-a$, and these edges
form a matching, because every vertex of $R$ is incident with exactly one
edge outside $R$. Give them colour $X$. The number of vertices of $G$ is
even, so the path $R-a$ has an even number of vertices, and we colour its
edges alternately with $Y$ and $Z$. This is a $3$-edge-colouring of
$G-\set{w,a}$, and the edge $wa$ is critical.

(iii) Let $C_1$ and $C_2$ be the two circuits of the $2$-factor. Their
lengths have the same parity, because their sum is even. If both were even,
colouring the edges of $C_1$ and $C_2$ alternately with two colours and the
remaining edges with the third colour would give a $3$-edge-colouring of
$G$. So both circuits are odd. Since $G$ is connected, some edge $uv$ joins
a vertex $u$ of $C_1$ to a vertex $v$ of $C_2$, and $uv$ is critical by
\Cref{main:twofactor}.
\end{proof}

\Needspace{5\baselineskip}
\subhd{Formalization and computation}
The \href{https://github.com/gexahedron/graph-puzzles-lean/tree/113d9006d9030f700da9231e08125ad8e484845d/GraphPuzzles/FrankNonStrong}{Lean proof} of
\Cref{thm:main} takes two inputs, the census through order~$36$
\citep[Proposition~2]{GMR25} and the result of the interval computation
in Lemma~5.12. The \href{https://github.com/gexahedron/graph-puzzles-lean/tree/113d9006d9030f700da9231e08125ad8e484845d/papers/gp410}{verification programs}
evaluate the latter separately in compiled Lean and reproduce the table in C++17.

\Needspace{10\baselineskip}
\begingroup
\setlength{\bibsep}{2pt}

\endgroup

\begin{thebibliography}{KMNS25}
\bibitem[GMR25]{GMR25}%
  Jan Goedgebeur, Edita M\'a\v{c}ajov\'a and Jarne Renders.
  \href{https://doi.org/10.1016/j.ejc.2025.104127}{\emph{The Frank number and nowhere-zero flows on graphs}}.
  European J.~Combin. \textbf{126} (2025), 104127.
  Numbering follows \href{https://arxiv.org/abs/2305.02133v4}{arXiv:2305.02133v4}.
\bibitem[HS21]{HS21}%
  Florian H\"orsch and Zolt\'an Szigeti.
  \href{https://doi.org/10.1016/j.ejc.2020.103292}{\emph{Connectivity of orientations of $3$-edge-connected graphs}}.
  European J.~Combin. \textbf{94} (2021), 103292.
\bibitem[J85]{J85}%
  Fran\c{c}ois Jaeger.
  \href{https://doi.org/10.1016/S0304-0208(08)72993-1}{\emph{A survey of the cycle double cover conjecture}}.
  In: B.~R. Alspach and C.~D. Godsil (eds.), Cycles in Graphs,
  Ann. Discrete Math. \textbf{27}, North-Holland, Amsterdam, 1985, pp.~1--12.
\bibitem[KMNS25]{KMNS25}%
  J\'an Karab\'a\v{s}, Edita M\'a\v{c}ajov\'a, Roman Nedela and Martin \v{S}koviera.
  \href{https://doi.org/10.1016/j.procs.2025.10.292}{\emph{Colouring defect of strong snarks}}.
  Procedia Comput. Sci. \textbf{273} (2025), 149--155.
\bibitem[NS96]{NS96}%
  Roman Nedela and Martin \v{S}koviera.
  \href{https://doi.org/10.1002/(SICI)1097-0118(199607)22:3\%3C253::AID-JGT6\%3E3.0.CO;2-L}{\emph{Decompositions and reductions of snarks}}.
  J.~Graph Theory \textbf{22}(3) (1996), 253--279.
\bibitem[U26a]{U26a}%
  Nikolay Ulyanov.
  \href{https://hexagonmath.org/2612.10671}{\emph{Graph Puzzles IV.9-preview: Frank number and bipartizing matchings of cycle permutation graphs}}.
  Hexagon preprint 2612.10671 (2026).
\end{thebibliography}
\end{document}